\documentclass{article}

\usepackage{arxiv}
\usepackage{paper}
\RequirePackage{amsthm}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\usepackage{xstring}
\usepackage{needspace}
\newcommand{\rev}{70976bf52d040c3d5f5482309f7bc45bc096eb31bd7e1aa1fcd2e09d367937fe}
\newcommand{\revB}{4fec3fc80529d616782710b7383a9c932ddf7870377f9b22d474160e0b939dfe}

\newcommand{\N}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\F}{\mathbb F}
\newcommand{\nset}[1]{[#1]}
\newcommand{\lst}[1]{\langle #1\rangle}
\newcommand{\cn}[1]{\mathsf{#1}}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\nrm}[1]{\lVert #1\rVert}
\newcommand{\card}[1]{\lvert #1\rvert}
\newcommand{\ind}[1]{[\,#1\,]}
\newcommand{\comm}[2]{[#1,#2]}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\Sym}{Sym}
\newcommand{\Mat}[1]{M_{#1}(\C)}
\newcommand{\MatA}[2]{M_{#1}(#2)}
\newcommand{\Bop}[1]{\mathcal B(#1)}
\newcommand{\ltwo}{\ell^2(\N)}
\newcommand{\Alg}{\mathcal A}

\newcommand{\mq}{\mathrm{q}}
\newcommand{\mqa}{\mathrm{qa}}
\newcommand{\mft}{\mathrm{ft}}
\newcommand{\mqc}{\mathrm{qc}}
\newcommand{\mcs}{\mathrm{C}^*}
\newcommand{\Sol}[2]{S_{#1}(#2)}
\newcommand{\Gad}[3]{G_{#1}^{#2}(#3)}
\newcommand{\NC}[2]{E_{#1}(#2)}
\newcommand{\Char}[3]{H_{#1}(#2,#3)}
\newcommand{\qto}[1]{\mathrel{\to_{#1}}}
\newcommand{\Pow}[2]{#1^{#2}}
\newcommand{\Dom}[1]{\lvert #1\rvert}
\newcommand{\Rel}[2]{#1^{#2}}
\newcommand{\ar}[1]{r_{#1}}

\newcommand{\BI}[2]{B_{#1}(#2)}
\newcommand{\BVar}[1]{Z_{#1}}
\newcommand{\BTab}[1]{\mathrm{Tab}_{#1}}
\newcommand{\BConst}[1]{\mathrm{Const}_{#1}}
\newcommand{\BBase}[1]{\mathrm{Base}_{#1}}
\newcommand{\BElt}[1]{\mathrm{Elt}_{#1}}
\newcommand{\dom}[1]{D_{#1}}
\newcommand{\sw}{\cn{s}}
\newcommand{\kzero}{\cn{0}}
\newcommand{\kone}{\cn{1}}
\newcommand{\kcol}{\cn{c}}
\newcommand{\kv}[2]{\langle #1,#2\rangle}
\newcommand{\kt}[1]{\cn{c}_{#1}}
\newcommand{\bit}[1]{\underline{#1}}
\newcommand{\tE}[1]{\cn{E}_{#1}}
\newcommand{\tG}[2]{\cn{G}_{#1,#2}}
\newcommand{\tNOT}{\cn{NOT}}
\newcommand{\tAND}{\cn{AND}}
\newcommand{\tM}{\cn{M}}
\newcommand{\tup}[1]{\mathrm{tup}(#1)}
\newcommand{\rw}[2]{(#1,#2)}
\newcommand{\crd}[1]{d_{#1}}

\newcommand{\sigfive}{\sigma_5}

\newcommand{\Ith}{I_3}
\newcommand{\kI}[1]{k_{#1}}

\newcommand{\DAlg}[3]{D_{#1}(#2,#3)}
\newcommand{\gen}[2]{g_{#1,#2}}
\newcommand{\Lid}[3]{L_{#1}(#2,#3)}
\newcommand{\Lsq}[1]{#1^{2}}
\newcommand{\maxc}[1]{b(#1)}
\newcommand{\Joined}[3]{\mathrel{\leadsto^{#1}_{#2,#3}}}
\newcommand{\Splits}[3]{\mathrm{Split}_{#1}(#2,#3)}

\newcommand{\hs}[2]{h_{#1}(#2)}

\newcommand{\Code}{\mathsf{Code}}
\newcommand{\Ac}[1]{A_{#1}}
\newcommand{\sigc}[1]{\sigma_{#1}}
\newcommand{\Pc}[2]{P_{#1}^{#2}}
\newcommand{\Ffive}{\mathcal F}
\newcommand{\Ttwo}{\mathcal T}
\newcommand{\RE}{\mathrm{RE}}
\newcommand{\coRE}{\mathrm{coRE}}
\newcommand{\PiTwo}{\Pi^0_2}
\newcommand{\PiThree}{\Pi^0_3}

\newcommand{\GadCl}[1]{\mathcal G_{#1}}

\title{Commutativity gadgets for quantum constraint satisfaction: model separations and the complexity of recognition}

\author{Yifeng Li\,\orcidlink{0009-0001-3340-8104}\\
  Department of Information Engineering and Computer Science\\
  University of Trento, Trento, Italy\\
  \texttt{yifeng.li@studenti.unitn.it}}

\date{}

\renewcommand{\shorttitle}{Commutativity gadgets: separations and recognition}

\hypersetup{
  pdftitle={Commutativity gadgets for quantum constraint satisfaction: model separations and the complexity of recognition},
  pdfauthor={Yifeng Li},
  pdfsubject={A commutativity gadget for a finite relational structure has two distinguished elements at which all quantum homomorphisms have commuting measurements, while every pair of values can be pinned. We study gadget existence in the ordinary and oracular frameworks for five classes of nonzero unital C*-algebras. We construct, from an arbitrary finite constraint system, a structure with five binary relations for which gadget existence is equivalent to failure of operator solvability in the finite-dimensional, matrix-ultraproduct, faithfully tracial and unrestricted models. Gadget existence for algebras with a tracial state coincides with gadget existence for unrestricted algebras. We obtain strict separations between the other successive gadget classes, with common witnesses for both frameworks. For oracular quantum homomorphisms, and for ordinary ones over signatures of arity at most two, we characterise a uniform commutator-norm gap by a combinatorial splitting condition and by idempotence of the commutator ideal. Together with uniform hardness reductions this yields an RE-complete recognition problem for the unrestricted and tracial models in these regimes. In both frameworks recognition is coRE-complete in the finite-dimensional model, RE-hard and coRE-hard and in Pi\textasciicircum 0\_3 in the matrix-ultraproduct model, and RE-hard and in Pi\textasciicircum 0\_2 in the faithfully tracial model},
  pdfkeywords={quantum constraint satisfaction, commutativity gadgets, operator solutions, tracial ultraproducts, commutator ideals, arithmetical hierarchy, formal verification}
}

\setlist[enumerate]{align=left}

\begin{document}
\maketitle

\begin{abstract}
A commutativity gadget for a finite relational structure has two distinguished elements at which
all quantum homomorphisms have commuting measurements, while every pair of values can be pinned. We
study gadget existence in the ordinary and oracular frameworks for five classes of nonzero unital
C*-algebras. We construct, from an arbitrary finite constraint system, a structure with five binary
relations for which gadget existence is equivalent to failure of operator solvability in the
finite-dimensional, matrix-ultraproduct, faithfully tracial and unrestricted models. Gadget
existence for algebras with a tracial state coincides with gadget existence for unrestricted
algebras. We obtain strict separations between the other successive gadget classes, with common
witnesses for both frameworks. For oracular quantum homomorphisms, and for ordinary ones over
signatures of arity at most two, we characterise a uniform commutator-norm gap by a combinatorial
splitting condition and by idempotence of the commutator ideal. Together with uniform hardness reductions this yields an $\RE$-complete
recognition problem for the unrestricted and tracial models in these regimes. In both frameworks
recognition is $\coRE$-complete in the finite-dimensional model, $\RE$-hard and $\coRE$-hard and in
$\PiThree$ in the matrix-ultraproduct model, and $\RE$-hard and in $\PiTwo$ in the faithfully
tracial model. The results are formalised in Lean~4.
\end{abstract}


\section{Introduction}\label{sec:intro}

\subsection{Commutativity gadgets}

A finite constraint satisfaction problem asks for a homomorphism from a finite relational structure
to a fixed one. In its quantum, or entangled, versions the values of the elements are replaced by
measurements: a quantum homomorphism from $X$ to $A$ assigns to each element $x$ of $X$ projections
$p_{x,a}$, $a\in\Dom A$, with sum $1$, such that the ordered products along each tuple of a
relation of $X$ vanish at the tuples outside the corresponding relation of $A$
(\cref{def:structure}). Measurements at different elements need not commute. A commutativity gadget is a structure with two distinguished
points at which every quantum homomorphism has commuting measurements, while every pair of values
is still attained (\cref{def:gadget}). Ji introduces this requirement for three-colouring and shows
that the triangular prism with two terminals forces the colouring projections at the terminals to
commute, while any two commuting three-outcome measurements there extend to a quantum colouring
\cite[Lemma~4 and Figure~4, p.~12]{Ji}. Culf, van Dobben de Bruyn, Vernooij and Zeman show that
$K_4$ admits no commutativity gadget in the ordinary framework \cite[Theorem~1.2, p.~5]{CDVZ}.
Ciardo, Joubert and Mottet prove that for a finite relational structure $A$, in the oracular
framework, the existence of a commutativity gadget, the property that $A^n$ is one for all
sufficiently large $n$, and the noncontextuality of all quantum polymorphisms of $A$ are equivalent
\cite[Theorem~6, p.~6]{CJM}, and they prove the corresponding equivalences in the ordinary framework
\cite[Theorem~97, p.~59]{CJM}.

Culf, van Dobben de Bruyn and Zeman study commutativity gadgets in two frameworks and four
operator models \cite{CDZ}. In the ordinary framework a quantum homomorphism is required to kill
the ordered forbidden products; in the oracular framework the measurements at the entries of each
tuple of a relation must moreover commute \cite[Section~2.7, pp.~11--12, and Definitions~2.4
and~2.5, pp.~14--15]{CDZ}. For a class of C*-algebras that contains the scalars and is closed under
minimal tensor products they require each pair of values to be attained in some algebra of the class
and the two measurements to commute in every algebra of the class, and they take for $\mq$
the matrix algebras, for $\mqa$ the algebras embedding in an ultrapower $\mathcal R^\omega$ of the hyperfinite II$_1$ factor $\mathcal R$, for $\mqc$ the
algebras with a tracial state, and for $\mcs$ all C*-algebras \cite[p.~15]{CDZ}; their Lemma~2.1 states that
for a free ultrafilter $\omega$ on $\N$ every corresponding matrix tracial ultraproduct embeds in
$\mathcal R^\omega$ and $\mathcal R^\omega$ embeds in some matrix tracial ultraproduct over a
possibly different ultrafilter on $\N$ \cite[Lemma~2.1, p.~9]{CDZ}. They prove that in each
framework a gadget exists if and only if every quantum polymorphism is classical, if and only if
every quantum polymorphism of arity $\Dom A^2$ is classical \cite[Theorems~4.1 and~4.4,
pp.~18--19]{CDZ}; that a gadget for a class gives one for every smaller such class
\cite[Theorem~6.4(i),(ii), p.~29]{CDZ}; and that in the ordinary framework some structure has a
$\mq$-gadget and no $\mqa$-gadget and, if a non-hyperlinear group exists, some structure has a
$\mqa$-gadget and no $\mqc$-gadget \cite[Theorem~8.1, p.~33]{CDZ}. They state that in the ordinary
framework existence of a gadget is undecidable for $\mq$ and $\mqa$ and $\coRE$-hard for $\mqc$ and $\mcs$
\cite[Theorem~9.1, p.~39]{CDZ}; their proof associates gadget existence with triviality of $J$ in
the solution group of a linear system \cite[pp.~39--40]{CDZ}, while the predicate it starts from,
nontriviality of $J$, is $\coRE$-complete \cite[Theorem~9.2(iii), p.~39]{CDZ}. Their Question~1
asks for a separation between $\mcs$- and $\mqc$-gadgets, for an unconditional separation between
$\mqc$- and $\mqa$-gadgets, and for similar separations in the oracular framework
\cite[Question~1, p.~39]{CDZ}; their Question~2 asks whether analogous hardness results hold in the
oracular framework and for upper bounds on the complexity of deciding the existence of a gadget
\cite[Question~2, p.~40]{CDZ}.

For constraint systems themselves the models are compared by Paddock and Slofstra. They identify
perfect classical, quantum, quantum approximable and commuting operator strategies of the game of a
Boolean constraint system with contexts, in which constants may occur in scopes, with
$*$-homomorphisms of its algebra into $\C$, into some $\Mat d$ with $d\ge1$, into an ultrapower
of $\mathcal R$, and with tracial states, respectively \cite[Theorem~3.11, p.~11]{PS};
they give a binary linear system with an ultrapower representation and no matrix representation, a
Boolean constraint system with a tracial state and no ultrapower representation, and a constraint
system whose algebra has a representation in a nonzero C*-algebra and no tracial state
\cite[Examples~4.1 and~4.2 and Proposition~4.5, p.~15]{PS}; and for a finite Boolean constraint
language that is not bijunctive, Horn or dual Horn they prove that matrix satisfiability is
undecidable and in $\RE$, ultrapower satisfiability $\coRE$-hard and in $\PiTwo$, and tracial, C*
and algebraic satisfiability $\coRE$-complete \cite[Theorem~5.11, p.~23]{PS}, and conjecture
completeness in the first two cases \cite[Conjecture~5.12, p.~24]{PS}, after recording that for
arbitrary Boolean constraint systems matrix satisfiability is $\RE$-complete and, by Mousavi,
Nezhadi and Yuen, ultrapower satisfiability is $\PiTwo$-complete \cite[p.~24]{PS}.

This paper answers Question~1 of \cite{CDZ} for the classes defined below, and for Question~2 it
proves hardness in both frameworks and upper bounds for gadget existence on a fixed output
signature of five binary relations.

\subsection{Frameworks, five classes and the classification}

We write $o=0$ for the ordinary and $o=1$ for the oracular framework and $\Gad QoA$ for the
existence of a commutativity gadget for a finite structure $A$, for a class $Q$ of C*-algebras, in
the framework $o$ (\cref{def:gadget}). The five classes (\cref{def:models}) are the nonzero
finite-dimensional C*-algebras ($\mq$), the nonzero C*-algebras that have a map into bounded families of
matrices along an ultrafilter on an index set of the universe that is a unital $*$-homomorphism up
to null families and is null only at $0$ ($\mqa$), the nonzero C*-algebras with a faithful tracial state ($\mft$), the C*-algebras with a
tracial state ($\mqc$) and the nonzero C*-algebras ($\mcs$). The class $\mqc$ is that of
\cite[p.~15]{CDZ}, with a trace that need not be faithful. Every theorem is stated for a fixed
universe of sets, in which the algebras are taken (\cref{sec:defs}).

A structure is coded by its size and the list of its relations (\cref{def:code}); $\Pc Qo(c)$
says that the structure $\Ac c$ of the code $c$ satisfies $\Gad Qo{\Ac c}$, $\Ffive(c)$ says that
$\Ac c$ has exactly five relations, all binary, and $\Ttwo(c)$ that all its relations have arity at
most two. Hardness on $\Ffive$ is hardness under computable many-one reductions whose values are
codes in $\Ffive$ (\cref{def:arith}). \Cref{tab:classification} collects the classification proved
in \cref{thm:complexity}.

\begin{table}[ht]
\centering
\renewcommand{\arraystretch}{1.3}
\caption{The complexity of gadget existence, for both $o\in\{0,1\}$ (\cref{thm:complexity}).
Hardness is on $\Ffive$.}\label{tab:classification}
\begin{tabular}{llll}
\hline
Predicate & In & Hard for & Not in\\
\hline
$\Pc{\mq}o$ & $\coRE$ & $\coRE$ & $\RE$\\
$\Pc{\mqa}o$ & $\PiThree$ & $\RE$, $\coRE$ & $\RE$, $\coRE$\\
$\Pc{\mft}o$, $\Pc{\mqc}o$, $\Pc{\mcs}o$ & $\PiTwo$ & $\RE$ & $\coRE$\\
$\Pc Q1$, $\Ttwo\wedge\Pc Q0$ ($Q=\mqc,\mcs$) & $\RE$ & $\RE$ & $\coRE$\\
\hline
\end{tabular}
\end{table}

\subsection{The reduction and the hierarchy}

To a constraint system $I$ (\cref{def:gadget}) and a bijection $e$ from the finite set $\BConst I$ of
constants of \cref{def:bi-tables} onto $\nset{N_I}$ we attach a structure $\BI Ie$ over the signature
$\sigfive$ of five binary symbols (\cref{def:bi-tables,def:bi}). Its elements are base elements,
namely the variables of $I$, a variable $z_\gamma$ for each constraint, two Boolean variables, a
switch and constants, together with the rows of a finite list of tables: one table of each variable,
one table of each position of each constraint, and the tables $\tNOT$, $\tAND$ and a multiplexer
$\tM$. The relation $R_0$ is the successor chain of the constants in the order $e$, and
$R_1,\dots,R_4$ are the graphs of four coordinate maps. For a class $Q$, $\Char QIe$ is the
conjunction of four statements (\cref{def:charfor}): $I$ has an operator solution in an algebra of
$Q$ exactly when $\BI Ie$ has a nonclassical oracular quantum endomorphism in an algebra of $Q$,
exactly when $\BI Ie$ has no oracular gadget for $Q$, exactly when it has no ordinary gadget for $Q$;
and if $I$ has no such solution, every ordinary quantum homomorphism from a finite power of $\BI Ie$
to $\BI Ie$ in an algebra of $Q$ is classical.

\begin{theorem}\label{thm:bi}
For every constraint system $I$, every bijection $e\colon\BConst I\to\nset{N_I}$ and every
$Q\in\{\mq,\mqa,\mft,\mcs\}$, the statement $\Char QIe$ holds. Moreover, for $o\in\{0,1\}$,
$\Gad Qo{\BI Ie}$ holds if and only if $\Sol QI$ does not hold, and $\Gad{\mqc}o{\BI Ie}$ holds if
and only if $\Sol{\mcs}I$ does not hold.
\end{theorem}

\Cref{sec:reduction} proves the theorem. For every $I$ and $e$, every $o\in\{0,1\}$ and every
C*-algebra $\Alg$ with $1\ne0$ there is no quantum homomorphism $\Pow{\BI Ie}\varnothing\qto o\BI Ie$
in $\Alg$, since $\Rel{R_0}{\BI Ie}$ contains no pair $(a,a)$.

\begin{theorem}\label{thm:hierarchy}
\leavevmode
\begin{enumerate}[label=(\roman*)]
\item For every $o\in\{0,1\}$, every signature $\sigma$ and every structure $A$ over $\sigma$,
$\Gad{\mcs}oA$ holds if and only if $\Gad{\mqc}oA$ holds, and
$\Gad{\mcs}oA\Rightarrow\Gad{\mft}oA\Rightarrow\Gad{\mqa}oA\Rightarrow\Gad{\mq}oA$.
\item There is a structure $A$ over $\sigfive$ such that for both $o\in\{0,1\}$, $\Gad{\mft}oA$
holds and neither $\Gad{\mqc}oA$ nor $\Gad{\mcs}oA$ holds.
\item There is a structure $A$ over $\sigfive$ such that for both $o\in\{0,1\}$, $\Gad{\mqa}oA$
holds and $\Gad{\mft}oA$ does not hold.
\item There is a structure $A$ over $\sigfive$ such that for both $o\in\{0,1\}$, $\Gad{\mq}oA$
holds and $\Gad{\mqa}oA$ does not hold.
\end{enumerate}
\end{theorem}

\begin{proof}
(i) The equivalence and the first implication are \cref{thm:tracial}(i). By
\cref{cor:canonical-test}(i), for each of the five classes $Q$ the statement $\Gad QoA$ holds if and
only if every quantum homomorphism from the test power of $A$ to $A$ in the framework $o$ in an
algebra of $Q$ is classical. This condition passes from a class to every smaller class, and every
algebra of $\mqa$ is in $\mft$ and every algebra of $\mq$ is in $\mqa$ (\cref{prop:ultraproduct});
this gives the second and the third implication. (ii) Take $A=\BI{\Ith}e$ for a bijection $e$ and
apply \cref{thm:tracial}(iv). (iii) and (iv) Take $A=\BI Ie$ for the systems $I$ of
\cref{thm:separation}(ii) and (i) and a bijection $e$.
\end{proof}

\begin{corollary}\label{cor:faithful}
\leavevmode
\begin{enumerate}[label=(\roman*)]
\item For every constraint system $I$, $\Sol{\mqc}I$ holds if and only if $\Sol{\mft}I$ holds.
\item For every bijection $e\colon\BConst{\Ith}\to\nset{N_{\Ith}}$, the statement
$\Char{\mqc}{\Ith}e$ does not hold.
\end{enumerate}
\end{corollary}

\begin{proof}
(i) A faithful tracial state is a tracial state, so $\Sol{\mft}I$ implies $\Sol{\mqc}I$. Conversely
let $p$ be an operator solution of $I$ in a C*-algebra $\Alg$ with a tracial state $\tau$. Let
$\pi\colon\Alg\to\Bop H$ be the Gelfand--Naimark--Segal representation of $\tau$, with the vectors
$[a]$, $a\in\Alg$, and let $\mathcal C$ be the closure of the span of the operators
$(\pi(a)\otimes1)(1\otimes\pi(b))$, $a,b\in\Alg$, on the completed tensor product $H\otimes H$,
which is the algebra $\mathcal C_{\tau,\tau}$ of the construction in the proof of \cref{lem:corners}. The map
$L(a)=\pi(a)\otimes1$ is a unital $*$-homomorphism $\Alg\to\mathcal C$, so the family $L(p)$ is an
operator solution of $I$ in $\mathcal C$. Let $\xi=[1]\otimes[1]$ and $\omega(T)=\lst{\xi,T\xi}$.
Then $\omega(1)=1$, so $\mathcal C$ is nonzero, $\omega(T^*T)=\nrm{T\xi}^2\ge0$, and
$\omega((\pi(a)\otimes1)(1\otimes\pi(b)))=\tau(a)\tau(b)$; as $\tau$ is tracial, $\omega$ is tracial
on the span and, by continuity, on $\mathcal C$. It is faithful: if $\omega(T^*T)=0$, then
$\omega(TT^*)=0$, and for every $S\in\mathcal C$ traciality gives
$\nrm{TS\xi}^2=\omega((TS)^*TS)=\omega(TS(TS)^*)=\nrm{S^*T^*\xi}^2\le\nrm S^2\,\omega(TT^*)=0$; the vectors $S\xi$, which include all
$[a]\otimes[b]$, are dense, so $T=0$. Hence $\Sol{\mft}I$ holds.

(ii) If $\Char{\mqc}{\Ith}e$ held, its second statement and the absence of an oracular
$\mqc$-gadget for $\BI{\Ith}e$ (\cref{thm:tracial}(iv)) would give an operator solution of $\Ith$ in
an algebra with a tracial state, against \cref{thm:tracial}(iii).
\end{proof}

Thus $\Char QIe$ holds for all $I$ and $e$ when $Q$ is $\mq$, $\mqa$, $\mft$ or $\mcs$
(\cref{thm:bi}) and fails at $\Ith$ when $Q=\mqc$: on $\BI Ie$ the $\mqc$-gadgets follow solvability
in $\mcs$ (\cref{thm:bi}), while solvability in $\mqc$ is solvability in $\mft$ (\cref{cor:faithful}(i)).

\Cref{thm:tracial} in \cref{sec:tracial} and \cref{thm:separation} in \cref{sec:separations} give
(ii) to (iv) of \cref{thm:hierarchy} for every bijection $e$ and with the solvability of the input
systems. The witness of \cref{thm:separation}(i) in the proof is the system $K$ of
\cref{def:systemk}, and that of \cref{thm:separation}(ii) is the Boolean system of a synchronous game
(\cref{def:gamesystem}). \Cref{tab:witnesses} gives the explicit input systems, together with a
smaller system $\Ith'$ that serves for \cref{thm:hierarchy}(ii) as $\Ith$ does
(\cref{prop:ithreep}); their sizes concern the systems, and \cref{prop:bi-size} gives those of the
structures $\BI Ie$.

\begin{table}[ht]
\centering
\renewcommand{\arraystretch}{1.3}
\caption{The explicit input systems of the separations; every constraint has arity $3$, and every
constraint of $K$ allows exactly the tuples $t\in\{0,1\}^3$ with $t_0+t_1+t_2\equiv b\pmod 2$ for
some $b\in\{0,1\}$ that depends on the constraint.}\label{tab:witnesses}
\begin{tabular}{lllp{0.4\textwidth}}
\hline
System & Variables & Constraints & Solvability\\
\hline
$\Ith$ (\cref{def:ithree}) & $27$ & $19$ & solution in $\MatA6{\Bop{\ltwo}}$, none in an algebra with a tracial state\\
$\Ith'$ (\cref{def:ithreep}) & $23$ & $17$ & solution in $\Bop{\ltwo}$, none in an algebra with a tracial state\\
$K$ (\cref{def:systemk}) & $96$ & $70$ & $\Sol{\mqa}K$, not $\Sol{\mq}K$\\
\hline
\end{tabular}
\end{table}

\subsection{The commutator ideal and the norm gap}

For structures $X$ and $A$ over $\sigma$ and $o\in\{0,1\}$, the ring $\DAlg oXA$ is presented by
the generators $\gen xa$ and the relations of quantum homomorphisms in the framework $o$, with the
forbidden products imposed in both orders; $\Lid oXA$ is its two-sided ideal generated by the
commutators of two generators and $\Lsq L$ the ideal generated by the products of two elements of
$L$ (\cref{def:dalg}). Two homomorphisms $\alpha,\beta\colon X\to A$ split if the elements at which
they differ fall into two nonempty parts with no constraint of $X$ joining them
(\cref{def:split}), and $\maxc p$ is the largest norm of a commutator of two entries of $p$
(\cref{def:maxcomm}).

\begin{theorem}\label{thm:gap}
Let $\sigma$ be a signature, $X$ and $A$ structures over $\sigma$ and $o\in\{0,1\}$, and if $o=0$
assume that every symbol of $\sigma$ has arity at most $2$. Let $N$ be the statement that for all
homomorphisms $\alpha,\beta\colon X\to A$ the pair $(\alpha,\beta)$ does not split, that is,
$\Splits o\alpha\beta$ does not hold, and put $L=\Lid oXA$. Then:
\begin{enumerate}[label=(\roman*)]
\item $N$ holds if and only if $L=\Lsq L$;
\item $N$ holds if and only if there is a real number $C\ge1$ such that $\maxc p\le C\maxc p^2$ for
every C*-algebra $\Alg$ and every quantum homomorphism $p\colon X\qto oA$ in $\Alg$;
\item if there are homomorphisms $\alpha,\beta\colon X\to A$ such that $\Splits o\alpha\beta$
holds, then for every real number $t$ with $0\le t\le1/2$ there is a quantum homomorphism
$p\colon X\qto oA$ in $\Mat2$ with $\maxc p=t$.
\end{enumerate}
\end{theorem}

In (ii) the C*-algebras range over all C*-algebras of the universe, the zero algebra included. The
values in (iii) are all that occur: for projections $P,Q$ of a C*-algebra,
$\nrm{PQ-QP}\le1/2$, since $PQ-QP=\frac14(UV-VU)$ for the unitaries $U=2P-1$ and $V=2Q-1$; hence
$0\le\maxc p\le1/2$ for every quantum homomorphism $p\colon X\qto oA$ in a C*-algebra. Moreover
$\maxc p=0$ for every family $p$ of elements of $\Mat1$.

\subsection{The complexity of recognition}

\begin{theorem}\label{thm:complexity}
\leavevmode
\begin{enumerate}[label=(\roman*)]
\item For every $o\in\{0,1\}$, $\Pc{\mq}o$ is in $\coRE$, is not in $\RE$, is $\coRE$-hard on
$\Ffive$, and for every predicate $C$ on $\Code$ is not $\RE$-hard on $C$.
\item For every $o\in\{0,1\}$, $\Pc{\mqa}o$ is in $\PiThree$, is $\coRE$-hard on $\Ffive$ and
$\RE$-hard on $\Ffive$, and is neither in $\RE$ nor in $\coRE$.
\item For every $o\in\{0,1\}$ and $Q\in\{\mft,\mqc,\mcs\}$, $\Pc Qo$ is in $\PiTwo$, is $\RE$-hard
on $\Ffive$ and is not in $\coRE$.
\item For $Q\in\{\mqc,\mcs\}$ and for $P$ either $\Pc Q1$ or the predicate
$c\mapsto\Ttwo(c)\wedge\Pc Q0(c)$, the predicate $P$ is in $\RE$, is not in $\coRE$, is $\RE$-hard
on $\Ffive$, and for every predicate $C$ on $\Code$ is not $\coRE$-hard on $C$.
\item For every predicate $S$ on $\N$ in $\RE$ there is a computable map $f\colon\N\to\Code$ such
that for every $n\in\N$, $\Ffive(f(n))$ holds and for both $o\in\{0,1\}$ and every
$Q\in\{\mqa,\mft,\mqc,\mcs\}$, $S(n)$ holds if and only if $\Pc Qo(f(n))$ holds. For every
predicate $S$ on $\N$ in $\coRE$ there is a computable map $f\colon\N\to\Code$ such that for every
$n\in\N$, $\Ffive(f(n))$ holds and for both $o\in\{0,1\}$ and every $Q\in\{\mq,\mqa\}$, $S(n)$
holds if and only if $\Pc Qo(f(n))$ holds.
\end{enumerate}
\end{theorem}

So gadget existence is $\coRE$-complete for $\mq$ in both frameworks, and $\RE$-complete for
$\mqc$ and $\mcs$ in the oracular framework and, in the ordinary framework, on the structures whose relations have arity at
most two, under computable many-one reductions with values in $\Ffive$, and one reduction serves
both frameworks and several classes. Call a predicate $P$ on $\Code$ decidable if some computable map
$f\colon\Code\to\{0,1\}$ has $f(c)=1$ exactly when $P(c)$ holds, and write $\Ffive\wedge P$ for
$c\mapsto\Ffive(c)\wedge P(c)$. The predicate $\Ffive$ is decidable, and for every $o\in\{0,1\}$
the predicate $\Ffive\wedge\Pc{\mq}o$ is in $\coRE$, is $\coRE$-hard on $\Ffive$ and is not in
$\RE$, the predicate $\Ffive\wedge\Pc{\mqa}o$ is in $\PiThree$, is $\coRE$-hard and $\RE$-hard on
$\Ffive$ and is neither in $\RE$ nor in $\coRE$, the predicate $\Ffive\wedge\Pc{\mft}o$ is in
$\PiTwo$, is $\RE$-hard on $\Ffive$ and is not in $\coRE$, for $Q\in\{\mqc,\mcs\}$ the predicate
$\Ffive\wedge\Pc Qo$ is in $\PiTwo$ and in $\RE$, is $\RE$-hard on $\Ffive$ and is not in $\coRE$,
and for none of the five classes $Q$ is $\Ffive\wedge\Pc Qo$ decidable.

\subsection{The two central constructions}

\paragraph{The block decomposition of $\BI Ie$.} Pinning two tuples in commuting copies turns a
nonclassical quantum homomorphism from the test power $\Pow A{\Dom A\times\Dom A}$ into a failure of
every candidate gadget, so that a gadget exists exactly when every quantum homomorphism from the
test power is classical (\cref{def:testpower,prop:testpower}). On $\BI Ie$ the chain $R_0$ and the
graphs of the coordinate maps make every quantum homomorphism from a power of $\BI Ie$ preserve the
constants and the tables. Every ordinary quantum homomorphism from a power decomposes into
orthogonal coordinate blocks. Each block on which the switch has a nonzero coloured component gives
a solution of $I$ in a nonzero corner. In the absence of solutions all blocks therefore act by
coordinate evaluation (\cref{prop:unsolvable}); for $\mft$ and $\mqa$ the corner keeps a faithful
trace and a matrix model. Conversely an operator solution and two noncommuting projections in
$\Mat2$ give a nonclassical oracular endomorphism of $\BI Ie$ that excludes gadgets of both kinds
(\cref{prop:solvable}), and a product with an algebra carrying a tracial state shows that
$\mqc$-gadgets are $\mcs$-gadgets (\cref{prop:testpower-b}).

\paragraph{A single certificate.} A $\PiTwo$ bound for $\mcs$, $\mqc$ and $\mft$ comes from
positivity: a gadget exists if and only if, for every $h$, certificates bound the commutators of
two entries of every quantum homomorphism from the test power (\cref{def:certificate,prop:pitwo}).
For $\mcs$, the certificates at level $h$ bound $\nrm{\comm{p_{x,a}}{p_{y,b}}}^2$ by $1/h$ in every
representation. For $\mft$, the corresponding certificates bound
$\tau(\comm{p_{x,a}}{p_{y,b}}^*\comm{p_{x,a}}{p_{y,b}})$ by $1/h$ for every tracial state $\tau$.
Faithfulness converts vanishing of the latter quantity into vanishing of the commutator. For $\mqc$
we use the equality of gadget existence with $\mcs$. For $\mcs$ and $\mqc$, in the oracular
framework or with arities at most two, \cref{thm:gap} applied to the test power and its target shows
that if a gadget exists, then there is a number $N$ such that every commutator of two generators is
a sum of at most $N$ terms, each a power of $i$ times a product of words in the generators with
two commutators of generators, modulo the defining relations. Then $\maxc p\le N\maxc p^2$ for every quantum
homomorphism $p$, and a single certificate at a level $h>N^2$ forces $\maxc p=0$. One finite datum,
the identities together with the certificates at one level, therefore certifies a gadget
(\cref{def:enumtest,prop:single-cert}), and this gives the $\RE$ bounds of \cref{thm:complexity}.

\subsection{Earlier work}

\paragraph{The reduction.} The proof of Theorem~9.1 in \cite[p.~40]{CDZ} starts from a linear
system over $\F_2$ and constructs a relational structure that has a $\mq$-gadget in the ordinary
framework if and only if the central element $J$ of the solution group is trivial in every
finite-dimensional representation, and treats $\mqa$, $\mqc$ and $\mcs$ in the same way. In
\cref{thm:bi} the input is an arbitrary finite constraint system, the condition is its solvability
in the class, the output signature is fixed, and the same structure serves both frameworks. The
criteria of \cite{CDZ} and \cite{CJM} recalled above reduce gadget existence to the classicality, respectively the noncontextuality, of
quantum polymorphisms; for the five classes, \cref{sec:reduction} proves that a gadget exists if
and only if every quantum homomorphism from the test power is classical
(\cref{prop:testpower,cor:canonical-test}).

\paragraph{The tracial classes.} The equality of $\mqc$- and $\mcs$-gadgets answers the first part
of \cite[Question~1]{CDZ} in both frameworks: there is no separation. Writing $\GadCl Q^o$ for the class of structures that have a
commutativity gadget for $Q$ in the framework $o$, \cref{thm:hierarchy} gives for both
$o\in\{0,1\}$
\[
\GadCl{\mcs}^o=\GadCl{\mqc}^o\subsetneq\GadCl{\mft}^o\subsetneq\GadCl{\mqa}^o\subsetneq\GadCl{\mq}^o.
\]

\paragraph{The separations.} For the classes of \cref{def:models}, \cref{thm:separation} gives on
the structures $\BI Ie$, in both frameworks, the two kinds of separation stated in
\cite[Theorem~8.1]{CDZ}, the second unconditionally and with $\mft$ in place of $\mqc$. For its first part, Slofstra constructs a solution group whose
central element is trivial in every finite-dimensional representation and nontrivial in an
approximate one \cite[Proposition~5.1 and Lemmas~5.3 and~5.4, pp.~22--24]{Slo}, and records $235$
variables and $184$ equations for the linear system of the proof of his Theorem~1.1
\cite[Remark~5.5, p.~25]{Slo}; the system $K$ follows his group, and what is ours is its
involutory presentation with $96$ variables and $70$ ternary parity constraints
(\cref{tab:witnesses}) and its explicit approximating permutations. Kim, Paulsen and Schafhauser
characterise perfect $\mqa$ play of synchronous games by representations into $\mathcal R^\omega$
\cite[Corollary~3.7, p.~9]{KPS} and state that $C_q^s(m,2^n)=C_{qs}^s(m,2^n)\ne C_{qa}^s(m,2^n)$
for sufficiently large $m,n$ \cite[Corollary~4.6, p.~15]{KPS}. The second separation is proved
directly from the attained separation of Levene's Lean library, a synchronous game of quantum value
at most $1/2$ with a synchronous tracial strategy of value $1$
\cite[\texttt{NonmatricialTrace/Main.lean}, line~40]{Levene}, and his matrix deformation lemma
\cite[\texttt{NonmatricialTrace/KPS/ApproxMatricial.lean}, line~1089]{Levene}, independently of the
group constructions; Ji, Natarajan, Vidick, Wright and Yuen state a game with entangled value at
most $1/2$ and commuting operator value $1$ \cite[Theorem~12.10, p.~196]{JNVWY}.

\paragraph{Recognition.} We give a reduction independent of that of \cite[Theorem~9.1]{CDZ}, one
for several classes and both frameworks at once (\cref{thm:complexity}(v)), and prove the $\RE$
upper bounds for $\mqc$ and $\mcs$ for oracular structures and for ordinary structures of arity at
most two (\cref{thm:complexity}(iv)). Mousavi, Nezhadi and Yuen show that deciding whether a
nonlocal game has quantum value exactly $1$ is $\PiTwo$-complete; their hardness proof produces
synchronous games whose synchronous quantum value is $1$ exactly when a given $\PiTwo$ sentence
holds \cite[Lemma~6.7 and Theorem~6.9, pp.~86--87]{MNY}. Conjecture~5.12 of \cite{PS} fixes an
input constraint language, whereas \cref{thm:complexity} fixes the signature of the output
structures. Fritz asks whether there is an algorithm deciding commutativity of the C*-algebra of a
finite hypergraph \cite[Problem~3.12, p.~16]{Fritz}.

\paragraph{The hardness inputs.} The $\coRE$-hardness uses the computable map from programs to
games of \cite[Theorem~12.6, p.~193]{JNVWY}, which sends a program that halts on the
empty input to a game of entangled value $1$ that has a finite-dimensional projective, consistent
and commuting strategy winning with certainty (a notion that implies synchronicity there), and one
that does not halt to a game of value at most $1/2$; batch \texttt{B0127} proves this map from the
compression and halting interfaces of the Lean library MIPRE \cite{MIPRE}, which contains the Lean
proof of quantum parallel repetition of \cite{TenProofs} and uses the low individual degree test of
the library MIPStarRE \cite{MIPStarRE} of Lu, Deng, Zhu and Ji \cite{Lu}. The $\RE$-hardness goes
through counter programs and solvable groups. Our counter programs adapt the machine groups of
Kharlampovich, Myasnikov and Sapir \cite[Lemma~4.1 and relations G1--G8, pp.~19--20; Lemma~4.5,
p.~21; equation~(13), p.~23]{KMS}, including the propagation lemma that they credit to Baumslag and
Remeslennikov \cite[Lemma~4.1, p.~19]{KMS} and their three-coordinate action, and Slofstra's
passage through conjugacy presentations \cite[Section~4]{Slo}. Slofstra encodes membership in an
$\RE$ set by an equality in a finitely presented solvable group, by a theorem that he attributes
to Kharlampovich, Myasnikov and Sapir \cite[Theorem~6.1, pp.~25--26]{Slo},
and builds solution groups in which the encoding word is trivial on membership and remains
nontrivial in approximate representations off it \cite[proof of Proposition~6.3, pp.~28--29]{Slo}.

\paragraph{Comparisons.} A related result on commutativity is the Adian--Rabin theorem of van
Dobben de Bruyn and Slofstra for quantum automorphism groups of graphs: a property held by the
quantum automorphism group of some graph is $\RE$-hard and undecidable if some other graph has a
cocommutative quantum automorphism group that is no Hopf $*$-subalgebra of any positive instance,
and commutativity of the Hopf $*$-algebra of the quantum automorphism group is among the listed
properties \cite[Theorem~1.1 and the following paragraph, p.~2]{DS}. There the input is a graph and
the question concerns its quantum automorphism group; here the input is a relational structure and
the question concerns the quantum homomorphisms from its powers. Ciardo, Hebbeker, Joubert,
Krei{\ss} and Mottet prove $\RE$-completeness of quantum homomorphism to a fixed Kneser or
$q$-Kneser graph and to the complement of a fixed Johnson, Grassmann or Hamming graph, in stated
ranges of the parameters \cite[Theorem~1.1, p.~4]{CHJKM}; there the target is fixed, here the
signature. Culf obtains $\RE$-completeness of the succinct entangled constraint satisfaction
problem with target $K_n$, $n\ge3$, in the non-oracular framework, at completeness one and some
soundness $s<1$, and $\coRE$-completeness of its commuting operator version, via polynomial-time
reductions \cite[Corollary~5.2, p.~26]{Culf}. Douglas and Mghirbi prove that the existence of a
perfect strategy of a nonlocal game with a finite or semifinite von Neumann host and a normal state,
which need not be tracial, is $\Sigma^0_2$-complete, while for a host of a fixed type
$\mathrm{III}_\lambda$ it is $\Pi^0_1$-complete \cite[Theorem~B, p.~3]{DM}, and Lin proves
$\mathrm{MIP}^{co}=\coRE$ \cite[Theorem~1.1, p.~5]{Lin}; these concern strategies of games, while
$\Pc Qo$ is a statement on all quantum homomorphisms after pinning.

\paragraph{What is new.} New are the reduction of \cref{thm:bi}, from arbitrary finite constraint
systems to structures over five binary relations, valid for $\mq$, $\mqa$, $\mft$ and $\mcs$ and
with the same structure in both frameworks; the common witnesses over $\sigfive$ for both frameworks of
\cref{thm:hierarchy}(ii) to (iv); the equality of $\mqc$- and $\mcs$-gadgets
(\cref{thm:hierarchy}(i)); the characterisation of the norm gap by splitting and by the commutator
ideal (\cref{thm:gap}); and the single finite certificate for $\mcs$-gadgets
(\cref{prop:single-cert}). The classification of \cref{thm:complexity} follows from these
together with the upper bounds of \cref{sec:positivity,sec:upper} and the hardness reductions of
\cref{sec:corehard}.

\paragraph{Formal verification.} Every numbered statement is formalised in Lean~4 with Mathlib: in
batches \href{https://github.com/clareLab/math/tree/\rev/batches/B0060}{\texttt{B0060}} (commit
\href{https://github.com/clareLab/math/tree/\rev}{\texttt{\StrLeft{\rev}{8}}}) and
\href{https://github.com/clareLab/math/tree/\revB/batches/B0127}{\texttt{B0127}} (commit
\href{https://github.com/clareLab/math/tree/\revB}{\texttt{\StrLeft{\revB}{8}}}) of the repository
\cite{clarelab2026math}, published by the author, where the first assertion of \cref{thm:bi} combines the
result \texttt{R0126} with the case $\mqa$ of the result \texttt{R0306}, \cref{thm:tracial,thm:gap}
are the results \texttt{R0127} and \texttt{R0128}, \cref{thm:separation} is the result
\texttt{R0307}, and items (i) to (iv) of \cref{thm:complexity} are the result \texttt{R0308}, and in
the Lake projects
\href{https://github.com/yifen9/math/tree/main/papers/P0025/lean}{\texttt{papers/P0025/lean}} and
\href{https://github.com/yifen9/math/tree/main/papers/P0025/lean-complexity}{\texttt{papers/P0025/lean-complexity}}
of \cite{li2026math}. Batch \texttt{B0127} ships, under the Apache License~2.0, the libraries MIPRE
\cite{MIPRE}, MIPStarRE \cite{MIPStarRE} and NonmatricialTrace \cite{Levene} and one file of
Mathlib \cite{Mathlib}. \Cref{app:lean} lists the declarations of every numbered statement.

\section{Structures, quantum homomorphisms and gadgets}\label{sec:defs}

This section fixes the conventions and defines finite structures and their quantum homomorphisms in
the two frameworks, the five classes of C*-algebras, commutativity gadgets, constraint systems and
their operator solutions. The structures $\BI Ie$ are defined in \cref{sec:reduction}, the system
$\Ith$ in \cref{sec:tracial}, the ring and the commutator norm of \cref{thm:gap} in \cref{sec:gap},
and the coding of structures with the classes of predicates of \cref{thm:complexity} in
\cref{sec:positivity}.

\subsection{Conventions}

For $n\in\N$ we write $\nset n=\{0,1,\dots,n-1\}$. A tuple of length $r$ in a set $X$ is a map
$t\colon\nset r\to X$, written $t=(t_0,\dots,t_{r-1})$; its entries are numbered from $0$. The four
coordinate maps of \cref{def:bi}, the three blocks of $\Ith$, their seven auxiliary variables and
their six scopes in \cref{def:ithree} carry subscripts starting at $1$. Products of finitely many
ring elements are taken in the order of their indices, $\prod_{i=0}^{r-1}a_i=a_0a_1\cdots a_{r-1}$,
and the empty product is $1$. Elements $a,b$ of a ring commute if $ab=ba$, and
$\comm ab=ab-ba$. We write $o\in\{0,1\}$ for the framework, $o=0$ for the ordinary and $o=1$ for the
oracular one, and identify the Boolean values false and true with $0$ and $1$.

Rings and ring homomorphisms are unital. In a complex $*$-algebra the involution is conjugate
linear. A quotient by zero in a real or complex expression has value zero unless positive
denominators are stipulated. Subtraction of natural numbers is truncated at zero, so that $m-n$
denotes $\max(m-n,0)$ for $m,n\in\N$, and $0^0=1$.

A ring with involution is a ring $\Alg$ with an additive, antimultiplicative involution
$a\mapsto a^*$. An element $p$ of it is a projection if $p^2=p=p^*$. A C*-algebra is a complex
Banach algebra $\Alg$ with unit and an involution $a\mapsto a^*$ that is conjugate linear and
antimultiplicative and satisfies $\nrm{a^*a}=\nrm a^2$; the zero algebra is a C*-algebra, and
$\Alg$ is nonzero if $0\ne1$ in $\Alg$. For $d\in\N$, $\Mat d$ is the C*-algebra of complex $d\times d$ matrices with the operator norm,
and $\Tr$ is the trace of a matrix. For a Hilbert space $H$, $\Bop H$ is the C*-algebra of bounded
linear operators on $H$, and $\MatA 6{\Bop H}$ is the C*-algebra of $6\times6$ matrices over $\Bop H$
acting on the sum of six copies of $H$.

Every theorem of this paper is stated for a fixed universe $\mathcal U$ of sets, chosen separately
for each theorem. The C*-algebras over which the classes of \cref{def:models}, the
existence of solutions and gadgets and the universal statements of the theorems quantify are
elements of $\mathcal U$, and so is the index set of the ultrafilter in \cref{def:models}(v).
Signatures, structures, constraint systems and the finite index sets $J$ of powers are taken from
the smallest universe; in particular a structure, as the first component of a gadget in
\cref{def:gadget}, is taken from it.

\subsection{Structures and quantum homomorphisms}

\begin{definition}\label{def:structure}
A \emph{signature} $\sigma$ consists of a finite set $\Sym_\sigma$ of \emph{symbols} and, for each
$R\in\Sym_\sigma$, an \emph{arity} $\ar R\in\N$. A \emph{structure} $A$ over $\sigma$ consists of a
finite set $\Dom A$, its \emph{carrier}, and for each $R\in\Sym_\sigma$ a set
$\Rel RA$ of tuples $t\colon\nset{\ar R}\to\Dom A$. For a structure $A$ over $\sigma$ and a finite
set $J$, the \emph{power} $\Pow AJ$ is the structure over $\sigma$ with carrier the set of maps
$J\to\Dom A$ in which a tuple $t\colon\nset{\ar R}\to(J\to\Dom A)$ belongs to $\Rel R{\Pow AJ}$ if
and only if for every $j\in J$ the tuple $(t_0(j),\dots,t_{\ar R-1}(j))$ belongs to $\Rel RA$.
Let $X$ and $A$ be structures over $\sigma$. A map $f\colon\Dom X\to\Dom A$ is a
\emph{homomorphism} if $f\circ t\in\Rel RA$ for every $R\in\Sym_\sigma$ and every
$t\in\Rel RX$. Let $o\in\{0,1\}$ and let $\Alg$ be a ring with involution. A family
$p=(p_{x,a})_{x\in\Dom X,\,a\in\Dom A}$ of elements of $\Alg$ is a \emph{quantum homomorphism} from
$X$ to $A$ in the framework $o$, written $p\colon X\qto oA$, if
\begin{enumerate}[label=(\roman*)]
\item every $p_{x,a}$ is a projection;
\item $\sum_{a\in\Dom A}p_{x,a}=1$ for every $x\in\Dom X$;
\item for every $R\in\Sym_\sigma$, every $t\in\Rel RX$ and every tuple
$s\colon\nset{\ar R}\to\Dom A$ with $s\notin\Rel RA$,
\[
\prod_{i=0}^{\ar R-1}p_{t_i,s_i}=p_{t_0,s_0}p_{t_1,s_1}\cdots p_{t_{\ar R-1},s_{\ar R-1}}=0;
\]
\item if $o=1$, then $p_{t_i,a}$ and $p_{t_j,b}$ commute for every $R\in\Sym_\sigma$, every
$t\in\Rel RX$, all $i,j\in\nset{\ar R}$ and all $a,b\in\Dom A$.
\end{enumerate}
For sets $P$ and $V$ and a set $\Alg$ with a multiplication, a family $(p_{x,a})_{x\in P,\,a\in V}$
of elements of $\Alg$ is \emph{classical} if $p_{x,a}$ and $p_{y,b}$ commute for all
$x,y\in P$ and $a,b\in V$.
\end{definition}

\subsection{Five classes of C*-algebras, gadgets and constraint systems}

\begin{definition}\label{def:models}
Let $\Alg$ be a C*-algebra. A complex linear map $\tau\colon\Alg\to\C$ is a \emph{tracial state}
if $\tau(1)=1$, $\tau(a^*a)$ is a nonnegative real number for every $a\in\Alg$, and
$\tau(ab)=\tau(ba)$ for all $a,b\in\Alg$. For $d\ge1$ and $y\in\Mat d$ let $\hs dy=\Re\Tr(y^*y)/d$,
and let $\hs0y=0$. Let $\iota$ be a set, $U$ an ultrafilter on $\iota$ and $d\colon\iota\to\N$. A
family $x=(x_i)_{i\in\iota}$ with $x_i\in\Mat{d_i}$ is \emph{null} along $(U,d)$ if $\hs{d_i}{x_i}$
tends to $0$ along $U$, that is, if for every $\varepsilon>0$ the set of $i\in\iota$ with
$\abs{\hs{d_i}{x_i}}<\varepsilon$ belongs to $U$. Families are added, multiplied, scaled and
adjoined coordinatewise. A \emph{class} is a predicate on the C*-algebras that are elements of
$\mathcal U$. For such a C*-algebra $\Alg$:
\begin{enumerate}[label=(\roman*)]
\item $\mq(\Alg)$ holds if $\Alg$ is nonzero and finite-dimensional over $\C$;
\item $\mft(\Alg)$ holds if $\Alg$ is nonzero and has a tracial state $\tau$ such that
$\tau(a^*a)=0$ implies $a=0$ for every $a\in\Alg$;
\item $\mqc(\Alg)$ holds if $\Alg$ has a tracial state;
\item $\mcs(\Alg)$ holds if $\Alg$ is nonzero;
\item $\mqa(\Alg)$ holds if $\Alg$ is nonzero and there are, in this order, a set
$\iota\in\mathcal U$, an ultrafilter $U$ on $\iota$, a map $d\colon\iota\to\N$ and a map $f$ from
$\Alg$ to the families $(y_i)_{i\in\iota}$ with $y_i\in\Mat{d_i}$, such that
\begin{enumerate}[label=(\alph*)]
\item $d_i>0$ for every $i\in\iota$;
\item for every $a\in\Alg$ there is a real number $C$ with $\nrm{f(a)_i}\le C$ for every
$i\in\iota$;
\item the families $f(1)-1$, $f(a+b)-(f(a)+f(b))$, $f(za)-zf(a)$, $f(ab)-f(a)f(b)$ and
$f(a^*)-f(a)^*$ are null along $(U,d)$ for all $a,b\in\Alg$ and $z\in\C$;
\item for every $a\in\Alg$, if $f(a)$ is null along $(U,d)$, then $a=0$.
\end{enumerate}
\end{enumerate}
\end{definition}

\begin{definition}\label{def:gadget}
Let $Q$ be a class, $o\in\{0,1\}$ and $A$ a structure over $\sigma$. For a structure $G$ over
$\sigma$ and $x,y\in\Dom G$, the triple $(G,x,y)$ is a \emph{commutativity gadget} for $A$, for $Q$
in the framework $o$, if
\begin{enumerate}[label=(\roman*)]
\item for all $a,b\in\Dom A$ there are a C*-algebra $\Alg\in\mathcal U$ with $Q(\Alg)$ and a
quantum homomorphism $p\colon G\qto oA$ in $\Alg$ with $p_{x,a}=1$ and $p_{y,b}=1$, and
\item for every C*-algebra $\Alg\in\mathcal U$ with $Q(\Alg)$, every quantum homomorphism
$p\colon G\qto oA$ in $\Alg$ and all $a,b\in\Dom A$, the projections $p_{x,a}$ and $p_{y,b}$
commute.
\end{enumerate}
We write $\Gad QoA$ if there are a structure $G$ over $\sigma$ and $x,y\in\Dom G$ such that
$(G,x,y)$ is a commutativity gadget for $A$, for $Q$ in the framework $o$.

A \emph{constraint system} $I$ consists of a finite set $V$ of \emph{variables}, for each $x\in V$
a finite nonempty set $\dom x$ of \emph{values}, a finite set $\Gamma$ of \emph{constraints}, and
for each $\gamma\in\Gamma$ an arity $r_\gamma\in\N$, a \emph{scope}
$(x_{\gamma,0},\dots,x_{\gamma,r_\gamma-1})$, that is, a map $\nset{r_\gamma}\to V$, and a finite set
$R_\gamma$ of \emph{allowed} tuples $t=(t_0,\dots,t_{r_\gamma-1})$ with $t_i\in\dom{x_{\gamma,i}}$
for every $i\in\nset{r_\gamma}$. Let $\Alg$ be a ring with involution. A family
$p=(p_{x,a})_{x\in V,\,a\in\dom x}$ of elements of $\Alg$ is an \emph{operator solution} of $I$ in
$\Alg$ if every $p_{x,a}$ is a projection, $\sum_{a\in\dom x}p_{x,a}=1$ for every $x\in V$,
$p_{x_{\gamma,i},a}$ and $p_{x_{\gamma,j},b}$ commute for every $\gamma\in\Gamma$, all
$i,j\in\nset{r_\gamma}$, all $a\in\dom{x_{\gamma,i}}$ and all $b\in\dom{x_{\gamma,j}}$, and
\[
\prod_{i=0}^{r_\gamma-1}p_{x_{\gamma,i},t_i}=0
\]
for every $\gamma\in\Gamma$ and every tuple $t$ with $t_i\in\dom{x_{\gamma,i}}$ for all $i$ and
$t\notin R_\gamma$. We write $\Sol QI$ if there are a C*-algebra $\Alg\in\mathcal U$ with $Q(\Alg)$
and an operator solution of $I$ in $\Alg$.
\end{definition}

\section{Measurements, corners and matrix ultraproducts}\label{sec:measurements}

This section collects the tools that the later sections apply to quantum homomorphisms. The
first subsection treats finite families of projections summing to one, which we call
measurements, the composition of two quantum homomorphisms whose entries commute, and the parity
calculus of Boolean measurements. The second shows that the classes $\mq$, $\mft$ and $\mcs$ are
closed under corners and that two algebras of one of these classes have commuting images in a
third. The third constructs tracial ultraproducts of matrix algebras and proves the same closure
properties for $\mqa$. These results are used in \cref{sec:reduction} to reduce gadget existence to
a single power of the structure and in all later constructions of quantum homomorphisms.

\subsection{Measurements and composition}

Let $S$ and $T$ be finite sets. If $\Alg$ is a C*-algebra and $(p_a)_{a\in S}$ are projections of
$\Alg$ with $\sum_{a\in S}p_a=Q$ and $p_aQ=p_a$ for every $a$, then
\begin{equation}\label{eq:meas-orth}
p_ap_b=0\qquad(a,b\in S,\ a\ne b),
\end{equation}
in particular whenever $\sum_ap_a=1$: indeed
$\sum_{c\ne a}(p_cp_a)^*(p_cp_a)=p_a(Q-p_a)p_a=p_aQp_a-p_a=0$ is a sum of nonnegative elements, so
each summand vanishes, and $p_bp_a=0$ by the C*-identity. If $\Alg$ is a ring,
$(p_a)_{a\in S}$ and $(q_b)_{b\in T}$ are families with $\sum_ap_a=1=\sum_bq_b$, and $f\colon S\to T$
is a map with $p_aq_b=0$ whenever $b\ne f(a)$, then
\begin{equation}\label{eq:meas-push}
q_b=\sum_{a\in S,\ f(a)=b}p_a\qquad(b\in T),
\end{equation}
because $p_aq_{f(a)}=\sum_bp_aq_b=p_a$ and $q_b=(\sum_ap_a)q_b$. If $\Alg$ is a ring and
$(p_a)_{a\in S}$ satisfies $p_ap_a=p_a$, $p_ap_b=0$ for $a\ne b$ and $\sum_ap_a=1$, then for every
$l\in\N$ and all subsets $U_0,\dots,U_{l-1}$ of $S$
\begin{equation}\label{eq:meas-prod}
\prod_{i=0}^{l-1}\Bigl(\sum_{a\in U_i}p_a\Bigr)=\sum_{a\in U_0\cap\dots\cap U_{l-1}}p_a,
\end{equation}
where for $l=0$ the intersection is $S$; this follows by induction on $l$ from
$(\sum_{a\in U}p_a)(\sum_{a\in U'}p_a)=\sum_{a\in U\cap U'}p_a$. By \eqref{eq:meas-orth} every row
$(p_{x,a})_{a\in\Dom A}$ of a quantum homomorphism $p\colon X\qto oA$ in a C*-algebra consists of
mutually orthogonal projections; we use this without further mention.

For structures $G$, $B$, $A$ over $\sigma$, a ring $\Alg$ and families
$P=(P_{g,b})_{g\in\Dom G,\,b\in\Dom B}$ and $\Psi=(\Psi_{b,a})_{b\in\Dom B,\,a\in\Dom A}$ of
elements of $\Alg$, the \emph{composite} $P\Psi$ is the family
\[
(P\Psi)_{g,a}=\sum_{b\in\Dom B}P_{g,b}\Psi_{b,a}\qquad(g\in\Dom G,\ a\in\Dom A).
\]
If $\Alg$ is a C*-algebra, the row $(P_{g,b})_b$ consists of projections summing to one and
$P_{g,b_0}=1$, then $P_{g,b}=P_{g,b}P_{g,b_0}=0$ for $b\ne b_0$ by \eqref{eq:meas-orth}, and hence
$(P\Psi)_{g,a}=\Psi_{b_0,a}$ for every $a$.

\begin{lemma}\label{lem:measurements-b}
Let $G$, $B$ and $A$ be structures over $\sigma$ and $\Alg$ a C*-algebra.
\begin{enumerate}[label=(\roman*)]
\item Let $p\colon G\qto1A$ in $\Alg$, $R\in\Sym_\sigma$, $t\in\Rel RG$, $i,j\in\nset{\ar R}$
and $a,b\in\Dom A$, and assume that no $s\in\Rel RA$ has $s_i=a$ and $s_j=b$. Then
$p_{t_i,a}p_{t_j,b}=0$.
\item Let $o\in\{0,1\}$, $P\colon G\qto oB$ and $\Psi\colon B\qto oA$ in $\Alg$, and assume that
$P_{g,b}$ and $\Psi_{b',a}$ commute for all $g\in\Dom G$, $b,b'\in\Dom B$ and $a\in\Dom A$. Then
$P\Psi\colon G\qto oA$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Since every row sums to one, $\prod_{k=0}^{\ar R-1}\bigl(\sum_{c\in\Dom A}p_{t_k,c}\bigr)=1$,
and expanding the ordered product of sums gives
\[
p_{t_i,a}p_{t_j,b}=\sum_{s\colon\nset{\ar R}\to\Dom A}p_{t_i,a}p_{t_j,b}\prod_{k=0}^{\ar R-1}p_{t_k,s_k}.
\]
We show that each term vanishes. If $s\notin\Rel RA$, the product over $k$ is zero because $p$ is a
quantum homomorphism. Let $s\in\Rel RA$. We use the following fact: if an element $e$ of a ring
commutes with $g_0,\dots,g_{n-1}$ and $eg_k=0$ for some $k$, then $eg_0\cdots g_{n-1}=0$; indeed
$e$ can be moved past $g_0,\dots,g_{k-1}$. If $s_i=a$, then $s_j\ne b$ by hypothesis; the element
$e=p_{t_j,b}$ commutes with every $p_{t_k,s_k}$ because $p$ is oracular, and
$p_{t_j,b}p_{t_j,s_j}=0$ by orthogonality of the row of $t_j$, so the term vanishes. If
$s_i\ne a$, we rewrite $p_{t_i,a}p_{t_j,b}=p_{t_j,b}p_{t_i,a}$, again by oracular commutation,
and apply the same fact to $e=p_{t_i,a}$, which satisfies $p_{t_i,a}p_{t_i,s_i}=0$.

(ii) Write $H=P\Psi$. For all $g,g'\in\Dom G$, $b,b'\in\Dom B$ and $a,a'\in\Dom A$ the commutation
hypothesis gives
\begin{equation*}
P_{g,b}\Psi_{b,a}P_{g',b'}\Psi_{b',a'}=P_{g,b}P_{g',b'}\Psi_{b,a}\Psi_{b',a'}.
\end{equation*}
Each $P_{g,b}\Psi_{b,a}$ is a product of two commuting projections, hence a projection, and for
$b\ne b'$ the displayed identity with $g=g'$, $a=a'$ and $P_{g,b}P_{g,b'}=0$ shows that the summands
of $H_{g,a}$ are mutually orthogonal; a sum of mutually orthogonal projections is a projection.
The row sums are
$\sum_aH_{g,a}=\sum_bP_{g,b}\sum_a\Psi_{b,a}=\sum_bP_{g,b}=1$. Let $R\in\Sym_\sigma$,
$t\in\Rel RG$ and $s\notin\Rel RA$, with $r=\ar R$. Expanding the ordered product and using that
every $P$-entry commutes with every $\Psi$-entry,
\[
\prod_{k=0}^{r-1}H_{t_k,s_k}=\sum_{c\colon\nset r\to\Dom B}\prod_{k=0}^{r-1}P_{t_k,c_k}\Psi_{c_k,s_k}
=\sum_{c}\Bigl(\prod_{k=0}^{r-1}P_{t_k,c_k}\Bigr)\Bigl(\prod_{k=0}^{r-1}\Psi_{c_k,s_k}\Bigr).
\]
If $c\in\Rel RB$, the second factor vanishes since $s\notin\Rel RA$; if $c\notin\Rel RB$, the first
factor vanishes since $t\in\Rel RG$. Hence the product is zero. Finally let $o=1$,
$t\in\Rel RG$, $i,j\in\nset r$ and $a,a'\in\Dom A$. By the displayed identity,
\[
H_{t_i,a}H_{t_j,a'}=\sum_{b,b'}P_{t_i,b}P_{t_j,b'}\Psi_{b,a}\Psi_{b',a'},\qquad
H_{t_j,a'}H_{t_i,a}=\sum_{b,b'}P_{t_j,b'}P_{t_i,b}\Psi_{b',a'}\Psi_{b,a},
\]
and we compare the terms for fixed $b,b'$. If some $s\in\Rel RB$ has $s_i=b$ and $s_j=b'$, then
$P_{t_i,b}$ and $P_{t_j,b'}$ commute because $P$ is oracular, and $\Psi_{b,a}=\Psi_{s_i,a}$ and
$\Psi_{b',a'}=\Psi_{s_j,a'}$ commute because $\Psi$ is oracular; so the two terms agree.
Otherwise $P_{t_i,b}P_{t_j,b'}=0$ by (i), and $P_{t_j,b'}P_{t_i,b}=0$ because the two factors
commute; so both terms vanish.
\end{proof}

\begin{lemma}\label{lem:measurements-c}
Let $o\in\{0,1\}$, let $X$ and $A$ be structures over $\sigma$ and let $\Alg$ be a ring with
involution.
\begin{enumerate}[label=(\roman*)]
\item If $p\colon X\qto1A$ in $\Alg$, then $p\colon X\qto oA$.
\item If $p\colon X\qto oA$ in $\Alg$ and $\phi\colon\Alg\to\mathcal B$ is a unital ring
homomorphism into a ring with involution with $\phi(a^*)=\phi(a)^*$ for every $a$, then
$(\phi(p_{x,a}))_{x,a}\colon X\qto oA$ in $\mathcal B$.
\item Let $X'$ be a structure over $\sigma$ and $\epsilon\colon\Dom X\to\Dom{X'}$ a bijection such
that $t\in\Rel RX$ if and only if $\epsilon\circ t\in\Rel R{X'}$, for every $R\in\Sym_\sigma$ and
every $t\colon\nset{\ar R}\to\Dom X$. If $p\colon X'\qto oA$ in $\Alg$, then
$(p_{\epsilon(x),a})_{x,a}\colon X\qto oA$.
\item Let $A'$ be a structure over $\sigma$ and $\epsilon\colon\Dom A\to\Dom{A'}$ a bijection such
that $s\in\Rel RA$ if and only if $\epsilon\circ s\in\Rel R{A'}$, for every $R\in\Sym_\sigma$ and
every $s\colon\nset{\ar R}\to\Dom A$. If $p\colon X\qto oA$ in $\Alg$, then
$(p_{x,\epsilon^{-1}(a')})_{x,a'}\colon X\qto o{A'}$.
\item If $\Alg$ is a C*-algebra and $p\colon X\qto oA$ in $\Alg$, then $p_{x,a}p_{x,b}=0$ for
every $x\in\Dom X$ and all $a,b\in\Dom A$ with $a\ne b$.
\end{enumerate}
\end{lemma}

\begin{proof}
Each assertion is checked condition by condition from \cref{def:structure}; (v) is
\eqref{eq:meas-orth} for the row of $x$.
\end{proof}

The parity calculus of Boolean measurements uses the following notation. For an element $Y$
of a ring that is also a complex algebra and for $b\in\{0,1\}$ we put
$\eta_b(Y)=\frac12(1+(-1)^bY)$. If $Y$ is a self-adjoint element with $Y^2=1$, a \emph{self-adjoint
involution}, then $\eta_0(Y)$ and $\eta_1(Y)$ are projections with sum $1$, and for every element
$P$ one has $\eta_1(1-2P)=P$ and $\eta_0(1-2P)=1-P$. For a ring $R$ and $\varepsilon\in R$, a triple
$(a,b,c)$ of elements of $R$ is a \emph{commuting triple with product $\varepsilon$} if $a$, $b$ and
$c$ commute pairwise and $abc=\varepsilon$.

\begin{proposition}\label{prop:ithree-b}
Let $R$ be a ring.
\begin{enumerate}[label=(\roman*)]
\item If $e,f\in R$ with $e^2=e$ and $e+f=1$, then $(e-f)^2=1$.
\item Let $(e_{k,b})_{k\in\nset3,\,b\in\{0,1\}}$ be elements of $R$ with $e_{k,0}+e_{k,1}=1$ for every
$k$, and let $c\in\{0,1\}$ be such that $e_{0,a}e_{1,b}e_{2,d}=0$ whenever $a+b+d\not\equiv c\pmod 2$.
Then $(e_{0,0}-e_{0,1})(e_{1,0}-e_{1,1})(e_{2,0}-e_{2,1})=(-1)^c$.
\item Let $R$ be a complex algebra, $c\in\{0,1\}$ and $(Y_0,Y_1,Y_2)$ a commuting triple with product
$(-1)^c$ such that $Y_k^2=1$ for every $k$. Then
$\eta_a(Y_0)\eta_b(Y_1)\eta_d(Y_2)=0$ whenever $a+b+d\not\equiv c\pmod2$.
\item If $(a,b)$ is a pair of commuting elements with $a^2=b^2=1$, then $(a,b,ab)$ is a commuting
triple with product $1$ and $(a,b,-ab)$ is a commuting triple with product $-1$.
\end{enumerate}
\end{proposition}

\begin{proof}
(i) With $f=1-e$, $(e-f)^2=(2e-1)^2=4e^2-4e+1=1$. (ii) Expanding the product gives
$\sum_{a,b,d}(-1)^{a+b+d}e_{0,a}e_{1,b}e_{2,d}$, and the product
$(e_{0,0}+e_{0,1})(e_{1,0}+e_{1,1})(e_{2,0}+e_{2,1})=1$ gives $\sum_{a,b,d}e_{0,a}e_{1,b}e_{2,d}=1$. By
hypothesis only the terms with $a+b+d\equiv c$ survive in both sums, and their signs in the first
are all $(-1)^c$. (iii) From $Y_0Y_1Y_2=(-1)^c$ and $Y_0^2=Y_1^2=1$ we get
$Y_2=(-1)^cY_1Y_0$. Since $\eta_b(Y)Y=(-1)^b\eta_b(Y)$ and $\eta_b(Y_1)$ commutes with $Y_0$,
\[
\eta_a(Y_0)\eta_b(Y_1)Y_2=(-1)^c\eta_a(Y_0)\eta_b(Y_1)Y_1Y_0=(-1)^{c+a+b}\eta_a(Y_0)\eta_b(Y_1).
\]
Hence $\eta_a(Y_0)\eta_b(Y_1)\eta_d(Y_2)=\frac12\eta_a(Y_0)\eta_b(Y_1)(1+(-1)^{d+c+a+b})$, which is zero
when $a+b+d+c$ is odd. (iv) $ab$ commutes with $a$ and $b$, and $ab\cdot ab=a^2b^2=1$; the second
triple differs by a sign.
\end{proof}

\subsection{Corners, test algebras and commuting images}

For a projection $P$ of a C*-algebra $\Alg$, the \emph{corner} $P\Alg P$ is the set of
$a\in\Alg$ with $PaP=a$, with the operations and the norm of $\Alg$. For $a\in P\Alg P$ one has
$Pa=PPaP=a$ and likewise $aP=a$. Let $C(\{\ast\})$ denote the C*-algebra of continuous complex
functions on a one-point space, taken in the universe at hand, and $\mathrm{ev}$ its evaluation at
the point. In $\Mat2$ let
\[
E=\begin{pmatrix}1&0\\0&0\end{pmatrix},\qquad
F_\theta=\begin{pmatrix}\cos^2\theta&\cos\theta\sin\theta\\\cos\theta\sin\theta&\sin^2\theta\end{pmatrix}
\quad(\theta\in\R),\qquad \tau_2(A)=\tfrac12(A_{00}+A_{11}).
\]
A \emph{state} of a C*-algebra $\Alg$ is a complex linear map $f\colon\Alg\to\C$ with $f(1)=1$ that
is positive, that is, takes nonnegative real values on the nonnegative elements of $\Alg$, the
finite sums of elements $b^*b$.

\begin{lemma}\label{lem:corners}
In (viii), (ix) and (x) the algebra $\mathcal C$ is taken in the larger of the universes of
$\mathcal B$ and $\mathcal D$.
\begin{enumerate}[label=(\roman*)]
\item Let $Q$ be one of $\mq$, $\mft$, $\mcs$, let $\Alg\in\mathcal U$ be a C*-algebra with
$Q(\Alg)$ and let $P$ be a nonzero projection of $\Alg$. Then $P\Alg P$ is a C*-algebra in
$\mathcal U$ with unit $P$, an element of $P\Alg P$ is a projection of $P\Alg P$ if and only if it is
a projection of $\Alg$, and $Q(P\Alg P)$ holds.
\item $\mathrm{ev}$ is a tracial state of $C(\{\ast\})$ with $\mathrm{ev}(a^*a)=0$ only for $a=0$,
and $C(\{\ast\})$ satisfies $\mq$, $\mft$, $\mqc$ and $\mcs$.
\item $\tau_2$ is a tracial state of $\Mat2$ with $\tau_2(A^*A)=0$ only for $A=0$, and $\Mat2$,
an element of the smallest universe, satisfies $\mq$, $\mft$ and $\mcs$ of that universe.
\item $E$ and $F_\theta$ are projections for every $\theta\in\R$. For every nonzero C*-algebra
$\mathcal C$, every unital $*$-homomorphism $\mu\colon\Mat2\to\mathcal C$ and every $\theta\in\R$,
\[
\nrm{\mu(E)\mu(F_\theta)-\mu(F_\theta)\mu(E)}=\abs{\cos\theta\sin\theta};
\]
in particular $\mu(E)$ and $\mu(F_{\pi/4})$ do not commute.
\item Every nonzero C*-algebra has a state.
\item If $\Alg$ is a nonzero C*-algebra and $X\in\Alg$ is nonzero, there is a state $g$ of $\Alg$
with $g(X^*X)\ne0$.
\item Every tracial state of a C*-algebra is positive.
\item Let $Q$ be one of $\mq$, $\mft$, $\mcs$, and let $\mathcal B$ and $\mathcal D$ be C*-algebras
with $Q(\mathcal B)$ and $Q(\mathcal D)$. Then there are a C*-algebra $\mathcal C$ with
$Q(\mathcal C)$ and unital $*$-homomorphisms $\iota\colon\mathcal B\to\mathcal C$ and
$\iota'\colon\mathcal D\to\mathcal C$ such that $\iota(b)$ and $\iota'(d)$ commute for all
$b\in\mathcal B$ and $d\in\mathcal D$.
\item Let $\mathcal B$ and $\mathcal D$ be nonzero C*-algebras and let $X\in\mathcal D$ be nonzero.
Then there are a nonzero C*-algebra $\mathcal C$ and unital $*$-homomorphisms
$\iota\colon\mathcal B\to\mathcal C$ and $\iota'\colon\mathcal D\to\mathcal C$ with commuting
images such that $\iota'(X)\ne0$.
\item Let $\mathcal B$ and $\mathcal D$ be C*-algebras with $\mft(\mathcal B)$ and $\mft(\mathcal D)$,
and let $X\in\mathcal D$ be nonzero. Then there are a C*-algebra $\mathcal C$ with $\mft(\mathcal C)$
and unital $*$-homomorphisms $\iota\colon\mathcal B\to\mathcal C$ and
$\iota'\colon\mathcal D\to\mathcal C$ with commuting images such that $\iota'(X)\ne0$.
\item Let $\mathcal B$ and $\mathcal D$ be C*-algebras in one universe with $\mq(\mathcal B)$ and
$\mq(\mathcal D)$, and let $X\in\mathcal D$ be nonzero. Then there are a C*-algebra $\mathcal C$ in
that universe with $\mq(\mathcal C)$ and unital $*$-homomorphisms $\iota\colon\mathcal B\to\mathcal
C$ and $\iota'\colon\mathcal D\to\mathcal C$ with commuting images such that $\iota'(X)\ne0$.
\item Let $Q$ be one of $\mq$, $\mft$, $\mcs$ and let $\mathcal B,\Alg\in\mathcal U$ be C*-algebras
with $Q(\mathcal B)$ and $Q(\Alg)$. Then there are a C*-algebra $\mathcal C\in\mathcal U$ with
$Q(\mathcal C)$ and unital $*$-homomorphisms $\nu\colon\mathcal B\to\mathcal C$,
$\iota\colon\Alg\to\mathcal C$ and $\mu\colon\Mat2\to\mathcal C$ such that any two of them have
commuting images.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) The set $P\Alg P$ is closed under sums, scalar multiples and adjoints, since
$P a^*P=(PaP)^*$, and under products, since $P(ab)P=(Pa)(bP)=ab$ for $a,b\in P\Alg P$. It is
closed in $\Alg$ as the set where the continuous maps $a\mapsto PaP$ and $a\mapsto a$ agree. It is a
closed $*$-subalgebra of $\Alg$, and $P$ is its multiplicative identity by $Pa=a=aP$. The condition
on projections holds because product and involution are those of $\Alg$. The corner is nonzero
since its unit $P$ is nonzero. If $\Alg$ is finite-dimensional, so is its subspace $P\Alg P$. Let
$\tau$ be a tracial state of $\Alg$ with $\tau(a^*a)=0$ only for $a=0$. Then $\tau(P)=\tau(P^*P)$ is
a nonnegative real number, nonzero because $P\ne0$, and $\tau'(a)=\tau(P)^{-1}\tau(a)$ is a tracial
state of $P\Alg P$ with $\tau'(a^*a)=0$ only for $a=0$. This proves $Q(P\Alg P)$ in the three cases.

(ii) Evaluation at the point is linear, maps $1$ to $1$, maps $a^*a$ to
$\abs{a(\ast)}^2\ge0$ and is multiplicative, hence tracial; $\abs{a(\ast)}^2=0$ forces $a=0$.
The algebra is nonzero and finite-dimensional, since $\mathrm{ev}$ is injective.

(iii) $\tau_2(1)=1$, $\tau_2(AB)=\tau_2(BA)$ by expanding the four products, and
$\tau_2(A^*A)=\frac12\sum_{k,l}\abs{A_{kl}}^2$, which is nonnegative and vanishes only for $A=0$.
The algebra $\Mat2$ is nonzero and finite-dimensional.

(iv) $E^2=E=E^*$ is immediate, and $F_\theta^2=F_\theta=F_\theta^*$ follows entrywise from
$\cos^2\theta+\sin^2\theta=1$. A direct computation gives
$EF_\theta-F_\theta E=\cos\theta\sin\theta\,K$ with $K=\bigl(\begin{smallmatrix}0&1\\-1&0\end{smallmatrix}\bigr)$
and $K^*K=1$. Let $Y=\mu(E)\mu(F_\theta)-\mu(F_\theta)\mu(E)=\mu(EF_\theta-F_\theta E)$. Then
$Y^*Y=(\cos\theta\sin\theta)^2\,1$ in $\mathcal C$, and the C*-identity together with
$\nrm1=1$ in the nonzero algebra $\mathcal C$ gives $\nrm Y^2=(\cos\theta\sin\theta)^2$. At
$\theta=\pi/4$ we obtain $\nrm Y^2=1/4$, hence $\nrm Y=1/2$.

In (v) and (vi), a continuous linear functional $g$ on $\Alg$ with $\nrm g=g(1)$ is positive, by the
characterisation of positive functionals on a C*-algebra through their norm in Mathlib. (v) By the
Hahn--Banach theorem there is a continuous functional $g$ with $\nrm g\le1$ and $g(1)=\nrm1=1$; hence
$\nrm g=1=g(1)$, and $g$ is a state. (vi) Put $Y=X^*X$, a nonnegative normal element with $\nrm Y=\nrm X^2\ne0$. In the
unital closed $*$-subalgebra $S$ generated by $Y$, which is commutative, the number $\nrm Y$ lies in
the spectrum of $Y$, so there is a character $\varphi$ of $S$ with $\varphi(Y)=\nrm Y$; characters
satisfy $\abs{\varphi(z)}\le\nrm z$ and $\varphi(1)=1$. A Hahn--Banach extension $g$ of $\varphi$
with $\nrm g\le1$ has $g(1)=\varphi(1)=1$, hence $\nrm g=1=g(1)$, so it is a state, and $g(Y)=\nrm Y\ne0$. (vii) The nonnegative
elements are finite sums of elements $b^*b$, on which a tracial state is nonnegative by definition.

In (viii) to (xi) we use, for states $f$ of $\mathcal B$ and $g$ of $\mathcal D$ with Gelfand--Naimark--Segal
representations $\pi_f$ on $H_f$ and $\pi_g$ on $H_g$, where $[b]\in H_f$ denotes the vector of $b$,
so that $\lst{[b],[c]}=f(b^*c)$, $\pi_f(b)[c]=[bc]$ and the vectors $[b]$ are dense, and likewise for
$g$, the closure $\mathcal C_{f,g}$ in $\Bop{H_f\otimes H_g}$ of the span of the products $L(b)R(d)$ of
the commuting unital $*$-homomorphisms $L(b)=\pi_f(b)\otimes1$ and $R(d)=1\otimes\pi_g(d)$; it is
nonzero since $\xi=[1]\otimes[1]$ is a unit vector, and $\nrm{R(X)\xi}=g(X^*X)^{1/2}$, so $R(X)\ne0$
if $g(X^*X)\ne0$. If $\mathcal B$ and $\mathcal D$ are
finite-dimensional, so are $H_f$, $H_g$, $H_f\otimes H_g$ and $\mathcal C_{f,g}$. If $f$ and $g$ are tracial, let
$\omega(T)=\lst{\xi,T\xi}$. Then $\omega(L(b)R(d))=f(b)g(d)$, so $\omega(XY)=\omega(YX)$ for $X,Y$ of
the form $L(b)R(d)$, and by bilinearity and continuity on $\mathcal C_{f,g}$; with $\omega(1)=1$ and
$\omega(T^*T)=\nrm{T\xi}^2\ge0$, $\omega$ is a tracial state. It is faithful: if $\nrm{T\xi}=0$, then
for every $S\in\mathcal C_{f,g}$, $\nrm{TS\xi}^2=\omega(TS(TS)^*)=\nrm{S^*T^*\xi}^2$ and
$\nrm{T^*\xi}^2=\omega(TT^*)=\omega(T^*T)=0$, so $TS\xi=0$; thus $T$ vanishes on the vectors $L(b)R(d)\xi$, which span
a dense subspace of $H_f\otimes H_g$, and $T=0$. Now (viii) for $\mq$ and $\mcs$ takes any states, which exist by
(v); for $\mft$ it takes the faithful tracial states, which are states by (vii). (ix) takes any
state $f$ and the state $g$ of (vi); (x) takes the tracial state of $\mathcal B$ and the faithful
tracial state $\rho$ of $\mathcal D$, for which $\rho(X^*X)\ne0$; (xi) takes $f$ and $g$ as in (ix).

(xii) Apply (viii) to $\mathcal B$ and $\Alg$, obtaining $\mathcal C_1\in\mathcal U$ with
$\nu_1,\iota_1$, and then to $\mathcal C_1$ and $\Mat2$, which satisfies $Q$ by (iii), obtaining
$\mathcal C\in\mathcal U$ with $\kappa\colon\mathcal C_1\to\mathcal C$ and $\mu$. Put
$\nu=\kappa\nu_1$ and $\iota=\kappa\iota_1$; the images of $\nu$ and $\iota$ commute because those
of $\nu_1$ and $\iota_1$ do, and both commute with the image of $\mu$.
\end{proof}

For $\mq$ the algebra quantifiers may be replaced by full matrix algebras, as in the definition of
\cite[p.~15]{CDZ}: for every constraint system $I$, $\Sol{\mq}I$ holds if and only if there are
$n>0$ and an operator solution of $I$ in $\Mat n$; and for $o\in\{0,1\}$, structures $A$ and $G$
over $\sigma$ and $x,y\in\Dom G$, the triple $(G,x,y)$ is a commutativity gadget for $A$, for $\mq$
in the framework $o$, if and only if for all $a,b\in\Dom A$ there are $n>0$ and a quantum
homomorphism $p\colon G\qto oA$ in $\Mat n$ with $p_{x,a}=1$ and $p_{y,b}=1$, and for every $n>0$,
every quantum homomorphism $p\colon G\qto oA$ in $\Mat n$ and all $a,b\in\Dom A$ the projections
$p_{x,a}$ and $p_{y,b}$ commute. Indeed, a C*-algebra with $\mq$ has an injective unital
$*$-homomorphism into some $\Mat n$ with $n\ge1$ (proof of \cref{prop:ultraproduct}(iii)); a unital
$*$-homomorphism carries quantum homomorphisms to quantum homomorphisms (\cref{lem:measurements-c}(ii))
and, by the same condition-by-condition check, operator solutions to operator solutions, and an
injective one reflects commutation; and $\Mat n$ for $n\ge1$, transported into
$\mathcal U$, satisfies $\mq$.

\subsection{Tracial ultraproducts of matrix algebras}

Throughout this subsection $\iota$ is a set, $U$ an ultrafilter on $\iota$ and
$d\colon\iota\to\N$. For $y\in\Mat n$ we write $\tr y=\Tr(y)/n$, with the value $0$ for
$n=0$; $\hs ny$ and nullity along $(U,d)$ are those of \cref{def:models}. A family $x=(x_i)_{i\in\iota}$
with $x_i\in\Mat{d_i}$ is \emph{bounded} if there is a real number $C$ with $\nrm{x_i}\le C$ for
every $i$.

\begin{definition}\label{def:ultraproduct}
\begin{enumerate}[label=(\roman*)]
\item Let $\Alg$ be a C*-algebra. An \emph{approximate map} $\varphi$ for $\Alg$ consists of a set
$\iota_\varphi$, an ultrafilter $U_\varphi$ on it, a map $d_\varphi\colon\iota_\varphi\to\N$ and a map
$f_\varphi$ from $\Alg$ to the families $(y_i)_{i\in\iota_\varphi}$ with $y_i\in\Mat{d_{\varphi,i}}$,
satisfying conditions (a), (b) and (c) of \cref{def:models}(v) with $(U_\varphi,d_\varphi,f_\varphi)$ in
place of $(U,d,f)$.
\item Let $\mathcal E$ be a C*-algebra in the universe of $\iota$. A \emph{coordinate map} for $d$ on $\mathcal E$ is a
unital $*$-homomorphism $\kappa$ from $\mathcal E$ to the algebra of all families $(y_i)_{i\in\iota}$ with
$y_i\in\Mat{d_i}$, with the coordinatewise operations, such that $\nrm{\kappa(a)_i}\le\nrm a$ for
all $a\in\mathcal E$ and $i\in\iota$, and such that every bounded family is $\kappa(a)$ for some $a\in\mathcal E$.
\item Let $\kappa$ be a coordinate map for $d$ on $\mathcal E$. Its \emph{trace} along $U$ is the linear map
$\tau_U(a)=\lim_U\tr{\kappa(a)_i}$, the limit along $U$, which exists by \cref{prop:ultraproduct}(i).
Let $\pi_U\colon \mathcal E\to\Bop{H_U}$ be the Gelfand--Naimark--Segal representation of $\tau_U$, which is a
positive linear functional by \cref{prop:ultraproduct-b}(i). The \emph{ultraproduct}
$\mathcal M_U(\kappa)$ is the $*$-subalgebra $\pi_U(\mathcal E)$ of $\Bop{H_U}$, a C*-algebra by
\cref{prop:ultraproduct}(iv), and $\mathrm{pr}_U\colon \mathcal E\to\mathcal M_U(\kappa)$ is the map
$a\mapsto\pi_U(a)$.
\item If $d_i\ge1$ for every $i$, then $\ell^\infty(d)$ is the C*-algebra of bounded families with the
norm $\sup_i\nrm{x_i}$, $\kappa_d\colon\ell^\infty(d)\to\prod_i\Mat{d_i}$ is the inclusion, and
$\mathcal M_U(d)=\mathcal M_U(\kappa_d)$.
\item Let $\varphi$ be an approximate map for $\Alg$ and $\kappa$ a coordinate map for $d_\varphi$ on
$\mathcal E$. For $a\in\Alg$ choose $a'\in\mathcal E$ with $\kappa(a')=f_\varphi(a)$, which exists since
$f_\varphi(a)$ is bounded, and put $\hat\varphi_\kappa(a)=\mathrm{pr}_{U_\varphi}(a')$. We write
$\hat\varphi=\hat\varphi_{\kappa_{d_\varphi}}\colon\Alg\to\mathcal M_{U_\varphi}(d_\varphi)$.
\end{enumerate}
\end{definition}

By definition, $\mqa(\Alg)$ holds for a C*-algebra $\Alg\in\mathcal U$ if and only if $\Alg$ is
nonzero and has an approximate map $\varphi$ with $\iota_\varphi\in\mathcal U$ such that
$f_\varphi(a)$ is null along $(U_\varphi,d_\varphi)$ only for $a=0$.

\begin{proposition}\label{prop:ultraproduct}
\begin{enumerate}[label=(\roman*)]
\item The families null along $(U,d)$ are closed under sums, differences, complex multiples and
adjoints; if $x$ is null and $y$ is bounded, then $yx$ and $xy$ are null; if $x$ is null, then
$\tr{x_i}$ tends to $0$ along $U$; and for every bounded family $x$ the numbers $\tr{x_i}$ converge
along $U$.
\item Let $\varphi$ be an approximate map for a C*-algebra $\Alg$. The limits
$\tau_\varphi(a)=\lim_{U_\varphi}\tr{f_\varphi(a)_i}$ exist and define a tracial state $\tau_\varphi$
of $\Alg$, and if $\tau_\varphi(a^*a)=0$, then $f_\varphi(a)$ is null along
$(U_\varphi,d_\varphi)$. Consequently $\mqa(\Alg)$ implies $\mft(\Alg)$ for every C*-algebra
$\Alg\in\mathcal U$.
\item $\mq(\Alg)$ implies $\mqa(\Alg)$ for every C*-algebra $\Alg\in\mathcal U$, and
$\mqa(C(\{\ast\}))$ holds.
\item The range of every unital $*$-homomorphism between C*-algebras is closed.
\end{enumerate}
\end{proposition}

\begin{proof}
We use the following facts on $y,z\in\Mat n$, all elementary. When $n=0$ the matrix space is
zero, and all the displayed trace estimates hold with both sides zero; the calculations with
positive denominators below assume $n>0$. First
$\Tr(y^*y)=\sum_{k,l}\abs{y_{lk}}^2$, so $\hs ny=\sum_{k,l}\abs{y_{lk}}^2/n$ is nonnegative and
$\tr{(y^*y)}=\hs ny$; hence $\hs n{y^*}=\hs ny$, $\hs n{cy}=\abs c^2\hs ny$ for $c\in\C$, and
$\hs n{y+z}\le2\hs ny+2\hs nz$ by $\abs{a+b}^2\le2\abs a^2+2\abs b^2$. Second,
$\hs n{yz}\le\nrm y^2\hs nz$: the element $\nrm{y^*y}z^*z-z^*y^*yz$ is nonnegative in $\Mat n$, so
it is a finite sum of elements $s^*s$, whose traces are nonnegative real numbers; thus
$\Re\Tr(z^*y^*yz)\le\nrm{y^*y}\Re\Tr(z^*z)=\nrm y^2\Re\Tr(z^*z)$. Applying this to the adjoints gives
$\hs n{yz}\le\hs ny\nrm z^2$. Third, $\abs{\tr y}\le\nrm y$, since each diagonal entry has modulus at
most $\nrm y$, and $\abs{\tr y}^2\le\hs ny$, since by the Cauchy--Schwarz inequality
$\abs{\sum_ky_{kk}}^2\le n\sum_k\abs{y_{kk}}^2\le n\sum_{k,l}\abs{y_{lk}}^2$.

(i) A family $x$ is null if and only if $\hs{d_i}{x_i}\to0$ along $U$, and if $\hs{d_i}{x_i}\le
c\,\hs{d_i}{y_i}$ for all $i$ and $y$ is null, then $x$ is null. The first three facts give the
closure properties, with the constant $\abs z^2$ for multiples by $z\in\C$ and $C^2$ for products with a
family bounded by $C$. If $x$ is null, then $\abs{\tr{x_i}}\le\hs{d_i}{x_i}^{1/2}\to0$. If $x$ is
bounded by $C$, the numbers $\tr{x_i}$ lie in the compact disc of radius $C$, so their image
ultrafilter converges.

(ii) Write $f=f_\varphi$, $U=U_\varphi$ and $d=d_\varphi$. The limit $\tau_\varphi(a)$ exists by (i),
since $f(a)$ is bounded. If $x-y$ is null and $\tr{y_i}\to z$, then $\tr{x_i}\to z$ by (i). Applied
to the null defects of $f$, this gives that $\tau_\varphi$ is additive and complex homogeneous and
that $\tau_\varphi(1)=\lim\tr{1}=1$, using $d_i\ge1$. For traciality,
$\tr{(f(a)_if(b)_i)}=\tr{(f(b)_if(a)_i)}$, and $f(ab)-f(a)f(b)$ and $f(ba)-f(b)f(a)$ are null, so
$\tau_\varphi(ab)=\tau_\varphi(ba)$. The family $f(a^*a)-f(a)^*f(a)$ is null, being the sum of
$f(a^*a)-f(a^*)f(a)$ and $(f(a^*)-f(a)^*)f(a)$; hence
$\tau_\varphi(a^*a)=\lim\tr{(f(a)_i^*f(a)_i)}=\lim\hs{d_i}{f(a)_i}$, a limit of nonnegative real
numbers. So $\tau_\varphi$ is a tracial state, and $\tau_\varphi(a^*a)=0$ says that $f(a)$ is null.
If $\mqa(\Alg)$ holds with the approximate map $\varphi$, then $\tau_\varphi$ is a tracial state with
$\tau_\varphi(a^*a)=0$ only if $f(a)$ is null, that is, only if $a=0$; so $\mft(\Alg)$ holds.

(iii) Let $\Alg$ be nonzero and finite-dimensional. We first find a state $g$ with $g(a^*a)=0$ only
for $a=0$. For a state $h$ let $K_h$ be the subspace of $a$ with $h(a^*a)=0$, the kernel of the
linear map $a\mapsto[a]$ into the Gelfand--Naimark--Segal space. Since $\Alg$ is finite-dimensional,
among the finite intersections $K_{h_1}\cap\dots\cap K_{h_m}$ of such kernels, $m\ge0$, there is a
minimal one. If it contained some $a\ne0$, the state $h$ of \cref{lem:corners}(vi) with
$h(a^*a)\ne0$ would give a strictly smaller intersection. So the intersection is zero, and $m\ge1$
because $1$ lies in the empty intersection. The average $g=\frac1m\sum_lh_l$ is a state, and
$g(a^*a)=0$ forces $h_l(a^*a)=0$ for every $l$, hence $a=0$. The representation $\pi_g$ is then
injective, since $\pi_g(a)=0$ gives $[a]=\pi_g(a)[1]=0$ and so $g(a^*a)=\nrm{[a]}^2=0$. The space
$H_g$ is finite-dimensional by the proof of \cref{lem:corners}(xi) and nonzero because $\pi_g$ is
injective on the nonzero algebra $\Alg$; an orthonormal basis of it turns $\pi_g$ into an injective
unital $*$-homomorphism $\rho\colon\Alg\to\Mat n$ with $n\ge1$. Take for $\iota$ a one-point set,
for $U$ its unique ultrafilter, $d=n$ and $f(a)=\rho(a)$. All defects in \cref{def:models}(v)(c) are
zero, $f(a)$ is bounded by $\nrm{\rho(a)}$, and if $f(a)$ is null, then $\hs n{\rho(a)}=0$, so
$\rho(a)=0$ and $a=0$. Thus $\mqa(\Alg)$. The algebra $C(\{\ast\})$ satisfies $\mq$ by
\cref{lem:corners}(ii).

(iv) This is the standard fact that the range of a $*$-homomorphism between C*-algebras is
closed.
\end{proof}

\begin{proposition}\label{prop:ultraproduct-b}
Let $\kappa$ be a coordinate map for $d$ on a C*-algebra $\mathcal E$ in the universe of $\iota$.
\begin{enumerate}[label=(\roman*)]
\item The trace $\tau_U$ is a positive linear functional on $\mathcal E$, and $\tau_U(a^*a)=0$ if and only
if $\kappa(a)$ is null along $(U,d)$. For $a\in\mathcal E$, $\pi_U(a)=0$ if and only if $\kappa(a)$ is null;
$\mathrm{pr}_U\colon \mathcal E\to\mathcal M_U(\kappa)$ is a surjective unital $*$-homomorphism; and
$\mathrm{pr}_U(a)=\mathrm{pr}_U(b)$ if and only if $\kappa(a)-\kappa(b)$ is null.
\item If $d_i\ge1$ for every $i$, then $\mqa(\mathcal M_U(\kappa))$ holds.
\item If $d_i\ge1$ for every $i$, then $\kappa_d$ is a coordinate map for $d$ on $\ell^\infty(d)$, and
$\mqa(\mathcal M_U(d))$ holds.
\item Let $\varphi$ be an approximate map for a C*-algebra $\Alg$ and $\kappa$ a coordinate map for
$d_\varphi$ on $\mathcal E$. Then $\hat\varphi_\kappa\colon\Alg\to\mathcal M_{U_\varphi}(\kappa)$ is a
unital $*$-homomorphism, and for $a\in\Alg$ and $x\in\mathcal E$, $\hat\varphi_\kappa(a)=\mathrm{pr}_{U_\varphi}(x)$
if and only if $f_\varphi(a)-\kappa(x)$ is null along $(U_\varphi,d_\varphi)$.
\end{enumerate}
\end{proposition}

\begin{proof}
(i) The limit defining $\tau_U$ exists by \cref{prop:ultraproduct}(i), and $\tau_U$ is linear
because $\kappa$ and the normalised trace are. Since $\tr{(\kappa(a)_i^*\kappa(a)_i)}=\hs{d_i}{\kappa(a)_i}$,
$\tau_U(a^*a)$ is the limit of the nonnegative numbers $\hs{d_i}{\kappa(a)_i}$; so it is nonnegative,
$\tau_U$ is positive on the finite sums of elements $b^*b$, and $\tau_U(a^*a)=0$ if and only if
$\kappa(a)$ is null. In the Gelfand--Naimark--Segal space, $\nrm{[a]}^2=\tau_U(a^*a)$. If
$\pi_U(a)=0$, then $[a]=\pi_U(a)[1]=0$, so $\kappa(a)$ is null. Conversely, if $\kappa(a)$ is null,
then for every $b$ the family $\kappa(ab)=\kappa(a)\kappa(b)$ is null by \cref{prop:ultraproduct}(i),
so $\pi_U(a)[b]=[ab]=0$; the vectors $[b]$ are dense, hence $\pi_U(a)=0$. The range of $\pi_U$ is
closed by \cref{prop:ultraproduct}(iv), so $\mathcal M_U(\kappa)$ is a C*-algebra and
$\mathrm{pr}_U$ is a surjective unital $*$-homomorphism onto it; the last assertion is the
second one applied to $a-b$.

(ii) The algebra $\mathcal M_U(\kappa)$ is nonzero: $\mathrm{pr}_U(1)=0$ would make the family
$\kappa(1)=1$ null, but $\tr1=1$ for $d_i\ge1$, contradicting \cref{prop:ultraproduct}(i). For every
$T\in\mathcal M_U(\kappa)$ choose $\ell(T)\in\mathcal E$ with $\mathrm{pr}_U(\ell(T))=T$ and put
$f(T)=\kappa(\ell(T))$, bounded by $\nrm{\ell(T)}$. Each defect of $f$ is $\kappa$ of an element of
$\mathcal E$ that $\mathrm{pr}_U$ maps to zero; for instance $f(ST)-f(S)f(T)=\kappa(\ell(ST)-\ell(S)\ell(T))$
and $\mathrm{pr}_U(\ell(ST)-\ell(S)\ell(T))=ST-ST=0$. By (i) all defects are null. If $f(T)$ is
null, then $T=\mathrm{pr}_U(\ell(T))=0$ by (i). The index set and the dimensions are those of
$\kappa$, so $\mqa(\mathcal M_U(\kappa))$ holds.

(iii) The inclusion $\kappa_d$ is a unital $*$-homomorphism, $\nrm{x_i}\le\sup_j\nrm{x_j}$, and every
bounded family is an element of $\ell^\infty(d)$. The second assertion is (ii).

(iv) Write $f=f_\varphi$ and $\hat\varphi=\hat\varphi_\kappa$, and for $a\in\Alg$ let $a'$ be the
chosen element with $\kappa(a')=f(a)$. By (i), $\hat\varphi(a)=\mathrm{pr}(x)$ if and only if
$\kappa(a')-\kappa(x)=f(a)-\kappa(x)$ is null. Each identity required of a unital $*$-homomorphism
follows from the nullity of the corresponding defect of $f$; for instance
$\hat\varphi(ab)=\mathrm{pr}(a'b')=\hat\varphi(a)\hat\varphi(b)$ because
$f(ab)-\kappa(a'b')=f(ab)-f(a)f(b)$ is null, and $\hat\varphi(z1)=z1$ because
$f(z1)-z1=(f(z1)-zf(1))+z(f(1)-1)$ is null.
\end{proof}

If $d_i\ge1$ for every $i$, then by (i) and (iii) $\mathrm{pr}_U$ maps $\ell^\infty(d)$ onto $\mathcal M_U(d)$ and its kernel
consists of the families null along $(U,d)$, so $\mathcal M_U(d)$ is the quotient of the bounded
families by the null ones; by (iv), $\hat\varphi(a)$ is the class of $f_\varphi(a)$.

For an $n\times r$ complex matrix $W$ with $W^*W=1_r$ and $Z\in\Mat n$ let $c_W(Z)=W^*ZW\in\Mat r$,
and let $E_W=WW^*\in\Mat n$. Then $E_W$ is a projection, $c_W$ is linear and compatible with
adjoints, $c_W(E_W)=1$, $c_W(Z_1E_WZ_2)=c_W(Z_1)c_W(Z_2)$, $\nrm{c_W(Z)}\le\nrm Z$,
$\tr{E_W}=r/n$, and
\[
r\,\hs r{c_W(Z)}=n\,\hs n{E_WZE_W}\le n\,\hs nZ ,
\]
the equality by $\Tr((W^*ZW)^*W^*ZW)=\Tr((E_WZE_W)^*E_WZE_W)$ and the inequality by the two
product estimates in the proof of \cref{prop:ultraproduct} and $\nrm{E_W}\le1$; if $r=0$, then
$E_W=0$ and both sides of the equality are zero.

\begin{proposition}\label{prop:ultraproduct-c}
\begin{enumerate}[label=(\roman*)]
\item For every $n\in\N$ and every self-adjoint $h\in\Mat n$ there are $r\in\N$ and an $n\times r$
complex matrix $W$ with $W^*W=1_r$ and $\hs n{WW^*-h}\le4\,\hs n{h^2-h}$.
\item Let $\Alg\in\mathcal U$ be a C*-algebra with $\mqa(\Alg)$ and $P$ a nonzero projection of
$\Alg$. Then $\mqa(P\Alg P)$ holds.
\item Let $\Alg$ and $\mathcal B$ be C*-algebras, $\varphi$ an approximate map for $\Alg$ and
$\psi$ an approximate map for $\mathcal B$, with $\iota_\varphi$ and $\iota_\psi$ in one universe
$\mathcal W$. Then there are a C*-algebra $\mathcal C\in\mathcal W$ with $\mqa(\mathcal C)$ and
unital $*$-homomorphisms $\iota\colon\Alg\to\mathcal C$ and $\iota'\colon\mathcal B\to\mathcal C$
with commuting images.
\item Let $\mathcal B,\mathcal D\in\mathcal U$ be C*-algebras with $\mqa(\mathcal B)$ and
$\mqa(\mathcal D)$. Then there are a C*-algebra $\mathcal C\in\mathcal U$ with $\mqa(\mathcal C)$
and unital $*$-homomorphisms $\iota\colon\mathcal B\to\mathcal C$, $\iota'\colon\mathcal D\to\mathcal
C$ with commuting images; for every nonzero $X\in\mathcal D$ they can be chosen with
$\iota'(X)\ne0$; there are such $\mathcal C$ and $\iota$ together with a unital $*$-homomorphism
$\mu\colon\Mat2\to\mathcal C$ whose image commutes with that of $\iota$; and for every C*-algebra
$\Alg\in\mathcal U$ with $\mqa(\Alg)$ there are $\mathcal C\in\mathcal U$ with $\mqa(\mathcal C)$
and unital $*$-homomorphisms $\nu\colon\mathcal B\to\mathcal C$, $\iota\colon\Alg\to\mathcal C$ and
$\mu\colon\Mat2\to\mathcal C$ any two of which have commuting images.
\end{enumerate}
\end{proposition}

\begin{proof}
(i) If $n=0$, take $r=0$; both sides are zero. Otherwise write $h=VDV^*$ with $V$ unitary and $D$ diagonal with real entries $\lambda_1,\dots,\lambda_n$.
Let $S$ be the set of $k$ with $\lambda_k\ge1/2$, $r=\card S$, $J$ the $n\times r$ matrix of the
inclusion of the coordinates in $S$, so that $J^*J=1_r$ and $JJ^*=E_S$ is the diagonal matrix of the
indicator of $S$, and $W=VJ$. Then $W^*W=1_r$, $WW^*-h=V(E_S-D)V^*$ and $h^2-h=V(D^2-D)V^*$. The
quantity $\hs n{\cdot}$ is invariant under unitary conjugation and equals $\sum_k\abs{g_k}^2/n$ on a
diagonal matrix with entries $g_k$, so the claim reduces to the scalar inequality
$(\ind{t\ge1/2}-t)^2\le4(t^2-t)^2$ for real $t$. For $t\ge1/2$ it reads $(1-t)^2\le4t^2(1-t)^2$, true
since $4t^2\ge1$; for $t<1/2$ it reads $t^2\le4t^2(1-t)^2$, true since $4(1-t)^2>1$.

(ii) Let $\varphi$ be an approximate map for $\Alg$ with $\iota_\varphi\in\mathcal U$ and
$f_\varphi(a)$ null only for $a=0$; write $f$, $U$, $d$ and $\iota$ for its data, all nullity along
$(U,d)$, and $\tau=\tau_\varphi$. Let $x=f(P)$ and $g=\frac12(x+x^*)$, a bounded family of
self-adjoint matrices. By (i) choose $r_i$ and $W_i$ with $W_i^*W_i=1$ and
$\hs{d_i}{Q_i-g_i}\le4\hs{d_i}{g_i^2-g_i}$, where $Q_i=E_{W_i}$; the family $Q$ is bounded by $1$.
Since $P=P^*$, the family $x-x^*$ is null, hence so is $g-x$. The family $g^2-g$ is null, as the sum
of $g^2-x^2$, which is null by $g^2-x^2=(g-x)g+x(g-x)$, of $x^2-x=-(f(PP)-f(P)f(P))$ and of $x-g$.
Hence $Q-g$ and $Q-x$ are null. By $\tr{Q_i}=r_i/d_i$ and \cref{prop:ultraproduct}(i),
$r_i/d_i\to t=\tau(P)$ along $U$. Here $t=\tau(P^*P)$ is a nonnegative real number, and $t\ne0$,
for otherwise $f(P)$ would be null by \cref{prop:ultraproduct}(ii) and $P=0$. So the set of $i$
with $t/2<r_i/d_i<t+1$ belongs to $U$; on it $r_i>0$. Let $\iota'=\{i:r_i>0\}$, which belongs to
$U$, and $U'$ the restriction of $U$ to $\iota'$, an ultrafilter on $\iota'$. Two transfers hold.
If $z$ is null along $(U,d)$, then $(c_{W_i}(z_i))_{i\in\iota'}$ is null along $(U',r)$, since
eventually $\hs{r_i}{c_{W_i}(z_i)}\le(d_i/r_i)\hs{d_i}{z_i}\le(2/t)\hs{d_i}{z_i}$ by the compression
inequality. If $\hs{d_i}{y_i}\to0$ along $U'$, then $y$ is null along $(U,d)$, because
$\iota'\in U$. Further, if $Pb=b$, then $f(b)-Qf(b)$ is null, as the sum of $f(Pb)-f(P)f(b)$ and
$(x-Q)f(b)$.

For $c\in P\Alg P$ put $f'(c)_i=c_{W_i}(f(c)_i)\in\Mat{r_i}$ for $i\in\iota'$. We verify
\cref{def:models}(v) for $(\iota',U',r,f')$, all $r_i\ge1$. Boundedness holds since compressions are
contractions. The unit of $P\Alg P$ is $P$, and $f'(P)_i-1=c_{W_i}(x_i-Q_i)$ because
$c_{W_i}(Q_i)=1$; this is null by the first transfer. Additivity, homogeneity and the adjoint follow
from the linearity and the adjoint compatibility of $c_W$ and the first transfer applied to the
defects of $f$. For products, $f(c_1c_2)-f(c_1)Qf(c_2)$ is null, as the sum of
$f(c_1c_2)-f(c_1)f(c_2)$ and $f(c_1)(f(c_2)-Qf(c_2))$, using $Pc_2=c_2$; compressing and using
$c_W(Z_1E_WZ_2)=c_W(Z_1)c_W(Z_2)$ gives the nullity of $f'(c_1c_2)-f'(c_1)f'(c_2)$. Finally let
$f'(c)$ be null along $(U',r)$. Eventually $r_i<(t+1)d_i$, and the compression identity gives
$\hs{d_i}{Q_if(c)_iQ_i}=(r_i/d_i)\hs{r_i}{c_{W_i}(f(c)_i)}\le(t+1)\hs{r_i}{f'(c)_i}$; by the second
transfer $Qf(c)Q$ is null along $(U,d)$. Since $PcP=c$, the families $f(c)-f(Pc)x$,
$f(Pc)x-xf(c)x$ and $xf(c)x-Qf(c)Q$ are null, the last one by $x-Q$ null and boundedness. Adding,
$f(c)$ is null, so $c=0$. The corner is nonzero because its unit $P$ is nonzero, and $\iota'\in\mathcal U$.
So $\mqa(P\Alg P)$.

(iii) For $X\in\Mat m$ and $Y\in\Mat k$ let $X\otimes1$ and $1\otimes Y$ be the Kronecker products,
read as elements of $\Mat{mk}$ through the bijection $\nset m\times\nset k\to\nset{mk}$; these are
unital $*$-homomorphisms in $X$ and in $Y$, $X\otimes1$ commutes with $1\otimes Y$, and
$\hs{mk}{X\otimes1}=\hs mX$ for $k\ge1$ and $\hs{mk}{1\otimes Y}=\hs kY$ for $m\ge1$, because the
trace of $Z\otimes1$ is $k\Tr Z$ and that of $1\otimes Z$ is $m\Tr Z$. Let $W$ be an ultrafilter on
$\iota_\varphi\times\iota_\psi$ finer than the product of $U_\varphi$ and $U_\psi$. A function of the
first coordinate that tends to a limit along $U_\varphi$ tends to it along $W$, and likewise for the
second coordinate. Define $\varphi'$ for $\Alg$ with index set $\iota_\varphi\times\iota_\psi$,
ultrafilter $W$, dimensions $d_{\varphi,p_1}d_{\psi,p_2}$ and
$f'(a)_p=f_\varphi(a)_{p_1}\otimes1$, and $\psi'$ for $\mathcal B$ with the same index data and
$f''(b)_p=1\otimes f_\psi(b)_{p_2}$. The Kronecker maps are unital $*$-homomorphisms of norm at most
one, so $\varphi'$ and $\psi'$ satisfy \cref{def:models}(v)(a) and (b), and each of their defects is the
Kronecker image of a defect of $\varphi$ or $\psi$, null along $W$ by the identities for the normalised Hilbert--Schmidt quantity.
Let $\iota=\hat\varphi'$ and $\iota'=\hat\psi'$, with values in $\mathcal C=\mathcal M_W(d')$ for the
dimensions $d'$ of $\varphi'$, which satisfies $\mqa$ by \cref{prop:ultraproduct-b}(iii) and lies in
$\mathcal W$. With $a'$ and $b'$ the chosen elements of $\ell^\infty(d')$, $\iota(a)\iota'(b)=\mathrm
{pr}(a'b')$ and $\iota'(b)\iota(a)=\mathrm{pr}(b'a')$, and $a'b'-b'a'=f'(a)f''(b)-f''(b)f'(a)=0$
coordinatewise; so the images commute.

(iv) For the first assertion apply (iii) to approximate maps of $\mathcal B$ and $\mathcal D$ with
index sets in $\mathcal U$. For the second take $\psi$ with $f_\psi(a)$ null only for $a=0$, and
let $X\ne0$. If $\iota'(X)=0$, then $f''(X)$ is null along $W$ by \cref{prop:ultraproduct-b}(iv);
since $\hs{d'_p}{1\otimes f_\psi(X)_{p_2}}=\hs{d_{\psi,p_2}}{f_\psi(X)_{p_2}}$ and the image of $W$ under the second
projection is an ultrafilter finer than $U_\psi$, hence equal to $U_\psi$, $f_\psi(X)$ is null along
$(U_\psi,d_\psi)$, so $X=0$. For the third apply (iii) to an approximate map of $\mathcal B$ and
the approximate map of $\Mat2$ with one point, dimension $2$ and the identity. For the fourth apply
the first to $\mathcal B$ and $\Alg$, then the third to the resulting algebra, and compose as in the
proof of \cref{lem:corners}(xii).
\end{proof}

\section{The test power and the reduction to five binary relations}\label{sec:reduction}

This section proves \cref{thm:bi}. The first subsection defines the structures $\BI Ie$ and the
statement $\Char QIe$. The second reduces the existence of a gadget to the classicality of the
quantum homomorphisms from one power of the structure, the test power, and compares the classes
$\mqc$, $\mcs$ and $\mft$. The third shows that if a constraint system $I$ has no operator solution
in a class $Q$, then every ordinary quantum homomorphism from a power of $\BI Ie$ to $\BI Ie$ in an
algebra of $Q$ is classical. The fourth shows that an operator solution yields a nonclassical
oracular endomorphism of $\BI Ie$ and excludes gadgets of both kinds, and concludes the proof.

\subsection{The structures \texorpdfstring{$\BI Ie$}{B\_I(e)}}

\begin{definition}\label{def:bi-tables}
Let $I$ be a constraint system with variables $V$ and constraints $\Gamma$.
\begin{enumerate}[label=(\roman*)]
\item The set $\BVar I$ is the disjoint union of $V$, of a set $\{z_\gamma:\gamma\in\Gamma\}$ and of
$\{u,v\}$. The values of $z\in\BVar I$ form the set $\dom z$, which is the set of values of $z$ in
$I$ if $z\in V$, the set $R_\gamma$ if $z=z_\gamma$, and $\{0,1\}$ if $z\in\{u,v\}$.
\item The set $\BTab I$ of \emph{tables} consists of $\tE z$ for $z\in\BVar I$, of $\tG\gamma i$ for
$\gamma\in\Gamma$ and $i\in\nset{r_\gamma}$, and of $\tNOT$, $\tAND$ and $\tM$, all distinct. The
arity of $\tE z$, $\tG\gamma i$ and $\tNOT$ is $2$, and that of $\tAND$ and $\tM$ is $3$.
\item The set $\BConst I$ of \emph{constants} consists of $\kzero$, $\kone$, $\kcol$, of
$\kv za$ for $z\in\BVar I$ and $a\in\dom z$, and of $\kt T$ for $T\in\BTab I$, all distinct.
\item The set $\BBase I$ of \emph{base elements} is the disjoint union of $\BVar I$, of a set
$\{\sw\}$ and of $\BConst I$. For $b\in\{0,1\}$ let $\bit b$ be the constant $\kone$ if $b=1$ and
$\kzero$ if $b=0$.
\item For a table $T$ of arity $r$ the set $\tup T$ of its \emph{rows} is the following set of
tuples $\nset r\to\BBase I$:
\[
\begin{aligned}
\tup{\tE z}&=\{(\sw,z)\}\cup\{(\kcol,\kv za):a\in\dom z\},\\
\tup{\tG\gamma i}&=\{(z_\gamma,x_{\gamma,i})\}
\cup\{(\kv{z_\gamma}t,\kv{x_{\gamma,i}}{t_i}):t\in R_\gamma\},\\
\tup{\tNOT}&=\{(\bit0,\bit1),(\bit1,\bit0)\},\\
\tup{\tAND}&=\{(\bit a,\bit b,\bit{a\wedge b}):a,b\in\{0,1\}\},\\
\tup{\tM}&=\{(\bit1,w,w):w\in\BBase I\}\cup\{(\bit0,w,\bit0):w\in\BBase I\}.
\end{aligned}
\]
\end{enumerate}
\end{definition}

\begin{definition}\label{def:bi}
Let $I$ be a constraint system. The set $\BElt I$ is the disjoint union of $\BBase I$ and of the set
of pairs $\rw Tt$ with $T\in\BTab I$ and $t\in\tup T$. The \emph{coordinate maps}
$\crd1,\crd2,\crd3,\crd4\colon\BElt I\to\BBase I$ are given by $\crd j(w)=w$ for $j\in\{1,2,3\}$
and $\crd4(w)=\kzero$ for $w\in\BBase I$, and, for a table $T$ of arity $r$ and $t\in\tup T$, by
$\crd j\rw Tt=t_{j-1}$ if $j\le r$, $\crd j\rw Tt=\kzero$ if $r<j\le3$, and $\crd4\rw Tt=\kt T$.
Let $\sigfive$ be the signature with symbols $\nset5$, written $R_0,\dots,R_4$, all of arity $2$, and let $N_I$ be the number
of elements of $\BConst I$. For a bijection $e\colon\BConst I\to\nset{N_I}$, the structure
$\BI Ie$ over $\sigfive$ has carrier $\BElt I$ and the relations
\[
\begin{aligned}
\Rel{R_0}{\BI Ie}&=\{(e^{-1}(k),e^{-1}(k+1)):k\in\N,\ k+1<N_I\},\\
\Rel{R_l}{\BI Ie}&=\{(w,\crd l(w)):w\in\BElt I\}\qquad(l=1,2,3,4),
\end{aligned}
\]
where the constants $e^{-1}(k)$ and the values $\crd l(w)$ are regarded as base elements, that is,
as elements of $\BElt I$.
\end{definition}

For a signature $\sigma$ all of whose symbols have arity $2$ and structures $X$ and $A$ over
$\sigma$ such that two tuples of one relation of $A$ with the same first entry are equal, every
quantum homomorphism $p\colon X\qto0A$ in a C*-algebra is a quantum homomorphism $X\qto1A$; in
particular this holds for $A=\BI Ie$ and every structure $X$ over $\sigfive$.

\begin{proposition}\label{prop:bi-size}
Let $I$ be a constraint system with variables $V$, sets of values $D_x$ ($x\in V$) and constraints
$\Gamma$, and put
\[
z=\card V+\card\Gamma+2,\quad d=\sum_{x\in V}\card{D_x}+\sum_{\gamma\in\Gamma}\card{R_\gamma}+4,\quad
t=z+\sum_{\gamma\in\Gamma}r_\gamma+3,\quad N=3+d+t,\quad b=z+1+N.
\]
\begin{enumerate}[label=(\roman*)]
\item $\card{\BVar I}=z$, $\sum_{y\in\BVar I}\card{\dom y}=d$, $\card{\BTab I}=t$, $N_I=N$ and
$\card{\BBase I}=b$.
\item $\card{\BElt I}=3b+z+d+\sum_{\gamma\in\Gamma}r_\gamma(1+\card{R_\gamma})+6$.
\item $\card{\BElt{\Ith}}=1348$, and $\card{\BElt K}=4787$ for the system $K$ of \cref{def:systemk}.
\end{enumerate}
\end{proposition}

\begin{proof}
(i) is read off \cref{def:bi-tables}: $\BVar I$ adds $\card\Gamma+2$ variables to $V$, their value
sets add $\sum_\gamma\card{R_\gamma}+4$ values, the tables are the $z$ tables $\tE y$, the
$\sum_\gamma r_\gamma$ tables $\tG\gamma i$ and $\tNOT$, $\tAND$, $\tM$, the constants are
$\kzero,\kone,\kcol$, the $d$ value constants and the $t$ table constants, and the base elements
are the $z$ variables, $\sw$ and the $N$ constants. (ii) The map $b\mapsto\bit b$ is injective, so
the rows of $\tNOT$ and $\tAND$ number $2$ and $4$; $\tM$ has $2b$ rows, $\tE y$ has
$1+\card{\dom y}$ rows and $\tG\gamma i$ has $1+\card{R_\gamma}$ rows. So $\BElt I$ has
$b+(z+d)+\sum_\gamma r_\gamma(1+\card{R_\gamma})+2+4+2b$ elements. (iii) For $\Ith$ there are $27$
variables and $19$ constraints of arity $3$, with $3$ allowed tuples for $\cn{one}$ and $4$ for each
of the $18$ parity constraints, so $z=48$, $d=133$, $t=108$, $N=244$, $b=293$ and
$\card{\BElt{\Ith}}=879+48+133+282+6=1348$. For $K$ the $96$ variables and $70$ parity constraints of
arity $3$ with $4$ allowed tuples each give $z=168$, $d=476$, $t=381$, $N=860$, $b=1029$ and
$\card{\BElt K}=3087+168+476+1050+6=4787$.
\end{proof}

\begin{definition}\label{def:charfor}
Let $Q$ be a class, $I$ a constraint system and $e\colon\BConst I\to\nset{N_I}$ a bijection, and put
$B=\BI Ie$. We write $\NC QB$ if there are a C*-algebra $\Alg\in\mathcal U$ with $Q(\Alg)$ and a
quantum homomorphism $p\colon B\qto1B$ in $\Alg$ that is not classical. We write $\Char QIe$ for
the conjunction of the following four statements:
\begin{enumerate}[label=(\roman*)]
\item $\Sol QI$ if and only if $\NC QB$;
\item $\Sol QI$ if and only if not $\Gad Q1B$;
\item $\Sol QI$ if and only if not $\Gad Q0B$;
\item if not $\Sol QI$, then for every finite set $J$, every C*-algebra $\Alg\in\mathcal U$ with
$Q(\Alg)$ and every quantum homomorphism $p\colon\Pow BJ\qto0B$ in $\Alg$, the family $p$ is
classical.
\end{enumerate}
\end{definition}

\subsection{The test power}

\begin{definition}\label{def:testpower}
Let $A$ be a structure over $\sigma$. The \emph{test power} of $A$ is the power
$\Pow A{\Dom A\times\Dom A}$, and its two \emph{distinguished points} are the maps
$\pi_1\colon(a,b)\mapsto a$ and $\pi_2\colon(a,b)\mapsto b$, elements of its carrier. For a finite
set $J$ and $j\in J$, the \emph{evaluation family} at $j$ is the family
$(\ind{w(j)=c})_{w\in\Dom{\Pow AJ},\,c\in\Dom A}$ of elements $0$ and $1$ of $C(\{\ast\})$.
\end{definition}

\begin{proposition}\label{prop:testpower}
Let $A$ be a structure over $\sigma$ and $o\in\{0,1\}$.
\begin{enumerate}[label=(\roman*)]
\item For every finite set $J$ and $j\in J$, the evaluation family at $j$ is a quantum homomorphism
$\Pow AJ\qto1A$ in $C(\{\ast\})$.
\item Let $Q$ be a class with $Q(C(\{\ast\}))$. If for every C*-algebra $\Alg\in\mathcal U$ with
$Q(\Alg)$ every quantum homomorphism $p\colon\Pow A{\Dom A\times\Dom A}\qto oA$ in $\Alg$ is
classical, then $\Gad QoA$ holds, witnessed by the test power and its two distinguished points.
\item Let $(G,x,y)$ be a commutativity gadget for $A$, for $\mcs$ in the framework $o$. Then for
every finite set $J$ and all $a,b\in\Dom{\Pow AJ}$ there are a nonzero C*-algebra
$\mathcal C\in\mathcal U$ and a quantum homomorphism $\varphi\colon G\qto o{\Pow AJ}$ in
$\mathcal C$ with $\varphi_{x,a}=1$ and $\varphi_{y,b}=1$. The same holds with $\mq$, $\mft$ or $\mqa$
in place of $\mcs$ and the condition $Q(\mathcal C)$ in place of nonzero.
\item If $\Gad{\mcs}oA$ holds, then for every finite set $J$ and every C*-algebra $\mathcal D\in\mathcal
U$, every quantum homomorphism $p\colon\Pow AJ\qto oA$ in $\mathcal D$ is classical. For $Q$ one of
$\mq$, $\mft$ and $\mqa$: if $\Gad QoA$ holds, then for every finite set $J$ and every C*-algebra
$\mathcal D\in\mathcal U$ with $Q(\mathcal D)$, every quantum homomorphism
$p\colon\Pow AJ\qto oA$ in $\mathcal D$ is classical.
\end{enumerate}
\end{proposition}

\begin{proof}
(i) The entries are $0$ and $1$, hence projections, and they commute. For each $w$ exactly one
$c$, namely $w(j)$, has entry $1$, so the row sums are $1$. Let $t\in\Rel R{\Pow AJ}$ and
$s\notin\Rel RA$. Since $(t_0(j),\dots,t_{\ar R-1}(j))\in\Rel RA$, some position $i$ has
$t_i(j)\ne s_i$, and the factor at $i$ of the ordered product is $0$.

(ii) The triple $(\Pow A{\Dom A\times\Dom A},\pi_1,\pi_2)$ is a gadget. For $a,b\in\Dom A$ the
evaluation family at $(a,b)$ is a quantum homomorphism in the framework $o$ by (i) and
\cref{lem:measurements-c}(i), lies in $C(\{\ast\})$, which satisfies $Q$, and has the entries
$\ind{\pi_1(a,b)=a}=1$ and $\ind{\pi_2(a,b)=b}=1$. The commutation clause is the hypothesis applied
to the entries at $\pi_1$ and $\pi_2$.

For (iii) and (iv) let $Q$ be one of $\mcs$, $\mq$, $\mft$ and $\mqa$; for $Q=\mcs$, ``$Q(\mathcal C)$''
reads ``$\mathcal C$ is nonzero''. We use three properties of $Q$. First, $Q(C(\{\ast\}))$ holds
(\cref{lem:corners}(ii), \cref{prop:ultraproduct}(iii)). Second, for C*-algebras
$\mathcal B,\mathcal D\in\mathcal U$ with $Q(\mathcal B)$ and $Q(\mathcal D)$ there are
$\mathcal C\in\mathcal U$ with $Q(\mathcal C)$ and unital $*$-homomorphisms
$\iota\colon\mathcal B\to\mathcal C$ and $\iota'\colon\mathcal D\to\mathcal C$ with commuting images
(\cref{lem:corners}(viii), \cref{prop:ultraproduct-c}(iv)). Third, for every nonzero
$X\in\mathcal D$ these can be chosen with $\iota'(X)\ne0$, where for $Q=\mcs$ the algebra
$\mathcal D$ is an arbitrary nonzero C*-algebra in $\mathcal U$ (\cref{lem:corners}(ix), (x) and
(xi), \cref{prop:ultraproduct-c}(iv)).

(iii) The proof is by induction over finite sets. If $J$ and $J'$ are in bijection by
$\epsilon\colon J\to J'$, the bijection $w\mapsto w\circ\epsilon^{-1}$ from $\Dom{\Pow AJ}$ to
$\Dom{\Pow A{J'}}$ preserves and reflects the relations of the powers, so a pinned quantum
homomorphism for $J$ and $(a\circ\epsilon,b\circ\epsilon)$ gives one for $J'$ and $(a,b)$ by
\cref{lem:measurements-c}(iv). If $J$ is empty, $\Pow AJ$ has a single point and every tuple
belongs to each of its relations; the family with all entries $1$ in $C(\{\ast\})$ is a quantum
homomorphism $G\qto o\Pow AJ$, pinned at the unique point. Now let $J=J_0\sqcup\{\ast\}$, and let
$a,b\in\Dom{\Pow AJ}$. By induction there is $\varphi\colon G\qto o\Pow A{J_0}$ in some
$\mathcal C_1$ with $Q(\mathcal C_1)$ pinned at the restrictions of $a$ and $b$ to $J_0$, and by the
gadget property there is $\pi\colon G\qto oA$ in some $\mathcal B$ with $Q(\mathcal B)$ pinned at
$a(\ast)$ and $b(\ast)$. Let $\iota\colon\mathcal C_1\to\mathcal C$ and
$\iota'\colon\mathcal B\to\mathcal C$ have commuting images, with $Q(\mathcal C)$. Put
\[
\psi_{g,c}=\iota(\varphi_{g,c|_{J_0}})\,\iota'(\pi_{g,c(\ast)})\qquad(g\in\Dom G,\ c\in\Dom{\Pow AJ}).
\]
Each entry is a product of commuting projections. The row sum is
$\sum_{c_0\in\Dom{\Pow A{J_0}}}\sum_{a'\in\Dom A}\iota(\varphi_{g,c_0})\iota'(\pi_{g,a'})=1$. If
$t\in\Rel RG$ and $s\notin\Rel R{\Pow AJ}$, then by the commutation of the two images the ordered
product of the $\psi_{t_k,s_k}$ is the product of
$\iota(\prod_k\varphi_{t_k,s_k|_{J_0}})$ and $\iota'(\prod_k\pi_{t_k,s_k(\ast)})$; some coordinate
$j\in J$ has $(s_k(j))_k\notin\Rel RA$, and the first factor vanishes if $j\in J_0$, the second if
$j=\ast$. For $o=1$ the entries at positions of one tuple $t\in\Rel RG$ are products of commuting
factors that commute pairwise, so they commute. Finally $\psi_{x,a}=\iota(1)\iota'(1)=1$ and
likewise $\psi_{y,b}=1$.

(iv) Let $(G,x,y)$ be a gadget, $p\colon\Pow AJ\qto oA$ in $\mathcal D$, $w,w'\in\Dom{\Pow AJ}$ and
$a,b\in\Dom A$, and assume that $X=p_{w,a}p_{w',b}-p_{w',b}p_{w,a}\ne0$; then $\mathcal D$ is
nonzero. By (iii) there is $\varphi\colon G\qto o\Pow AJ$ in some $\mathcal C_1$ with
$Q(\mathcal C_1)$, $\varphi_{x,w}=1$ and $\varphi_{y,w'}=1$, and by the third property there are
$\iota\colon\mathcal C_1\to\mathcal C$ and $\iota'\colon\mathcal D\to\mathcal C$ with commuting
images, $Q(\mathcal C)$ and $\iota'(X)\ne0$. By \cref{lem:measurements-c}(ii) and
\cref{lem:measurements-b}(ii) the composite $\Phi$ of $\iota(\varphi)$ and $\iota'(p)$ is a quantum
homomorphism $G\qto oA$ in $\mathcal C$, so $\Phi_{x,a}$ and $\Phi_{y,b}$ commute. By the remark on
pinned rows after the definition of the composite in \cref{sec:measurements},
$\Phi_{x,a}=\iota'(p_{w,a})$ and $\Phi_{y,b}=\iota'(p_{w',b})$. Therefore
$\iota'(X)=\Phi_{x,a}\Phi_{y,b}-\Phi_{y,b}\Phi_{x,a}=0$, a contradiction.
\end{proof}

The next proposition compares the classes with a trace. For C*-algebras $\Alg$ and $\mathcal B$ we
write $\Alg\times\mathcal B$ for their product with the coordinatewise operations and the maximum
norm.

\begin{proposition}\label{prop:testpower-b}
\begin{enumerate}[label=(\roman*)]
\item Let $G$ and $A$ be structures over $\sigma$, $o\in\{0,1\}$, and let $\varphi\colon G\qto oA$
in a C*-algebra $\Alg$ and $\pi\colon G\qto oA$ in a C*-algebra $\mathcal B$. Then
$((\varphi_{g,c},\pi_{g,c}))_{g,c}\colon G\qto oA$ in $\Alg\times\mathcal B$.
\item Let $\Alg,\mathcal B\in\mathcal U$ be C*-algebras and $\tau$ a tracial state of $\mathcal B$.
Then $(a,b)\mapsto\tau(b)$ is a tracial state of $\Alg\times\mathcal B$, so
$\mqc(\Alg\times\mathcal B)$ holds. Every C*-algebra with a tracial state is nonzero.
\item For every structure $A$ over $\sigma$ and every $o\in\{0,1\}$, $\Gad{\mqc}oA$ holds if and only
if $\Gad{\mcs}oA$ holds, and $\Gad{\mcs}oA$ implies $\Gad{\mft}oA$. More generally, $\Gad{\mcs}oA$
implies $\Gad QoA$ for every class $Q$ with $Q(C(\{\ast\}))$.
\end{enumerate}
\end{proposition}

\begin{proof}
(i) All conditions hold coordinatewise, and the ordered product of pairs is the pair of the
ordered products. (ii) The map is linear, takes $1$ to $1$, takes $(a,b)^*(a,b)$ to
$\tau(b^*b)\ge0$ and is tracial because $\tau$ is. If $\tau$ is a tracial state of an algebra in
which $1=0$, then $1=\tau(1)=\tau(0)=0$, which is absurd.

(iii) Let $(G,x,y)$ be a gadget for $A$, for $\mqc$ in the framework $o$; we show that it is one for
$\mcs$. The pinned quantum homomorphisms of the first clause live in algebras with a tracial
state, which are nonzero by (ii). Let $\varphi\colon G\qto oA$ in a nonzero C*-algebra
$\Alg\in\mathcal U$ and $a,b\in\Dom A$. The carrier $\Dom A$ is nonempty, since otherwise the row of
$x$ would give $0=1$ in $\Alg$; choose $a_0\in\Dom A$ and, by the first clause, a quantum
homomorphism $\pi\colon G\qto oA$ in an algebra $\mathcal B\in\mathcal U$ with a tracial state
$\tau$. By (i) the pair $(\varphi,\pi)$ is a quantum homomorphism in $\Alg\times\mathcal B$, which
satisfies $\mqc$ by (ii); so $(\varphi_{x,a},\pi_{x,a})$ and $(\varphi_{y,b},\pi_{y,b})$ commute, and
so do their first coordinates. Conversely, let $\Gad{\mcs}oA$ hold and let $Q$ be a class with
$Q(C(\{\ast\}))$. By \cref{prop:testpower}(iv), every quantum homomorphism
$\Pow A{\Dom A\times\Dom A}\qto oA$ in any C*-algebra of $\mathcal U$ is classical, so
\cref{prop:testpower}(ii) gives $\Gad QoA$. The classes $\mqc$ and $\mft$ contain $C(\{\ast\})$ by
\cref{lem:corners}(ii).
\end{proof}

The following corollary states the criterion of \cite[Theorems~4.1 and~4.4, pp.~18--19]{CDZ} for the five
classes at the single test power. Part (iii) concerns the passage from ordinary to oracular gadgets;
\cite[Theorem~6.4(v), p.~29]{CDZ} states that a structure with a $Q$-gadget has an oracular
$Q$-gadget.

\begin{corollary}\label{cor:canonical-test}
Let $Q\in\{\mq,\mqa,\mft,\mqc,\mcs\}$, let $A$ be a structure over $\sigma$ and $o\in\{0,1\}$. For a
finite set $J$, say that $J$ is \emph{classical for $Q$} if for every C*-algebra $\Alg$ with
$Q(\Alg)$ every quantum homomorphism $p\colon\Pow AJ\qto oA$ in $\Alg$ is classical.
\begin{enumerate}[label=(\roman*)]
\item $\Gad QoA$ holds if and only if $\Dom A\times\Dom A$ is classical for $Q$.
\item If $\Gad QoA$ holds, then every finite set $J$ is classical for $Q$.
\item If $\Gad Q0A$ holds, then $\Gad Q1A$ holds.
\end{enumerate}
\end{corollary}

\begin{proof}
For $Q\ne\mqc$, (ii) is \cref{prop:testpower}(iv). For $Q=\mqc$, $\Gad{\mqc}oA$ gives
$\Gad{\mcs}oA$ by \cref{prop:testpower-b}(iii), and then every quantum homomorphism from $\Pow AJ$ in
any C*-algebra of $\mathcal U$ is classical by \cref{prop:testpower}(iv). The class $Q$ contains
$C(\{\ast\})$ by \cref{lem:corners}(ii) and \cref{prop:ultraproduct}(iii). So (i) follows from (ii)
and \cref{prop:testpower}(ii). For (iii), let $\Gad Q0A$ hold. Every quantum homomorphism
$\Pow A{\Dom A\times\Dom A}\qto1A$ in an algebra of $Q$ is one in the framework $0$
(\cref{lem:measurements-c}(i)), hence classical by (ii) for $o=0$; so \cref{prop:testpower}(ii) for
$o=1$ gives $\Gad Q1A$.
\end{proof}

\subsection{The unsolvable case}

Throughout this subsection and the next, $I$ is a constraint system with variables $V$ and
constraints $\Gamma$, $e\colon\BConst I\to\nset{N_I}$ is a bijection and $B=\BI Ie$. For a finite
set $J$ and $w\in\BElt I$ we write $\bar w\in\Dom{\Pow BJ}$ for the constant map with value $w$, and
a map $a\colon J\to\BBase I$ is regarded as an element of $\Dom{\Pow BJ}$. For a tuple
$w\in\Dom{\Pow BJ}$ and $l\in\{1,2,3,4\}$ we write $\crd lw=\crd l\circ w$.

The main result of this subsection, \cref{prop:unsolvable} at its end, rests on three
propositions. \Cref{prop:unsolvable-b,prop:unsolvable-c} hold for every ordinary quantum
homomorphism $h\colon\Pow BJ\qto0B$ in a C*-algebra and do not use any hypothesis on $I$;
\cref{prop:unsolvable-d} turns a nonzero switch entry into an operator solution.

\begin{proposition}\label{prop:unsolvable-b}
Let $J$ be a finite set, $\Alg$ a C*-algebra and $h\colon\Pow BJ\qto0B$ in $\Alg$.
\begin{enumerate}[label=(\roman*)]
\item For every constant $\kappa\in\BConst I$, $h_{\bar\kappa,\kappa}=1$.
\item For every $w\in\Dom{\Pow BJ}$, $l\in\{1,2,3,4\}$ and $b\in\BElt I$,
$h_{\crd lw,b}=\sum_{w'\in\BElt I,\ \crd l(w')=b}h_{w,w'}$.
\item For all $w\in\Dom{\Pow BJ}$ and $w'\in\BElt I$,
$h_{w,w'}=h_{\crd1w,\crd1(w')}\,h_{\crd2w,\crd2(w')}\,h_{\crd3w,\crd3(w')}\,h_{\crd4w,\crd4(w')}$.
\item For every $a\colon J\to\BBase I$, $\sum_{c\in\BBase I}h_{a,c}=1$, and $h_{a,\rw Ts}=0$ for
every table $T$ and $s\in\tup T$. For every table $T$ and every map $t\colon J\to\tup T$, writing
$\rw Tt$ for the tuple $j\mapsto\rw T{t(j)}$, one has $h_{\rw Tt,w'}=0$ unless $w'=\rw Ts$ for some
$s\in\tup T$, and the elements $\rho_s=h_{\rw Tt,\rw Ts}$, $s\in\tup T$, are projections with
$\sum_s\rho_s=1$ and $\rho_s\rho_{s'}=0$ for $s\ne s'$.
\item Let $T$ be a table of arity $r$, $t\colon J\to\tup T$, and for $k\in\nset r$ let
$t_k\colon J\to\BBase I$ be the map $j\mapsto t(j)_k$. Then
$h_{t_k,c}=\sum_{s\in\tup T,\ s_k=c}\rho_s$ for every $c\in\BBase I$; the ordered product
$\prod_{k=0}^{r-1}h_{t_k,b_k}$ vanishes for every $b\colon\nset r\to\BBase I$ with $b\notin\tup T$;
and $h_{t_k,c}$ and $h_{t_{k'},c'}$ commute for all $k,k'\in\nset r$ and $c,c'\in\BBase I$.
\end{enumerate}
\end{proposition}

\begin{proof}
(i) The constants $\kzero$, $\kone$, $\kcol$ are distinct, so $N=N_I\ge3$. Write
$K(n)=e^{-1}(n)$ for $n<N$ and $x_{k,b}=h_{\overline{K(k)},b}$. For $k+1<N$ the pair
$(\overline{K(k)},\overline{K(k+1)})$ belongs to $\Rel{R_0}{\Pow BJ}$, so
$x_{k,b}x_{k+1,b'}=0$ whenever $(b,b')\notin\Rel{R_0}B$; and $\sum_bx_{k,b}=1$ for every $k$. We use
two consequences of a row sum: if $X\sum_bq_b=X$ and $Xq_b=0$ for $b\ne b_0$, then $X=Xq_{b_0}$; and
if $Xq_b=0$ for every $b$, then $X=0$; and the same on the left. Let $k+1<N$ and $n+1<N$. The only
$b'$ with $(K(n),b')\in\Rel{R_0}B$ is $K(n+1)$, so $x_{k,K(n)}=x_{k,K(n)}x_{k+1,K(n+1)}$; the only
$b$ with $(b,K(n+1))\in\Rel{R_0}B$ is $K(n)$, so $x_{k+1,K(n+1)}=x_{k,K(n)}x_{k+1,K(n+1)}$. Hence
$x_{k,K(n)}=x_{k+1,K(n+1)}$, and by induction $x_{k,K(n)}=x_{k+d,K(n+d)}$ whenever $k+d,n+d<N$.
Since $K(N-1)$ has no successor and $K(0)$ no predecessor in $\Rel{R_0}B$,
$x_{k,K(N-1)}=0$ for $k+1<N$ and $x_{k+1,K(0)}=0$ for $k+1<N$. An element $b$ that is not a constant
occurs in no pair of $\Rel{R_0}B$; using the successor of $K(k)$ if $k+1<N$ and its predecessor
otherwise, $x_{k,b}=0$. Now let $n\ne k$, both less than $N$. If $n<k$, then
$x_{k,K(n)}=x_{k-n,K(0)}=0$; if $n>k$, then $x_{k,K(n)}=x_{k+N-1-n,K(N-1)}=0$, as $k+N-1-n<N-1$.
Thus all entries of the row of $\overline{K(k)}$ except $x_{k,K(k)}$ vanish, and $x_{k,K(k)}=1$.
Taking $k=e(\kappa)$ gives the claim.

(ii) For every $j\in J$ the pair $(w(j),\crd l(w(j)))$ belongs to $\Rel{R_l}B$, so
$(w,\crd lw)\in\Rel{R_l}{\Pow BJ}$, and $h_{w,w'}h_{\crd lw,b}=0$ whenever $b\ne\crd l(w')$. The
claim is \eqref{eq:meas-push} for the rows of $w$ and $\crd lw$ and the map
$w'\mapsto\crd l(w')$.

(iii) By (ii) the right side is $\prod_{l=1}^4\sum_{w'',\ \crd l(w'')=\crd l(w')}h_{w,w''}$, which by
\eqref{eq:meas-prod} is the sum of $h_{w,w''}$ over the $w''$ with $\crd l(w'')=\crd l(w')$
for all four $l$. The four coordinate maps are jointly injective: $\crd4$ is $\kzero$ on base
elements and $\kt T$ on the rows of $T$, $\crd1$ is the identity on base elements, and a row
$\rw Tt$ is determined by $\kt T$ and its entries $\crd1,\dots,\crd r$. So the sum is $h_{w,w'}$.

(iv) In a row of projections summing to one, if the sum over a subset is $1$, every entry outside
the subset is $0$, by orthogonality. By (ii) with $l=4$, $h_{\crd4a,\kzero}$ is the sum of
$h_{a,w'}$ over the $w'$ with $\crd4(w')=\kzero$, the base elements; and $\crd4a=\overline{\kzero}$, so
this sum is $1$ by (i). This gives both assertions on $a$. For $\rw Tt$ we have
$\crd4\rw Tt=\overline{\kt T}$, and the same argument with $\kt T$ shows that the row of $\rw Tt$ is
supported on the $w'$ with $\crd4(w')=\kt T$, which are the rows of $T$. The $\rho_s$ are therefore
the restriction of a row of $h$ to the set supporting it; they are orthogonal projections summing
to one.

(v) The tuple $t_k$ is $\crd{k+1}\rw Tt$, so by (ii) and (iv),
$h_{t_k,c}=\sum_{w',\ \crd{k+1}(w')=c}h_{\rw Tt,w'}=\sum_{s,\ s_k=c}\rho_s$. By
\eqref{eq:meas-prod} for the family $(\rho_s)$, the ordered product
$\prod_kh_{t_k,b_k}$ is the sum of $\rho_s$ over the $s\in\tup T$ with $s_k=b_k$ for all $k$, which is
empty if $b\notin\tup T$. Similarly $h_{t_k,c}h_{t_{k'},c'}$ is the sum of $\rho_s$ over the $s$ with
$s_k=c$ and $s_{k'}=c'$, which is symmetric in the two factors.
\end{proof}

For $J$ and $h$ as in \cref{prop:unsolvable-b} and $\beta\colon J\to\{0,1\}$ we write
$\bit\beta\colon J\to\BBase I$ for the map $j\mapsto\bit{\beta(j)}$ and put
\[
F(\beta)=h_{\bit\beta,\bit1},\qquad Q_j=F(\mathbf 1_{\{j\}})\quad(j\in J),\qquad
g^j_{w,c}=Q_j\,h_{\bar w,c}\quad(w,c\in\BBase I),
\]
where $\mathbf 1_{\{j\}}$ is the indicator of $\{j\}$. For a ring with involution $\Alg$ and
$Q_0\in\Alg$, a family $g=(g_{w,c})_{w,c\in\BBase I}$ of elements of $\Alg$ is a
\emph{corner family} for $Q_0$ if every $g_{w,c}$ is a projection, $Q_0g_{w,c}=g_{w,c}=g_{w,c}Q_0$,
$\sum_cg_{w,c}=Q_0$ for every $w$, $g_{\kappa,\kappa}=Q_0$ for every constant $\kappa$, and
$\prod_{k=0}^{r-1}g_{t_k,b_k}=0$ for every table $T$ of arity $r$, every $t\in\tup T$ and every
$b\colon\nset r\to\BBase I$ with $b\notin\tup T$.

\begin{proposition}\label{prop:unsolvable-c}
Let $J$ be a finite set, $\Alg$ a C*-algebra and $h\colon\Pow BJ\qto0B$ in $\Alg$, and let
$\beta,\gamma\colon J\to\{0,1\}$.
\begin{enumerate}[label=(\roman*)]
\item For every base element $c\notin\{\bit0,\bit1\}$, $h_{\bit\beta,c}=0$; moreover
$F(\beta)=h_{\bit{\neg\beta},\bit0}$,
$F(\neg\beta)=1-F(\beta)$, $F(\beta)F(\gamma)=F(\beta\wedge\gamma)$, $F(0)=0$, $F(1)=1$, and
$F(\beta\vee\gamma)=F(\beta)+F(\gamma)$ if $\beta\wedge\gamma=0$; here $\neg$, $\wedge$, $\vee$ act
pointwise and $0,1$ are the constant maps.
\item $F(\beta)=\sum_{j,\ \beta(j)=1}Q_j$. The $Q_j$ are projections with $Q_jQ_k=0$ for $j\ne k$ and
$\sum_jQ_j=1$.
\item For every $j\in J$, every $a\colon J\to\BBase I$ and every $c\in\BBase I$, $Q_j$ commutes
with $h_{a,c}$, $F(\beta)h_{a,c}=F(\beta)h_{a',c}$ where $a'(k)=a(k)$ if $\beta(k)=1$ and
$a'(k)=\bit0$ otherwise, $Q_jh_{a,c}=Q_jh_{\overline{a(j)},c}$, and
$h_{a,c}=\sum_{k\in J}g^k_{a(k),c}$.
\item For every $j\in J$, $g^j$ is a corner family for $Q_j$.
\end{enumerate}
\end{proposition}

\begin{proof}
All steps apply \cref{prop:unsolvable-b}(v) to a map $t\colon J\to\tup T$ for one table $T$, in the
following form: if two columns satisfy, for every $s\in\tup T$, the condition $s_k=c$ exactly when
$s_{k'}=c'$, then $h_{t_k,c}=h_{t_{k'},c'}$; if no $s\in\tup T$ has $s_k=c$, then $h_{t_k,c}=0$; and
if $s_k=c\wedge s_{k'}=c'$ is equivalent to $s_{k''}=c''$, or to $s_{k''}=c''\wedge s_{k'''}=c'''$,
then $h_{t_k,c}h_{t_{k'},c'}$ equals $h_{t_{k''},c''}$, or
$h_{t_{k''},c''}h_{t_{k'''},c'''}$; all because both sides are sums of the $\rho_s$ over the same
set of $s$.

(i) Use the table $\tNOT$ with $t(j)=(\bit{\beta(j)},\bit{\neg\beta(j)})$. No row has first entry
outside $\{\bit0,\bit1\}$, and $s_0=\bit1$ exactly when $s_1=\bit0$; this gives the first two
assertions. Hence $F(\beta)+F(\neg\beta)=h_{\bit\beta,\bit1}+h_{\bit\beta,\bit0}$, which is the sum of
the row of $\bit\beta$ over the base elements, equal to $1$ by \cref{prop:unsolvable-b}(iv). Use
$\tAND$ with $t(j)=(\bit{\beta(j)},\bit{\gamma(j)},\bit{\beta(j)\wedge\gamma(j)})$: the rows with
$s_0=s_1=\bit1$ are those with $s_2=\bit1$, so $F(\beta)F(\gamma)=F(\beta\wedge\gamma)$. Next
$F(1)=h_{\overline{\kone},\kone}=1$ and $F(0)=F(0)h_{\overline\kzero,\kzero}=0$ by
\cref{prop:unsolvable-b}(i) and orthogonality of the row of $\overline\kzero$. Finally, if
$\beta\wedge\gamma=0$, then $F(\beta)F(\gamma)=F(0)=0$ and
$F(\beta\vee\gamma)=1-F(\neg\beta\wedge\neg\gamma)=1-(1-F(\beta))(1-F(\gamma))=F(\beta)+F(\gamma)$.

(ii) The first assertion follows from (i) by induction on the set $\{j:\beta(j)=1\}$, adding one
element at a time. The $Q_j$ are entries of $h$, hence projections; $Q_jQ_k=F(\mathbf 1_{\{j\}}\wedge
\mathbf 1_{\{k\}})=F(0)=0$ for $j\ne k$; and $\sum_jQ_j=F(1)=1$.

(iii) Use the table $\tM$ with $t(j)=(\bit{\beta(j)},a(j),a'(j))$, a row of $\tM$. Columns $0$ and
$1$ give commuting entries by \cref{prop:unsolvable-b}(v); for $\beta=\mathbf 1_{\{j\}}$ this is the
commutation of $Q_j$ and $h_{a,c}$. The rows of $\tM$ with $s_0=\bit1$ and $s_1=c$ are those with
$s_0=\bit1$ and $s_2=c$, because the rows with first entry $\bit1$ are $(\bit1,w,w)$; this gives
$F(\beta)h_{a,c}=F(\beta)h_{a',c}$. For $\beta=\mathbf 1_{\{j\}}$ the maps $a'$ for $a$ and for
$\overline{a(j)}$ coincide, which gives $Q_jh_{a,c}=Q_jh_{\overline{a(j)},c}$; and then
$h_{a,c}=(\sum_jQ_j)h_{a,c}=\sum_jQ_jh_{\overline{a(j)},c}=\sum_jg^j_{a(j),c}$.

(iv) Since $Q_j$ commutes with $h_{\bar w,c}$ by (iii), $g^j_{w,c}$ is a projection,
$Q_jg^j_{w,c}=g^j_{w,c}$ by idempotence and $g^j_{w,c}Q_j=g^j_{w,c}$ by commutation. The row sums
are $Q_j\sum_ch_{\bar w,c}=Q_j$ by \cref{prop:unsolvable-b}(iv), and
$g^j_{\kappa,\kappa}=Q_jh_{\bar\kappa,\kappa}=Q_j$ by \cref{prop:unsolvable-b}(i). For $t\in\tup T$
and $b\notin\tup T$, moving the commuting factors $Q_j$ to the left gives
$\prod_kg^j_{t_k,b_k}=Q_j^r\prod_kh_{\overline{t_k},b_k}$, and the second factor vanishes by
\cref{prop:unsolvable-b}(v) applied to the constant map $J\to\tup T$ with value $t$.
\end{proof}

\begin{proposition}\label{prop:unsolvable-d}
\begin{enumerate}[label=(\roman*)]
\item Let $\mathcal C$ be a C*-algebra and let $(q_{x,a})_{x\in V,\,a\in\dom x}$ and
$(q'_{\gamma,t})_{\gamma\in\Gamma,\,t\in R_\gamma}$ be families of projections of $\mathcal C$ with
$\sum_aq_{x,a}=1$ for every $x$ and $\sum_tq'_{\gamma,t}=1$ for every $\gamma$, such that
$q'_{\gamma,t}q_{x_{\gamma,i},b}=0$ for all $\gamma$, $i\in\nset{r_\gamma}$, $t\in R_\gamma$ and
$b\in\dom{x_{\gamma,i}}$ with $b\ne t_i$. Then $q$ is an operator solution of $I$ in $\mathcal C$.
\end{enumerate}
Let $\Alg$ be a C*-algebra, $Q_0\in\Alg$ and $g$ a corner family for $Q_0$ in $\Alg$.
\begin{enumerate}[label=(\roman*),resume]
\item For every $z\in\BVar I$, $g_{z,z}=Q_0-g_{\sw,\kcol}$ and
$g_{\sw,\kcol}=\sum_{a\in\dom z}g_{z,\kv za}$.
\item If $g_{\sw,\kcol}=0$, then $g_{w,c}=Q_0$ for $w=c$ and $g_{w,c}=0$ for $w\ne c$.
\item For every $z\in\BVar I$ and $a\in\dom z$,
$g_{\sw,\kcol}\,g_{z,\kv za}=g_{z,\kv za}=g_{z,\kv za}\,g_{\sw,\kcol}$.
\item Let $Q$ be one of $\mq$, $\mft$, $\mcs$ and $\mqa$. If the algebra $\Alg$ of the preceding
paragraph belongs to $\mathcal U$, satisfies $Q(\Alg)$, and $g_{\sw,\kcol}\ne0$, then $\Sol QI$
holds.
\end{enumerate}
\end{proposition}

\begin{proof}
(i) The rows $q'_{\gamma,\cdot}$ are orthogonal by \eqref{eq:meas-orth}, and by
\eqref{eq:meas-push} for the map $t\mapsto t_i$,
$q_{x_{\gamma,i},b}=\sum_{t\in R_\gamma,\ t_i=b}q'_{\gamma,t}$. Two such sums for the same $\gamma$
commute, since by \eqref{eq:meas-prod} their product in either order is the sum over the
intersection of the index sets. For a tuple $t\notin R_\gamma$, \eqref{eq:meas-prod} gives
$\prod_iq_{x_{\gamma,i},t_i}=\sum_{s\in R_\gamma,\ s=t}q'_{\gamma,s}=0$.

For (ii) to (iv) we use the forbidden products of the two-element tables in the following form:
if $(w_0,w_1)\in\tup T$ and $(b_0,b_1)\notin\tup T$, then $g_{w_0,b_0}g_{w_1,b_1}=0$. The rows of
$\tE z$ are $(\sw,z)$ and $(\kcol,\kv za)$, $a\in\dom z$. With the two consequences of row sums used
in the proof of \cref{prop:unsolvable-b}(i), now with $Q_0$ in place of $1$, we obtain:
$g_{\sw,b}=0$ for $b\notin\{\sw,\kcol\}$, from the row of $u$ and the table $\tE u$; hence
$g_{\sw,\sw}+g_{\sw,\kcol}=Q_0$. Next $g_{\sw,\sw}=g_{\sw,\sw}g_{z,z}$, since the only row of $\tE z$
with first entry $\sw$ is $(\sw,z)$, and $g_{z,z}=g_{\sw,\sw}g_{z,z}$, since the only row with second
entry $z$ is $(\sw,z)$; so $g_{\sw,\sw}=g_{z,z}$. Further $g_{z,b}=0$ unless $b=z$ or $b=\kv za$ for
some $a$, so $g_{z,z}+\sum_ag_{z,\kv za}=Q_0$. These identities give (ii).

(iii) By (ii) and the hypothesis, $g_{z,z}=Q_0$ for $z\in\BVar I$; also $g_{\sw,\sw}=Q_0$ and
$g_{\kappa,\kappa}=Q_0$ for constants. For $w\ne c$, $g_{w,c}=g_{w,c}Q_0=g_{w,c}g_{w,w}=0$ by
\eqref{eq:meas-orth} with $Q=Q_0$.

(iv) By (ii), $g_{z,\kv za}g_{\sw,\kcol}=\sum_{a'}g_{z,\kv za}g_{z,\kv z{a'}}=g_{z,\kv za}$, by
\eqref{eq:meas-orth} with $Q=Q_0$; the other side is symmetric.

(v) Put $P=g_{\sw,\kcol}$, a nonzero projection. By (iv), $g_{z,\kv za}\in P\Alg P$, and it is a
projection of the corner. By (ii), $\sum_ag_{z,\kv za}=P$, the unit of $P\Alg P$. The corner
satisfies $Q$ by \cref{lem:corners}(i) and \cref{prop:ultraproduct-c}(ii). Put
$q_{x,a}=g_{x,\kv xa}$ for $x\in V$ and $q'_{\gamma,t}=g_{z_\gamma,\kv{z_\gamma}t}$ for $t\in R_\gamma$.
Since $(z_\gamma,x_{\gamma,i})\in\tup{\tG\gamma i}$ and
$(\kv{z_\gamma}t,\kv{x_{\gamma,i}}b)\notin\tup{\tG\gamma i}$ for $b\ne t_i$, we have
$q'_{\gamma,t}q_{x_{\gamma,i},b}=0$. By (i), $q$ is an operator solution of $I$ in $P\Alg P$, and
$P\Alg P\in\mathcal U$.
\end{proof}

Together with \cref{prop:unsolvable-c}(iv), the last conclusion of \cref{prop:unsolvable-d} gives
the classification of the unsolvable case.

\begin{proposition}\label{prop:unsolvable}
Let $Q$ be one of $\mq$, $\mft$, $\mcs$ and $\mqa$, and assume that $\Sol QI$ does not hold. Then for
every finite set $J$, every C*-algebra $\Alg\in\mathcal U$ with $Q(\Alg)$ and every quantum
homomorphism $h\colon\Pow BJ\qto0B$ in $\Alg$, the family $h$ is classical, and
$h_{w,w'}=\sum_{j\in J,\ w(j)=w'}Q_j$ for all $w\in\Dom{\Pow BJ}$ and $w'\in\BElt I$.
\end{proposition}

\begin{proof}[Proof of \cref{prop:unsolvable}]
Let $h\colon\Pow BJ\qto0B$ in $\Alg$ with $Q(\Alg)$. For every $j\in J$, $g^j$ is a corner family
for $Q_j$ by \cref{prop:unsolvable-c}(iv). If $g^j_{\sw,\kcol}\ne0$ for some $j$, then $\Sol QI$
holds by \cref{prop:unsolvable-d}(v), contrary to the hypothesis. Hence $g^j_{w,c}=\ind{w=c}Q_j$
for all $j,w,c$ by \cref{prop:unsolvable-d}(iii), and \cref{prop:unsolvable-c}(iii) gives
$h_{a,c}=\sum_{j,\ a(j)=c}Q_j$ for every $a\colon J\to\BBase I$ and $c\in\BBase I$. By
\cref{prop:unsolvable-b}(iii), every entry of $h$ is a product
\[
h_{w,w'}=\prod_{l=1}^4\ \sum_{j\in J,\ \crd l(w(j))=\crd l(w')}Q_j .
\]
For subsets $U,U'$ of $J$, \eqref{eq:meas-prod} applied to the orthogonal family $(Q_j)$
gives $(\sum_{U}Q_j)(\sum_{U'}Q_j)=\sum_{U\cap U'}Q_j=(\sum_{U'}Q_j)(\sum_UQ_j)$. So the product is
the sum of $Q_j$ over the $j$ with $\crd l(w(j))=\crd l(w')$ for all four $l$, that is, by the joint
injectivity of the coordinate maps (proof of \cref{prop:unsolvable-b}(iii)), over the $j$ with
$w(j)=w'$; and any two such sums commute, so $h$ is classical.
\end{proof}

\subsection{The solvable case and the characterisation}

Let $p$ be an operator solution of $I$ in a C*-algebra $\Alg$, and let $\iota\colon\Alg\to\mathcal C$
and $\mu\colon\Mat2\to\mathcal C$ be unital $*$-homomorphisms into a C*-algebra $\mathcal C$. For
$\gamma\in\Gamma$ and $t\in R_\gamma$ put $p_{\gamma,t}=\prod_{i=0}^{r_\gamma-1}p_{x_{\gamma,i},t_i}$.
For $z\in\BVar I$ and $a\in\dom z$ let
\[
m_{x,a}=\iota(p_{x,a})\ (x\in V),\quad m_{z_\gamma,t}=\iota(p_{\gamma,t}),\quad
m_{u,0}=\mu(E),\ m_{u,1}=\mu(1-E),\quad m_{v,0}=\mu(F_{\pi/4}),\ m_{v,1}=\mu(1-F_{\pi/4}),
\]
with $E$ and $F_{\pi/4}$ as in \cref{lem:corners}. Define $\sigma_{w,c}$ for $w,c\in\BBase I$ by
$\sigma_{\kappa,c}=\ind{c=\kappa}$ for constants $\kappa$, $\sigma_{\sw,c}=\ind{c=\kcol}$, and, for
$z\in\BVar I$, $\sigma_{z,c}=m_{z,a}$ if $c=\kv za$ and $\sigma_{z,c}=0$ if $c$ is not of this form.
Define $\Psi=(\Psi_{w,w'})_{w,w'\in\BElt I}$ by $\Psi_{w,c}=\sigma_{w,c}$ and $\Psi_{w,\rw Ts}=0$ for
base elements $w,c$, and, for a table $T$ of arity $r$ and $t\in\tup T$,
\[
\Psi_{\rw Tt,w'}=\ind{\crd4(w')=\kt T}\prod_{k=0}^{r-1}\sigma_{t_k,\crd{k+1}(w')} .
\]

\begin{proposition}\label{prop:solvable}
Let $Q$ be one of $\mq$, $\mft$, $\mcs$ and $\mqa$, and assume $\Sol QI$. Then $\NC QB$ holds, and
$\Gad QoB$ fails for $o=0$ and for $o=1$.
\end{proposition}

The proof uses the following properties of $\Psi$.

\begin{proposition}\label{prop:solvable-b}
Let $p$, $\iota$, $\mu$, $\sigma$ and $\Psi$ be as above.
\begin{enumerate}[label=(\roman*)]
\item For every $\gamma\in\Gamma$ the elements $p_{\gamma,t}$, $t\in R_\gamma$, are projections with
$\sum_tp_{\gamma,t}=1$; $p_{\gamma,t}$ commutes with $p_{x_{\gamma,i},b}$, and
$p_{\gamma,t}p_{x_{\gamma,i},b}=0$ for $b\ne t_i$.
\item For every table $T$ of arity $r$ and every $t\in\tup T$, the elements $\sigma_{t_k,c}$ and
$\sigma_{t_{k'},c'}$ commute for all $k,k'\in\nset r$ and $c,c'\in\BBase I$, and
$\prod_{k=0}^{r-1}\sigma_{t_k,b_k}=0$ for every $b\notin\tup T$.
\item $\Psi\colon B\qto1B$ in $\mathcal C$.
\item If $\mathcal C$ is nonzero, $\Psi_{u,\kv u0}$ and $\Psi_{v,\kv v0}$ do not commute; in
particular $\Psi$ is not classical.
\item If $\nu\colon\mathcal B\to\mathcal C$ is a unital $*$-homomorphism whose image commutes with the
images of $\iota$ and $\mu$, then $\nu(b)$ commutes with every $\Psi_{w,w'}$.
\end{enumerate}
\end{proposition}

\begin{proof}
(i) The factors of $p_{\gamma,t}$ are projections that commute pairwise, since they belong to one
scope; so $p_{\gamma,t}$ is a projection. Expanding the product of the row sums,
$1=\prod_i\sum_bp_{x_{\gamma,i},b}=\sum_t\prod_ip_{x_{\gamma,i},t_i}$ over all tuples $t$, and the
terms with $t\notin R_\gamma$ vanish. Each factor commutes with $p_{x_{\gamma,i},b}$. For
$b\ne t_i$, bring $p_{x_{\gamma,i},b}$ next to the factor $p_{x_{\gamma,i},t_i}$ and use
orthogonality of the row of $x_{\gamma,i}$.

We note the properties of $\sigma$ used below. Every $m_{z,a}$ is a projection, and
$\sum_am_{z,a}=1$ by the row sums of $p$, by (i) and by $E+(1-E)=1$. Hence every $\sigma_{w,c}$ is a
projection, $\sum_c\sigma_{w,c}=1$, the entries of one row $\sigma_{w,\cdot}$ are mutually orthogonal
and so commute, and for $w$ not in $\BVar I$ every $\sigma_{w,c}$ is $0$ or $1$ and commutes with
everything.

(ii) We go through the rows of the tables. If all entries of $t$ are constants, all $\sigma_{t_k,c}$
are $0$ or $1$, and for $b\ne t$ some factor $\sigma_{t_k,b_k}=\ind{b_k=t_k}$ is zero; this covers the
rows $(\kcol,\kv za)$ of $\tE z$, the rows $(\kv{z_\gamma}s,\kv{x_{\gamma,i}}{s_i})$ of $\tG\gamma i$ and
all rows of $\tNOT$ and $\tAND$. For the row $(\sw,z)$ of $\tE z$, commutation holds because
$\sigma_{\sw,\cdot}$ is scalar and the row of $z$ commutes with itself; if $b\notin\tup{\tE z}$, then
either $b_0\ne\kcol$ and $\sigma_{\sw,b_0}=0$, or $b_0=\kcol$ and $b_1$ is not of the form
$\kv za$, so $\sigma_{z,b_1}=0$. For the row $(z_\gamma,x_{\gamma,i})$ of $\tG\gamma i$, the entries
commute by (i) mapped by $\iota$; if $b\notin\tup{\tG\gamma i}$ and both factors are nonzero, then
$b=(\kv{z_\gamma}s,\kv{x_{\gamma,i}}c)$ with $c\ne s_i$, and
$\sigma_{z_\gamma,b_0}\sigma_{x_{\gamma,i},b_1}=\iota(p_{\gamma,s}p_{x_{\gamma,i},c})=0$ by (i). For a
row $(\bit1,w,w)$ of $\tM$, commutation holds because $\sigma_{\bit1,\cdot}$ is scalar and the row of
$w$ commutes with itself; if $b\notin\tup\tM$, either $b_0\ne\bit1$ and the first factor vanishes, or
$b_1\ne b_2$ and $\sigma_{w,b_1}\sigma_{w,b_2}=0$. For a row $(\bit0,w,\bit0)$, commutation is the
same, and if $b\notin\tup\tM$, then $b_0\ne\bit0$ or $b_2\ne\bit0$, and the first or the last factor
vanishes.

(iii) The entries $\Psi_{w,c}$ with $w$ base are projections, and the entries of a row of $T$ are
products of commuting projections by (ii), hence projections. For base $w$ the row sum is
$\sum_c\sigma_{w,c}=1$. For $\rw Tt$, the entries vanish unless $\crd4(w')=\kt T$, that is,
$w'=\rw Ts$ with $s\in\tup T$, and then $\crd{k+1}(w')=s_k$; so by (ii) and by expanding a product of
sums,
\[
\sum_{w'}\Psi_{\rw Tt,w'}=\sum_{s\in\tup T}\prod_k\sigma_{t_k,s_k}
=\sum_{b\colon\nset r\to\BBase I}\prod_k\sigma_{t_k,b_k}=\prod_k\sum_c\sigma_{t_k,c}=1 .
\]
All relations of $B$ are binary. For $R_0$, a pair of $\Rel{R_0}B$ consists of two constants
$\kappa,\kappa'$; the entries $\Psi_{\kappa,b}=\ind{b=\kappa}$ are scalars, and
$\Psi_{\kappa,b}\Psi_{\kappa',b'}\ne0$ only for $(b,b')=(\kappa,\kappa')\in\Rel{R_0}B$. For $R_l$,
$l\ge1$, a pair is $(x,\crd l(x))$, and we show that $\Psi_{x,b}\Psi_{\crd l(x),b'}=0$ for
$b'\ne\crd l(b)$ and that $\Psi_{x,b}$ commutes with $\Psi_{\crd l(x),b'}$. If $x$ is a base element
and $l=4$, then $\crd l(x)=\kzero$ is a constant, whose entries are scalars, and
$\Psi_{x,b}\ne0$ forces $b$ to be a base element with $\crd4(b)=\kzero$. If $x$ is a base element and
$l\le3$, then $\crd l(x)=x$, and both claims follow from the orthogonality and the commutation
within the row of $x$, noting $\crd l(b)=b$ for base $b$ and $\Psi_{x,b}=0$ for rows $b$. Let
$x=\rw Tt$. Then $\Psi_{x,b}\ne0$ forces $b=\rw T{t'}$ with $t'\in\tup T$. If $l=4$ or $l>r$, then
$\crd l(x)$ is the constant $\kt T$ or $\kzero$, equal to $\crd l(b)$, and its entries are scalars.
If $l\le r$, then $\crd l(x)=t_{l-1}$ and $\crd l(b)=t'_{l-1}$; for a base element $c\ne t'_{l-1}$
the element $\sigma_{t_{l-1},c}$ commutes with every factor of
$\Psi_{x,b}=\prod_k\sigma_{t_k,t'_k}$ by (ii) and annihilates the factor
$\sigma_{t_{l-1},t'_{l-1}}$, so the product vanishes; for a row $b'$ the entry
$\Psi_{t_{l-1},b'}$ is $0$. The commutation follows from (ii). Since the relations are binary, the
oracular condition asks for the commutation of entries at the two positions of a pair, just shown,
and at the same position, which holds within each row.

(iv) $\Psi_{u,\kv u0}=\mu(E)$ and $\Psi_{v,\kv v0}=\mu(F_{\pi/4})$, which do not commute by
\cref{lem:corners}(iv).

(v) $\nu(b)$ commutes with every $m_{z,a}$, hence with every $\sigma_{w,c}$, with their products and
with $0$ and $1$.
\end{proof}

\begin{proof}[Proof of \cref{prop:solvable}]
Let $p$ be an operator solution of $I$ in $\Alg\in\mathcal U$ with $Q(\Alg)$.

First, $\NC QB$. For $Q\in\{\mq,\mft,\mcs\}$, \cref{lem:corners}(viii) applied to $\Alg$ and $\Mat2$,
which satisfies $Q$ by \cref{lem:corners}(iii), gives $\mathcal C\in\mathcal U$ with $Q(\mathcal C)$
and unital $*$-homomorphisms $\iota\colon\Alg\to\mathcal C$ and $\mu\colon\Mat2\to\mathcal C$; for
$Q=\mqa$, \cref{prop:ultraproduct-c}(iv) gives the same. The algebra $\mathcal C$ is nonzero, and
by \cref{prop:solvable-b}(iii) and (iv), $\Psi\colon B\qto1B$ is a quantum homomorphism in
$\mathcal C$ that is not classical.

Second, let $(G,x,y)$ be a gadget for $B$, for $Q$ in the framework $o$. By its first clause there is
$\pi\colon G\qto oB$ in some $\mathcal B\in\mathcal U$ with $Q(\mathcal B)$, $\pi_{x,u}=1$ and
$\pi_{y,v}=1$, where the elements $u,v\in\BVar I$ of \cref{def:bi-tables} are regarded as
base elements. By \cref{lem:corners}(xii), or \cref{prop:ultraproduct-c}(iv) for $\mqa$, there are
$\mathcal C\in\mathcal U$ with $Q(\mathcal C)$ and unital $*$-homomorphisms $\nu$, $\iota$, $\mu$ from
$\mathcal B$, $\Alg$ and $\Mat2$ with pairwise commuting images. Let $\Psi$ be built from $p$,
$\iota$ and $\mu$. By \cref{lem:measurements-c}(i) and (ii), $\nu(\pi)\colon G\qto oB$ and
$\Psi\colon B\qto oB$, and by \cref{prop:solvable-b}(v) every entry of $\nu(\pi)$ commutes with
every entry of $\Psi$; so the composite $\Phi$ is a quantum homomorphism $G\qto oB$ in $\mathcal C$
by \cref{lem:measurements-b}(ii). By the second clause of the gadget, $\Phi_{x,\kv u0}$ and
$\Phi_{y,\kv v0}$ commute. By the remark on pinned rows after the definition of the composite in
\cref{sec:measurements}, the pinned rows give
$\Phi_{x,\kv u0}=\Psi_{u,\kv u0}$ and $\Phi_{y,\kv v0}=\Psi_{v,\kv v0}$, which do not commute by
\cref{prop:solvable-b}(iv), since $\mathcal C$ is nonzero. So no gadget exists.
\end{proof}

\begin{proof}[Proof of \cref{thm:bi}]
Let $Q$ be one of $\mq$, $\mqa$, $\mft$ and $\mcs$; we prove the four clauses of $\Char QIe$. The
class $Q$ contains $C(\{\ast\})$ by \cref{lem:corners}(ii) and \cref{prop:ultraproduct}(iii). If
$\Sol QI$ holds, then $\NC QB$ holds and neither $\Gad Q1B$ nor $\Gad Q0B$ holds, by
\cref{prop:solvable}. Assume that $\Sol QI$ does not hold. Clause (iv) is \cref{prop:unsolvable}.
For clauses (ii) and (iii), let $o\in\{0,1\}$; every quantum homomorphism
$\Pow B{\Dom B\times\Dom B}\qto oB$ in an algebra of $Q$ is in particular one in the framework $0$
and hence classical by \cref{prop:unsolvable}, so \cref{prop:testpower}(ii) gives $\Gad QoB$. For
clause (i), let $p\colon B\qto1B$ in an algebra $\Alg\in\mathcal U$ with $Q(\Alg)$. For a one-point
set $\{\ast\}$, the bijection $\Dom{\Pow B{\{\ast\}}}\to\Dom B$, $w\mapsto w(\ast)$, preserves and
reflects the relations, so by \cref{lem:measurements-c}(iii) and (i) the family
$(p_{w(\ast),a})_{w,a}$ is a quantum homomorphism $\Pow B{\{\ast\}}\qto0B$, classical by
\cref{prop:unsolvable}. Hence $p$ is classical and $\NC QB$ fails. This proves $\Char QIe$ for the
four classes and every $I$ and $e$.

Clauses (ii) and (iii) of $\Char QIe$ say that for both $o$, $\Gad QoB$ holds if and only if
$\Sol QI$ does not hold. For $\mqc$, \cref{prop:testpower-b}(iii) gives that $\Gad{\mqc}oB$ holds if
and only if $\Gad{\mcs}oB$ holds, hence if and only if $\Sol{\mcs}I$ does not hold.
\end{proof}

The block formula of \cref{prop:unsolvable} bounds the size of the powers of $B$ that carry a
gadget for $B$; the bound concerns gadgets whose structure is a power of $B$.

\begin{proposition}\label{prop:power-card}
Let $Q$ be one of $\mq$, $\mqa$, $\mft$ and $\mcs$, let $o\in\{0,1\}$, $J$ a finite set and
$w,w'\in\Dom{\Pow BJ}$. If $(\Pow BJ,w,w')$ is a commutativity gadget for $B$, for $Q$ in the
framework $o$, then $\card{\BElt I}^2\le\card J$.
\end{proposition}

\begin{proof}
If $\Sol QI$ holds, $B$ has no gadget for $Q$ by \cref{prop:solvable}. Otherwise let
$a,b\in\BElt I$, and take $\Alg$ with $Q(\Alg)$ and $p\colon\Pow BJ\qto oB$ in $\Alg$ with
$p_{w,a}=p_{w',b}=1$. Then $p$ is a quantum homomorphism in the framework $0$, and
\cref{prop:unsolvable} and \eqref{eq:meas-prod} give
$1=p_{w,a}p_{w',b}=\sum_{j\in J,\ (w(j),w'(j))=(a,b)}Q_j$. As $\Alg$ is nonzero, some $j$ has
$(w(j),w'(j))=(a,b)$. So $j\mapsto(w(j),w'(j))$ maps $J$ onto $\BElt I\times\BElt I$.
\end{proof}

\section{Tracial algebras and the system \texorpdfstring{$\Ith$}{I3}}\label{sec:tracial}

This section proves \cref{thm:tracial} below. Its first clause is \cref{prop:testpower-b}(iii).
The other clauses rest on the system $\Ith$ of \cref{def:ithree}: it has an operator solution in
$\MatA6{\Bop{\ltwo}}$ and none in an algebra with a tracial state, so that \cref{thm:bi} and
\cref{prop:solvable} separate $\mft$ from $\mcs$ and $\mqc$ at $\BI{\Ith}e$. The signed conjugation
block introduced here is used again for the system $K$ of \cref{sec:separations}.

Throughout, $\eta_b$ and commuting triples are as in \cref{sec:measurements}. For a family
$q=(q_{w,b})_{b\in\{0,1\}}$ of Boolean measurements we call $U_w=q_{w,0}-q_{w,1}$ its
\emph{reflections}. For elements $a,b$ of a ring $R$ we write $O(a,b)$ and $D(a,b)$ for the
$2\times2$ matrices over $R$
\[
O(a,b)=\begin{pmatrix}0&a\\b&0\end{pmatrix},\qquad D(a,b)=\begin{pmatrix}a&0\\0&b\end{pmatrix}.
\]

We use a signed version of Slofstra's seven-variable encoding of conjugation
\cite[proof of Proposition~4.2, equation~(4.1), pp.~18--19]{Slo}: we record the exact ring
identities and put a negative sign into the last parity equation.

\begin{definition}\label{def:signed-block}
Let $R$ be a ring with involution. A triple $(i,j,k)$ of elements of $R$ is \emph{conjugation data}
if $i$, $j$ and $k$ are self-adjoint, $i^2=j^2=k^2=1$, $iji=k$ and $jk=kj$. The \emph{signed
conjugation block} of a triple $(i,j,k)$ is the family $(Y_1,\dots,Y_7)$ of $2\times2$ matrices over
$R$
\[
Y_1=O(i,i),\ Y_2=O(1,1),\ Y_3=O(j,j),\ Y_4=O(ji,ij),\ Y_5=D(ijk,i),\ Y_6=D(jk,1),\ Y_7=D(j,k).
\]
Its six \emph{parity scopes} are the triples $(Y_1,Y_2,\hat\imath)$, $(Y_2,Y_3,\hat\jmath)$,
$(Y_3,Y_5,Y_4)$, $(Y_5,Y_6,\hat\imath)$, $(Y_1,Y_4,Y_7)$ and $(Y_7,Y_6,\hat k)$, where
$\hat x=D(x,x)$; they are the scopes of $\cn{par}_{m,1},\dots,\cn{par}_{m,6}$ in \cref{def:ithree}
below with $Y_l$ in place of $y_{m,l}$ and $(\hat\imath,\hat\jmath,\hat k)$ in place of
$(i_m,p,\kI m)$.
\end{definition}

\begin{definition}\label{def:ithree}
The constraint system $\Ith$ has the variables $p,q,r$, $i_m$ and $y_{m,l}$ for $m\in\{1,2,3\}$
and $l\in\{1,\dots,7\}$, each with the set of values $\{0,1\}$, and the constraints
$\cn{one}$ and $\cn{par}_{m,l}$ for $m\in\{1,2,3\}$ and $l\in\{1,\dots,6\}$, each of arity $3$.
Put $(\kI1,\kI2,\kI3)=(q,r,p)$. The constraint $\cn{one}$ has the scope $(p,q,r)$ and the allowed
tuples $(1,0,0)$, $(0,1,0)$ and $(0,0,1)$. For each $m$ the constraints
$\cn{par}_{m,1},\dots,\cn{par}_{m,6}$ have the scopes
\[
(y_{m,1},y_{m,2},i_m),\ (y_{m,2},y_{m,3},p),\ (y_{m,3},y_{m,5},y_{m,4}),\
(y_{m,5},y_{m,6},i_m),\ (y_{m,1},y_{m,4},y_{m,7}),\ (y_{m,7},y_{m,6},\kI m),
\]
in this order, and $\cn{par}_{m,l}$ allows the tuples $(t_0,t_1,t_2)\in\{0,1\}^3$ with
$t_0+t_1+t_2\equiv1\pmod2$ if $(m,l)=(3,6)$ and with $t_0+t_1+t_2\equiv0\pmod2$ otherwise.
Finally, $\ltwo$ is the Hilbert space of square-summable complex sequences indexed by $\N$.
\end{definition}

\begin{theorem}\label{thm:tracial}
\leavevmode
\begin{enumerate}[label=(\roman*)]
\item For every signature $\sigma$, every structure $A$ over $\sigma$ and $o\in\{0,1\}$,
$\Gad{\mqc}oA$ holds if and only if $\Gad{\mcs}oA$ holds, and $\Gad{\mcs}oA$ implies $\Gad{\mft}oA$.
\item There is an operator solution of $\Ith$ in $\MatA6{\Bop{\ltwo}}$.
\item For every C*-algebra $\Alg$ with $\mqc(\Alg)$, no family in $\Alg$ is an operator solution of
$\Ith$.
\item For every bijection $e\colon\BConst{\Ith}\to\nset{N_{\Ith}}$ and $o\in\{0,1\}$,
$\Gad{\mft}o{\BI{\Ith}e}$ holds and neither $\Gad{\mcs}o{\BI{\Ith}e}$ nor
$\Gad{\mqc}o{\BI{\Ith}e}$ holds.
\end{enumerate}
\end{theorem}

\begin{proposition}\label{prop:ithree}
\begin{enumerate}[label=(\roman*)]
\item For every set $\Omega$ and every bijection $\epsilon\colon\Omega\sqcup\Omega\to\Omega$, the
system $\Ith$ has an operator solution in $\MatA6{\Bop{\ell^2(\Omega)}}$; in particular, with the
bijection $\N\sqcup\N\to\N$ that maps the first copy to the even and the second to the odd numbers,
an operator solution in $\MatA6{\Bop{\ltwo}}$.
\item Let $\Alg$ be a ring with involution that is a complex algebra, and $\tau\colon\Alg\to\C$ a
complex linear map with $\tau(1)=1$ and $\tau(ab)=\tau(ba)$ for all $a,b\in\Alg$. Then $\Ith$ has
no operator solution in $\Alg$.
\item $\Sol{\mcs}{\Ith}$ holds, and $\Sol{\mft}{\Ith}$ does not hold.
\end{enumerate}
\end{proposition}

The proof is given after two auxiliary statements.

\begin{proposition}\label{prop:ithree-c}
Let $\Alg$ be a ring with involution and $q$ an operator solution of $\Ith$ in $\Alg$, with
reflections $U_w$. Then $U_w^2=1$ for every variable $w$, $q_{p,1}+q_{q,1}+q_{r,1}=1$, and for
$m=1,2,3$
\[
U_{i_m}U_pU_{i_m}=\varepsilon_mU_{\kI m},\qquad \varepsilon_1=\varepsilon_2=1,\ \varepsilon_3=-1 .
\]
\end{proposition}

\begin{proof}
The rows give $q_{w,0}+q_{w,1}=1$, so $U_w^2=1$ by \cref{prop:ithree-b}(i). For every parity
constraint $\cn{par}_{m,l}$ with scope $(w_0,w_1,w_2)$, \cref{prop:ithree-b}(ii) applied to
$e_{k,b}=q_{w_k,b}$ gives $U_{w_0}U_{w_1}U_{w_2}=1$, except $U_{w_0}U_{w_1}U_{w_2}=-1$ for $(m,l)=(3,6)$.
If $xyz=\varepsilon$ with $z^2=1$, then $xy=\varepsilon z$. Writing $U_l$ for $U_{y_{m,l}}$, the six
constraints of block $m$ therefore give
\[
U_1U_2=U_{i_m},\quad U_2U_3=U_p,\quad U_3U_5=U_4,\quad U_5U_6=U_{i_m},\quad U_1U_4=U_7,\quad
U_7U_6=\varepsilon_mU_{\kI m},
\]
and hence, using $U_2^2=1$,
\[
U_{i_m}U_pU_{i_m}=(U_1U_2)(U_2U_3)(U_5U_6)=U_1(U_3U_5)U_6=U_1U_4U_6=U_7U_6=\varepsilon_mU_{\kI m}.
\]
For the constraint $\cn{one}$, write $x_{abd}=q_{p,a}q_{q,b}q_{r,d}$; these vanish unless exactly one
of $a,b,d$ is $1$. Multiplying $q_{p,1}$ on the right by $(q_{q,0}+q_{q,1})(q_{r,0}+q_{r,1})=1$ gives
$q_{p,1}=x_{100}$, and in the same way $q_{q,1}=x_{010}$ and $q_{r,1}=x_{001}$. Hence
$q_{p,1}+q_{q,1}+q_{r,1}=\sum_{a,b,d}x_{abd}=(q_{p,0}+q_{p,1})(q_{q,0}+q_{q,1})(q_{r,0}+q_{r,1})=1$.
\end{proof}

For a ring $B$ with involution and $t_0,t_1\in B$ let $P$, $Q$ and $R$ be the diagonal matrices
$\mathrm{diag}(1,0,0)$, $\mathrm{diag}(0,1,0)$ and $\mathrm{diag}(0,0,1)$ in $\MatA3B$, let $S_{12}$ and $S_{13}$ be the
permutation matrices of the transpositions of the first two and of the first and the third
coordinates, and let
\[
C=\begin{pmatrix}0&t_0^*&t_1^*\\t_0&0&0\\t_1&0&0\end{pmatrix},\qquad J=1-2P .
\]
Put $(i_1,i_2,i_3)=(S_{12},S_{13},C)$ and $(K_1,K_2,K_3)=(1-2Q,1-2R,-J)$. For the variables $w$ of
$\Ith$ define $Y_w\in\MatA2{\MatA3B}$ by $Y_p=D(J,J)$, $Y_q=D(K_1,K_1)$, $Y_r=D(K_2,K_2)$,
$Y_{i_m}=D(i_m,i_m)$, and let $(Y_{y_{m,1}},\dots,Y_{y_{m,7}})$ be the signed conjugation block of
$(i_m,J,K_m)$. The reflection at the variable $\kI m$ is $\varepsilon_mD(K_m,K_m)$, where
$(\varepsilon_1,\varepsilon_2,\varepsilon_3)=(1,1,-1)$. For a set $\Omega$, a bijection
$\epsilon\colon\Omega\sqcup\Omega\to\Omega$ and $a\in\{0,1\}$ let $T_a$ be the operator on
$\ell^2(\Omega)$ with $(T_a\xi)(n)=\xi(\epsilon(a,n))$, where $(a,n)$ denotes $n$ in the copy $a$ of
$\Omega$.

\begin{proposition}\label{prop:ithree-d}
\begin{enumerate}[label=(\roman*)]
\item Let $(i,j,k)$ be conjugation data in a ring with involution $R$, with signed conjugation block
$(Y_1,\dots,Y_7)$ and $\hat x=D(x,x)$. Then every $Y_l$ is a self-adjoint involution, the triples
$(Y_1,Y_2,\hat\imath)$, $(Y_2,Y_3,\hat\jmath)$, $(Y_3,Y_5,Y_4)$, $(Y_5,Y_6,\hat\imath)$ and
$(Y_1,Y_4,Y_7)$ are commuting triples with product $1$, and $Y_7$ and $Y_6$ commute with
$Y_7Y_6=\hat k$.
\item Let $S$ be a ring with involution that is a complex algebra with $(zx)^*=\bar zx^*$, and let
$(Y_w)$ be self-adjoint involutions of $S$ indexed by the variables of $\Ith$ such that $Y_p$, $Y_q$
and $Y_r$ commute pairwise, $\eta_a(Y_p)\eta_b(Y_q)\eta_d(Y_r)=0$ for every $(a,b,d)$ not allowed by
$\cn{one}$, and for every parity constraint $\cn{par}_{m,l}$ with scope $(w_0,w_1,w_2)$ the triple
$(Y_{w_0},Y_{w_1},Y_{w_2})$ is a commuting triple with product $-1$ if $(m,l)=(3,6)$ and $1$
otherwise. Then $(\eta_b(Y_w))_{w,b}$ is an operator solution of $\Ith$ in $S$.
\item Let $B$ be a ring with involution and $t_0,t_1\in B$ with $t_at_b^*=\ind{a=b}$ for
$a,b\in\{0,1\}$ and $t_0^*t_0+t_1^*t_1=1$. Then $S_{12}$, $S_{13}$ and $C$ are self-adjoint
involutions, $S_{12}PS_{12}=Q$, $S_{13}PS_{13}=R$, $CPC=Q+R$, and $(i_m,J,K_m)$ is conjugation data
for $m=1,2,3$.
\item Let $S$ be a ring that is a complex algebra and $P,Q,R\in S$ with $P^2=P$, $PQ=PR=QR=0$ and
$P+Q+R=1$. Then $\eta_a(1-2P)\eta_b(1-2Q)\eta_d(1-2R)=0$ for every $(a,b,d)$ not allowed by
$\cn{one}$.
\item Under the hypotheses of (iii), and if $B$ is moreover a complex algebra with
$(zx)^*=\bar zx^*$, the family $(\eta_b(Y_w))_{w,b}$ is an operator solution of $\Ith$ in
$\MatA2{\MatA3B}$.
\item For every set $\Omega$ and every bijection $\epsilon\colon\Omega\sqcup\Omega\to\Omega$, the operators
$T_0,T_1$ are bounded, $T_aT_b^*=\ind{a=b}$ and $T_0^*T_0+T_1^*T_1=1$.
\end{enumerate}
\end{proposition}

\begin{proof}
(i) From $iji=k$ and $i^2=1$ we get $ij=ki$ and $ji=ik$, hence $jki=jij=ikj=ijk$, so $i$
commutes with $jk$; moreover $(jk)^*=kj=jk$ and $(jk)^2=j^2k^2=1$, and $(ijk)^*=jki=ijk$ and
$(ijk)^2=i^2(jk)^2=1$. Since $O(a,b)^*=O(b^*,a^*)$ and $D(a,b)^*=D(a^*,b^*)$, and
$O(a,b)^2=D(ab,ba)$, every $Y_l$ is a self-adjoint involution; for $Y_4$ use $(ji)^*=ij$ and
$ji\,ij=ij\,ji=1$. We use the identities $j\cdot ijk=ij$, $ijk\cdot j=ji$, $ijk\cdot jk=i$,
$jk\cdot ijk=i$, $j\cdot jk=k$ and $jkj=k$, each a consequence of the relations just listed. Then
\[
\begin{aligned}
&Y_1Y_2=Y_2Y_1=D(i,i), && Y_2Y_3=Y_3Y_2=D(j,j), && Y_3Y_5=Y_5Y_3=O(ji,ij)=Y_4,\\
&Y_5Y_6=Y_6Y_5=D(i,i), && Y_1Y_4=Y_4Y_1=D(j,k)=Y_7, && Y_7Y_6=Y_6Y_7=D(k,k),
\end{aligned}
\]
where for instance $Y_3Y_5=O(j\cdot i,\ j\cdot ijk)$ and $Y_5Y_3=O(ijk\cdot j,\ ij)$, and
$Y_1Y_4=D(i\cdot ij,\ i\cdot ji)$ and $Y_4Y_1=D(ji\cdot i,\ ij\cdot i)$. By
\cref{prop:ithree-b}(iv) the five triples are commuting triples with product $1$.

(ii) The elements $\eta_b(Y_w)$ are projections with $\eta_0(Y_w)+\eta_1(Y_w)=1$. Within a scope the
reflections commute, by hypothesis for $\cn{one}$ and because the triple is commuting for
$\cn{par}_{m,l}$; hence the $\eta_b$ of them commute. A disallowed tuple has vanishing ordered
product, by hypothesis for $\cn{one}$ and by \cref{prop:ithree-b}(iii) for $\cn{par}_{m,l}$.

(iii) The matrices $S_{12}$, $S_{13}$ and $C$ are self-adjoint, $S_{12}^2=S_{13}^2=1$, and the entries
of $C^2$ are $t_0^*t_0+t_1^*t_1=1$ at $(0,0)$, $t_at_b^*=\ind{a=b}$ at $(a+1,b+1)$ and $0$
elsewhere. Conjugating the diagonal projection $P$ by a permutation matrix permutes its entry,
and $CPC$ has the entries $t_at_b^*$ at $(a+1,b+1)$, which gives $Q+R$. For an involution $x$ and
any $y$, $x(1-2y)x=1-2xyx$. Hence $i_1Ji_1=1-2Q=K_1$, $i_2Ji_2=1-2R=K_2$ and
$i_3Ji_3=1-2(Q+R)=1-2(1-P)=-J=K_3$. The elements $J$, $K_1$, $K_2$, $K_3$ are self-adjoint
involutions because $P$, $Q$, $R$ are self-adjoint idempotents, $J$ commutes with $K_1$ and $K_2$
because $PQ=QP=0$ and $PR=RP=0$, and $J$ commutes with $-J$.

(iv) Here $\eta_1(1-2X)=X$ and $\eta_0(1-2X)=1-X$, and $(1-Q)(1-R)=1-Q-R+QR=P$. The disallowed
tuples give the products $(1-P)P=0$, $(1-P)QR=0$, $P(1-Q)R=PR-PQR=0$, $PQ(1-R)=0$ and $PQR=0$.

(v) We verify the hypotheses of (ii) in $S=\MatA2{\MatA3B}$. The $Y_w$ are self-adjoint involutions
by (iii) and (i). Since $\eta_b(D(x,x))=D(\eta_b(x),\eta_b(x))$ and diagonal matrices multiply
entrywise, the condition for $\cn{one}$ follows from (iv) for the projections $P,Q,R$ of $\MatA3B$,
which satisfy its hypotheses; and $Y_p,Y_q,Y_r$ commute because $J$, $K_1$, $K_2$ commute pairwise.
For block $m$, the parity scopes are $(Y_1,Y_2,Y_{i_m})$, $(Y_2,Y_3,Y_p)$, $(Y_3,Y_5,Y_4)$,
$(Y_5,Y_6,Y_{i_m})$, $(Y_1,Y_4,Y_7)$ and $(Y_7,Y_6,Y_{\kI m})$ with $Y_l=Y_{y_{m,l}}$, and
$Y_{i_m}=D(i_m,i_m)$, $Y_p=D(J,J)$. By (i), the first five are commuting triples with product
$1$, and $Y_7Y_6=D(K_m,K_m)=\varepsilon_mY_{\kI m}$, since the reflection at $\kI m$ is
$\varepsilon_mD(K_m,K_m)$. So the last triple has product $1$ for $m=1,2$ and $-1$ for $m=3$, by
\cref{prop:ithree-b}(iv).

(vi) The map $n\mapsto\epsilon(a,n)$ is injective, so $\sum_n\abs{\xi(\epsilon(a,n))}^2\le\nrm\xi^2$
and $T_a$ is a contraction. Pairing with the unit vectors shows $(T_a^*\xi)(\epsilon(a,n))=\xi(n)$ and
$(T_a^*\xi)(m)=0$ if $m$ is not of the form $\epsilon(a,n)$. Hence
$(T_aT_b^*\xi)(n)=(T_b^*\xi)(\epsilon(a,n))$, which is $\xi(n)$ for $a=b$ and $0$ for $a\ne b$, since the
images of the two copies are disjoint. Every $m\in\Omega$ is $\epsilon(a,n)$ for exactly one pair
$(a,n)$, and then $(T_0^*T_0\xi+T_1^*T_1\xi)(m)=(T_a\xi)(n)=\xi(m)$.
\end{proof}

\begin{proof}[Proof of \cref{prop:ithree}]
(i) By \cref{prop:ithree-d}(vi) the operators $t_a=T_a$ in $B=\Bop{\ell^2(\Omega)}$ satisfy the hypotheses
of \cref{prop:ithree-d}(iii), so \cref{prop:ithree-d}(v) gives an operator solution of $\Ith$ in
$\MatA2{\MatA3B}$. The identification of $\nset2\times\nset3$ with $\nset6$ by $(a,b)\mapsto3a+b$
turns a $2\times2$ matrix of $3\times3$ matrices into a $6\times6$ matrix; this is a unital ring
isomorphism $\MatA2{\MatA3B}\to\MatA6B$ compatible with the involutions, and the image of an operator
solution under such a map is an operator solution, since projections, row sums, commutation and
vanishing products are preserved. The second assertion is the case $\Omega=\N$.

(ii) Let $q$ be an operator solution with reflections $U_w$, and put $x_w=\tau(q_{w,1})$. Then
$\tau(U_w)=1-2x_w$, since $q_{w,0}=1-q_{w,1}$. If $x^2=1$ and $xyx=z$, then
$\tau(z)=\tau(yxx)=\tau(y)$. By \cref{prop:ithree-c}, $\tau(U_p)=\tau(U_q)$, $\tau(U_p)=\tau(U_r)$
and $\tau(U_p)=-\tau(U_p)$, so $x_p=x_q=x_r=\frac12$; and $x_p+x_q+x_r=\tau(1)=1$ by
\cref{prop:ithree-c}. This gives $\frac32=1$, which is absurd.

(iii) Let $\Omega\in\mathcal U$ be a copy of $\N$ and $\epsilon\colon\Omega\sqcup\Omega\to\Omega$ the
bijection transported from the one of (i). By (i), $\Ith$ has an operator solution in the C*-algebra
$\MatA6{\Bop{\ell^2(\Omega)}}\in\mathcal U$, which is nonzero because $\Bop{\ell^2(\Omega)}$ is
nonzero for nonempty $\Omega$, the identity being nonzero on a unit vector. So $\Sol{\mcs}{\Ith}$. An algebra with
$\mft$ has a tracial state, so $\Sol{\mft}{\Ith}$ fails by (ii).
\end{proof}

\begin{proof}[Proof of \cref{thm:tracial}]
The first clause is \cref{prop:testpower-b}(iii). The second is \cref{prop:ithree}(i). For the third,
a C*-algebra $\Alg$ with $\mqc(\Alg)$ has a tracial state $\tau$, which satisfies the hypotheses of
\cref{prop:ithree}(ii). For the fourth, let $e\colon\BConst{\Ith}\to\nset{N_{\Ith}}$ be a bijection and
$o\in\{0,1\}$. Since $\Sol{\mft}{\Ith}$ fails by \cref{prop:ithree}(iii),
clauses (ii) and (iii) of $\Char{\mft}{\Ith}e$ in \cref{thm:bi} give $\Gad{\mft}o{\BI{\Ith}e}$. Since
$\Sol{\mcs}{\Ith}$ holds, \cref{prop:solvable} shows that $\Gad{\mcs}o{\BI{\Ith}e}$ fails, and then
$\Gad{\mqc}o{\BI{\Ith}e}$ fails by \cref{prop:testpower-b}(iii).
\end{proof}

In the solution above the reflections at $y_{m,2}$ and $y_{m,3}$ are $O(1,1)$ and $O(J,J)$ for
every $m$, and the scopes of the constraints $\cn{par}_{m,2}$ all contain $p$. Identifying them
gives a smaller system with the same properties.

\begin{definition}\label{def:ithreep}
Let $\pi$ be the map from the variables of $\Ith$ to the set of the variables $p,q,r$, $i_m$ for
$m\in\{1,2,3\}$, $y_2$, $y_3$ and $y_{m,l}$ for $m\in\{1,2,3\}$ and $l\in\{1,4,5,6,7\}$ that sends
$y_{m,2}$ to $y_2$, $y_{m,3}$ to $y_3$ and every other variable to the variable of the same name.
The constraint system $\Ith'$ has these variables, each with the set of values $\{0,1\}$, and the
constraints $\cn{one}$, $\cn{par}_{1,2}$ and $\cn{par}_{m,l}$ for $m\in\{1,2,3\}$ and
$l\in\{1,3,4,5,6\}$, each of arity $3$; a constraint with the scope $(w_0,w_1,w_2)$ in $\Ith$ has
the scope $(\pi(w_0),\pi(w_1),\pi(w_2))$ and the same allowed tuples in $\Ith'$.
\end{definition}

\begin{proposition}\label{prop:ithreep}
\leavevmode
\begin{enumerate}[label=(\roman*)]
\item The system $\Ith'$ has $23$ variables and $17$ constraints.
\item For every set $\Omega$ and every bijection $\epsilon\colon\Omega\sqcup\Omega\to\Omega$, the
system $\Ith'$ has an operator solution in $\Bop{\ell^2(\Omega)}$; in particular it has one in
$\Bop{\ltwo}$.
\item For every C*-algebra $\Alg$ with $\mqc(\Alg)$, no family in $\Alg$ is an operator solution of
$\Ith'$.
\item For every bijection $e\colon\BConst{\Ith'}\to\nset{N_{\Ith'}}$ and $o\in\{0,1\}$,
$\Gad{\mft}o{\BI{\Ith'}e}$ holds and neither $\Gad{\mcs}o{\BI{\Ith'}e}$ nor
$\Gad{\mqc}o{\BI{\Ith'}e}$ holds.
\end{enumerate}
\end{proposition}

\begin{proof}
(i) The variables are $p,q,r$, three variables $i_m$, $y_2$, $y_3$ and fifteen variables $y_{m,l}$,
and the constraints are $\cn{one}$, $\cn{par}_{1,2}$ and fifteen constraints $\cn{par}_{m,l}$.

(iii) Let $q'$ be an operator solution of $\Ith'$ in $\Alg$ and put $q_{w,b}=q'_{\pi(w),b}$ for the
variables $w$ of $\Ith$. Every constraint of $\Ith$ other than $\cn{par}_{2,2}$ and $\cn{par}_{3,2}$
is sent by $\pi$ to a constraint of $\Ith'$ with the same allowed tuples, and $\cn{par}_{m,2}$ has
the scope $(y_2,y_3,p)$ after $\pi$ for every $m$, as $\cn{par}_{1,2}$ has. So $q$ is an operator
solution of $\Ith$ in $\Alg$, against \cref{thm:tracial}(iii).

(ii) Put $s_a=T_a^*$ for the operators $T_a$ of \cref{prop:ithree-d}(vi) in $B=\Bop{\ell^2(\Omega)}$,
so that $s_a^*s_b=\ind{a=b}$ and $s_0s_0^*+s_1s_1^*=1$. For elements $v_1,\dots,v_n$ of a ring $B$
with involution with $v_k^*v_l=\ind{k=l}$ and $\sum_kv_kv_k^*=1$, the map
$M\mapsto\sum_{k,l}v_kM_{kl}v_l^*$ is a unital ring homomorphism $\MatA nB\to B$ commuting with the
involutions. The elements $(s_0,s_1)$ and $(s_0,s_1s_0,s_1s_1)$ satisfy these conditions for $n=2$
and $n=3$; applying the second map to the entries and then the first gives a unital ring
homomorphism $\MatA2{\MatA3B}\to B$ commuting with the involutions. It carries the operator solution
$(\eta_b(Y_w))$ of \cref{prop:ithree-d}(v) to an operator solution $q$ of $\Ith$ in $B$, in which
$q_{y_{m,2},b}$ and $q_{y_{m,3},b}$ do not depend on $m$. Hence $q'_{x,b}=q_{\hat x,b}$, where
$\hat y_2=y_{1,2}$, $\hat y_3=y_{1,3}$ and $\hat x$ is the variable of the same name otherwise, is
an operator solution of $\Ith'$: each constraint of $\Ith'$ carries the scope and the allowed tuples
of a constraint of $\Ith$. The second assertion is the case $\Omega=\N$ with the bijection of
\cref{prop:ithree}(i).

(iv) An algebra with $\mft$ has a tracial state, so $\Sol{\mft}{\Ith'}$ fails by (iii), and
\cref{thm:bi} gives $\Gad{\mft}o{\BI{\Ith'}e}$. By (ii) for a copy $\Omega\in\mathcal U$ of $\N$, as
in the proof of \cref{prop:ithree}(iii), $\Sol{\mcs}{\Ith'}$ holds, so $\Gad{\mcs}o{\BI{\Ith'}e}$
fails by \cref{prop:solvable}, and $\Gad{\mqc}o{\BI{\Ith'}e}$ fails by \cref{thm:tracial}(i).
\end{proof}

\section{Strict separations}\label{sec:separations}

This section proves \cref{thm:separation}. Its first part is witnessed by an explicit ternary
Boolean system $K$ (\cref{def:systemk,prop:systemk}). Signed permutation matrices satisfy the four
base parity relations and ten of the eleven base conjugation relations of $K$ exactly. The
remaining conjugation has normalised squared Hilbert--Schmidt defect tending to $0$. The
seven-variable blocks are introduced after passage to the ultraproduct. In a finite-dimensional
algebra the relations force a contradiction through the spectrum of a unitary conjugate to its
square. The second part of \cref{thm:separation} is witnessed by the Boolean system of a synchronous game
(\cref{prop:games}). In both cases \cref{prop:unsolvable,prop:solvable} transfer the statements on
solvability to the structures $\BI Ie$ for every enumeration $e$ and both frameworks.

\begin{theorem}\label{thm:separation}
\leavevmode
\begin{enumerate}[label=(\roman*)]
\item There is a constraint system $I$ such that $\Sol{\mqa}I$ holds, $\Sol{\mq}I$ does not hold,
and for every bijection $e\colon\BConst I\to\nset{N_I}$ and $o\in\{0,1\}$, $\Gad{\mq}o{\BI Ie}$
holds and $\Gad{\mqa}o{\BI Ie}$ does not hold.
\item There is a constraint system $I$ such that $\Sol{\mft}I$ holds, $\Sol{\mqa}I$ does not hold,
and for every bijection $e\colon\BConst I\to\nset{N_I}$ and $o\in\{0,1\}$, $\Gad{\mqa}o{\BI Ie}$
holds and none of $\Gad{\mft}o{\BI Ie}$, $\Gad{\mqc}o{\BI Ie}$ and $\Gad{\mcs}o{\BI Ie}$ holds.
\end{enumerate}
\end{theorem}

\subsection{The first witness}

We use the maps $\eta_b$, reflections, commuting triples, conjugation data and signed conjugation
blocks of \cref{sec:tracial} and \cref{def:signed-block}.

\begin{definition}\label{def:systemk}
Let $\mathsf{Base}_K$ be the set of the nineteen symbols
\[
\cn a,\ \cn b,\ \cn e,\ \cn a',\ \cn b',\ \cn t,\ \cn y_1,\ \cn y_2,\ \cn w,\ \cn s,\ \cn p',\
\cn o,\ \cn c,\ \cn d,\ \cn z,\ \cn h_1,\ \cn h_2,\ \cn p,\ \cn q .
\]
Let the four \emph{triples} $\lambda_1,\dots,\lambda_4$ and the eleven \emph{conjugations}
$(I_\kappa,J_\kappa,K_\kappa)$, $\kappa=1,\dots,11$, be the following triples of elements of
$\mathsf{Base}_K$:
\[
\lambda_1=(\cn a,\cn b,\cn e),\quad\lambda_2=(\cn o,\cn s,\cn d),\quad
\lambda_3=(\cn y_2,\cn c,\cn d),\quad\lambda_4=(\cn c,\cn y_1,\cn z),
\]
\[
\begin{array}{c|ccccccccccc}
\kappa&1&2&3&4&5&6&7&8&9&10&11\\\hline
I_\kappa&\cn y_2&\cn y_1&\cn y_2&\cn y_1&\cn t&\cn s&\cn o&\cn h_2&\cn h_1&\cn h_2&\cn h_1\\
J_\kappa&\cn a&\cn a'&\cn b&\cn b'&\cn a&\cn y_1&\cn p'&\cn y_1&\cn p&\cn y_2&\cn q\\
K_\kappa&\cn a'&\cn a&\cn b'&\cn e&\cn a&\cn p'&\cn w&\cn p&\cn y_1&\cn q&\cn w
\end{array}
\]
The constraint system $K$ has as variables the elements of $\mathsf{Base}_K$ and the auxiliary
variables $\cn y_{\kappa,l}$ for $\kappa\in\{1,\dots,11\}$ and $l\in\{1,\dots,7\}$, each with the
set of values $\{0,1\}$. Its constraints are $\cn{lin}_l$ for $l\in\{1,\dots,4\}$ and
$\cn{conj}_{\kappa,r}$ for $\kappa\in\{1,\dots,11\}$ and $r\in\{1,\dots,6\}$, all of arity $3$.
The scope of $\cn{lin}_l$ is $\lambda_l$. Writing $y_l=\cn y_{\kappa,l}$, the scopes of
$\cn{conj}_{\kappa,1},\dots,\cn{conj}_{\kappa,6}$ are, in this order,
\[
(y_1,y_2,I_\kappa),\ (y_2,y_3,J_\kappa),\ (y_3,y_5,y_4),\ (y_5,y_6,I_\kappa),\
(y_1,y_4,y_7),\ (y_7,y_6,K_\kappa).
\]
A constraint allows the tuples $(t_0,t_1,t_2)\in\{0,1\}^3$ with
$t_0+t_1+t_2\equiv1\pmod2$ if it is $\cn{conj}_{5,6}$, and with $t_0+t_1+t_2\equiv0\pmod2$
otherwise.
\end{definition}

\begin{proposition}\label{prop:systemk}
The system $K$ satisfies $\Sol{\mqa}K$ and $\neg\Sol{\mq}K$. Consequently, for every bijection
$e\colon\BConst K\to\nset{N_K}$ and every $o\in\{0,1\}$, $\Gad{\mq}o{\BI Ke}$ holds and
$\Gad{\mqa}o{\BI Ke}$ fails.
\end{proposition}

\begin{proof}
Say that a family $(X_v)_{v\in\mathsf{Base}_K}$ in a ring with involution satisfies the
\emph{relations of $K$} if every $X_v$ is a self-adjoint involution, $(X_{\lambda_{l,0}},
X_{\lambda_{l,1}},X_{\lambda_{l,2}})$ is a commuting triple with product $1$ for $l=1,\dots,4$, and
$X_{I_\kappa}X_{J_\kappa}X_{I_\kappa}=\varepsilon_\kappa X_{K_\kappa}$ for $\kappa=1,\dots,11$,
where $\varepsilon_5=-1$ and $\varepsilon_\kappa=1$ for $\kappa\ne5$.

\emph{Step 1: a solution gives the relations.} Let $q$ be an operator solution of $K$ in a ring
with involution and put $u_x=q_{x,0}-q_{x,1}$ for every variable $x$. Each $u_x$ is self-adjoint,
$u_x^2=1$ by \cref{prop:ithree-b}(i), the $u_x$ of one scope commute because the projections of one scope do, and by \cref{prop:ithree-b}(ii) the product over
a scope of parity $c$ is $(-1)^c$. The computation in the proof of \cref{prop:ithree-c}, with
$I_\kappa,J_\kappa,K_\kappa$ and $\cn y_{\kappa,l}$ in place of $i_m,p,\kI m$ and $y_{m,l}$, gives
$u_{I_\kappa}u_{J_\kappa}u_{I_\kappa}=\varepsilon_\kappa u_{K_\kappa}$. Hence
$(u_v)_{v\in\mathsf{Base}_K}$ satisfies the relations of $K$.

\emph{Step 2: no family satisfies the relations in a nonzero finite-dimensional C*-algebra.} Let
$\Alg$ be such an algebra and $X$ such a family; we write $v$ for $X_v$. Since $I_\kappa^2=1$, the
conjugations $\kappa\ne5$ give $I_\kappa J_\kappa=K_\kappa I_\kappa$. Conjugations $1,2$ give
$\cn y_1\cn y_2\cn a=\cn y_1\cn a'\cn y_2=\cn a\cn y_1\cn y_2$, and conjugations $3,4$ with
$\cn a\cn b=\cn e$ (from $\lambda_1$) give
$\cn y_1\cn y_2\cn b=\cn y_1\cn b'\cn y_2=\cn e\cn y_1\cn y_2=\cn a\cn b\,\cn y_1\cn y_2$. Put
$g=\cn y_1\cn y_2$; then $g^*g=gg^*=1$, $g\cn a=\cn ag$ and $g\cn b=\cn a\cn bg$. From $\lambda_2$
and $\lambda_3$, $\cn o\cn s=\cn s\cn o=\cn d=\cn y_2\cn c=\cn c\cn y_2$, and from $\lambda_4$,
$\cn c\cn y_1=\cn y_1\cn c$. Conjugations $6,7$ therefore give
\[
\cn w=\cn o(\cn s\cn y_1\cn s)\cn o=(\cn o\cn s)\cn y_1(\cn s\cn o)
=\cn y_2\cn c\,\cn y_1\,\cn c\cn y_2=\cn y_2\cn y_1\cn y_2 .
\]
The element $x=\cn h_1\cn h_2$ is invertible with inverse $\cn h_2\cn h_1$, and conjugations
$8,9$ and $10,11$ give $x\cn y_1x^{-1}=\cn h_1(\cn h_2\cn y_1\cn h_2)\cn h_1=\cn y_1$ and
$x\cn y_2x^{-1}=\cn w$. Hence
\[
xgx^{-1}=\cn y_1\,\cn y_2\cn y_1\cn y_2=g^2 .
\]
We show that $g^{2^k-1}=1$ for some $k>0$. The spectrum $\Lambda$ of $g$ is finite, since it is
contained in the set of roots of the minimal polynomial of $g$, which is nonzero because $\Alg$ is
finite-dimensional, and nonempty, since $\C$ is algebraically closed and $\Alg$ is
finite-dimensional and nonzero. By the spectral mapping theorem for polynomials and the invariance
of the spectrum under conjugation by a unit, $\{\lambda^2:\lambda\in\Lambda\}$ is the spectrum of
$g^2=xgx^{-1}$, which is $\Lambda$. So squaring is a surjective, hence bijective, map
$\phi\colon\Lambda\to\Lambda$, with $\phi^n(\lambda)=\lambda^{2^n}$. Let $k>0$ be the order of
$\phi$. Then $\lambda^{2^k}=\lambda$ for every $\lambda\in\Lambda$, and $\lambda\ne0$ because $g$ is
invertible, so $\lambda^{2^k-1}=1$. Hence the spectrum of $h=g^{2^k-1}-1$ is contained in $\{0\}$ by
the spectral mapping theorem; as $g$ commutes with $g^*$, $h$ is normal, and the continuous
functional calculus gives $h=0$.

By induction on $n$, $g^n\cn b=\cn a^n\cn bg^n$: the step uses $g\cn a^n=\cn a^ng$ and
$g\cn b=\cn a\cn bg$. Since $2^k-1=2j+1$ is odd and $\cn a^2=1$, $\cn a^{2^k-1}=\cn a$, and with
$g^{2^k-1}=1$ we get $\cn b=\cn a\cn b$, so $1=\cn b^2=\cn a\cn b^2=\cn a$. Conjugation $5$ now reads
$\cn t^2=-1$, so $1=-1$, $2\cdot1=0$ and, $\Alg$ being a complex algebra, $1=0$, which contradicts
$\Alg\ne0$. By Step 1, $\neg\Sol{\mq}K$.

\emph{Step 3: permutation matrices.} Fix $m\in\N$, put $\Omega=\Z/(2m+1)\times\F_2^2$ and write
points of $\Omega$ as $(r,v)$. For $r\in\Z/(2m+1)$ let $\bar r$ be its representative in
$\{-m,\dots,m\}$, and let $S(v_1,v_2)=(v_1+v_2,v_2)$ and $\tau_x(r,v)=(r,v+x)$ for $x\in\F_2^2$.
Define the permutations of $\Omega$
\[
Y(r,v)=(-r,Sv),\qquad Z(r,v)=(-r-1,v),\qquad \Delta(r,v)=\bigl(2r,\ S^{\bar r\bmod2}v\bigr),
\]
where $S^0v=v$ and $S^1v=Sv$; $\Delta$ is bijective with inverse
$(r,v)\mapsto((m+1)r,S^{\overline{(m+1)r}\bmod 2}v)$, because $2(m+1)=1$ in $\Z/(2m+1)$. On
$\Omega\times\Omega$ write $\pi_L=\pi\times1$ and $\pi_R=1\times\pi$ for a permutation $\pi$ of
$\Omega$, and $W(u,u')=(u',u)$. Assign to the elements of $\mathsf{Base}_K$ the permutations
\[
\begin{array}{llll}
\cn a,\cn a'\colon(\tau_{(1,0)})_L, & \cn b,\cn b'\colon(\tau_{(0,1)})_L, &
\cn e\colon(\tau_{(1,1)})_L, & \cn y_1\colon Y_L,\\
\cn y_2\colon Z_L, & \cn w\colon(ZYZ)_L, & \cn s,\cn h_2\colon W, & \cn p',\cn p\colon Y_R,\\
\cn q,\cn c\colon Z_R, & \cn o\colon Z_LZ_RW, & \cn d\colon Z_LZ_R, & \cn z\colon Y_LZ_R,\\
\cn h_1\colon \Delta_L(\Delta^{-1})_RW, & \cn t\colon 1, & &
\end{array}
\]
and let $M_v$ be the permutation matrix of the permutation of $v$ on $\C^{\Omega\times\Omega}$,
except that $M_{\cn t}$ is the diagonal matrix with entry $1$ at $((r,(v_1,v_2)),u')$ if $v_1=0$ and
$-1$ otherwise. All these permutations are involutions, so every $M_v$ is a self-adjoint involution.
The following identities of permutations hold. The translations commute with each other and
$\tau_{(1,0)}\tau_{(0,1)}\tau_{(1,1)}=1$; $\cn o$ and $\cn s$ commute with product $Z_LZ_R$, as
$WZ_LZ_RW=Z_RZ_L$; and $Z_LZ_R=Z_RZ_L$, $Z_RY_L=Y_LZ_R$. So $\lambda_1,\dots,\lambda_4$ are commuting
triples with product $1$. Next, $Z$ commutes with every $\tau_x$, and
$Y\tau_xY=\tau_{Sx}$ with $S(1,0)=(1,0)$ and $S(0,1)=(1,1)$; this gives conjugations $1$ to $4$.
Conjugation by $W$ exchanges $\pi_L$ and $\pi_R$, which gives conjugations $6$, $8$ and $10$; and
$\cn o Y_R\cn o=Z_LZ_RY_LZ_LZ_R=(ZYZ)_L$ gives conjugation $7$. For conjugation $9$,
$\cn h_1Y_R\cn h_1=(\Delta Y\Delta^{-1})_L=Y_L$, because $\Delta Y=Y\Delta$: indeed $2(-r)=-2r$, $\overline{-r}=-\bar r$
has the parity of $\bar r$, and $S$ commutes with $S^{\bar r\bmod2}$. For conjugation $5$,
$M_{\cn t}$ is diagonal and $(\tau_{(1,0)})_L$ changes $v_1$, so
$M_{\cn t}M_{\cn a}M_{\cn t}=-M_{\cn a}$. In each conjugation the permutations of $J_\kappa$ and
$K_\kappa$ commute (they are translations, act on different factors, or are equal), so $M_{J_\kappa}$
and $M_{K_\kappa}$ commute. Thus all relations of $K$ hold for $(M_v)$ except possibly that of
conjugation $11$.

For conjugation $11$, $\cn h_1Z_R\cn h_1=(\Delta Z\Delta^{-1})_L$. If $r\ne m$, then $\overline{r+1}=\bar r+1$,
hence $\overline{-r-1}$ and $\bar r$ have different parities, and
$\Delta Z(r,v)=(-2r-2,S^{1+\bar r\bmod2}v)=ZYZ\Delta(r,v)$. So the permutations of
$M_{\cn h_1}M_{\cn q}M_{\cn h_1}$ and of $M_{\cn w}$ agree at $(u,u')$ unless the first coordinate
of $\Delta^{-1}u$ is $m$; these exceptional points are the $(\Delta(m,v),u')$, at most $4\card\Omega$ of them.
Two permutation matrices differ in exactly the columns where the permutations differ, and such a
column contributes $2$ to the sum of the squared moduli of the entries of the difference. With
$\card\Omega=4(2m+1)$ and $d_m=\card{\Omega\times\Omega}$, the normalised Hilbert--Schmidt
quantity of \cref{def:models}(v) satisfies
\[
\hs{d_m}{M_{\cn h_1}M_{\cn q}M_{\cn h_1}-M_{\cn w}}\le\frac{2\cdot4\card\Omega}{\card\Omega^2}
=\frac2{2m+1}\le\frac2{m+1},
\]
the matrices being read in $\Mat{d_m}$ through a fixed enumeration of $\Omega\times\Omega$.

\emph{Step 4: the ultraproduct.} Let $\iota$ be the lift of $\N$ to $\mathcal U$, $U$ the image on
$\iota$ of a free ultrafilter on $\N$, $d$ the map $m\mapsto d_m$, and let $\mathcal M$ be the
tracial ultraproduct of \cref{def:ultraproduct} for the C*-algebra of bounded families
$(x_m)$ with $x_m\in\Mat{d_m}$; by \cref{prop:ultraproduct-b}(iii), $\mqa(\mathcal M)$. For
$v\in\mathsf{Base}_K$ the family $(M_v)_m$ is bounded by $1$; let $G_v\in\mathcal M$ be its class.
Two bounded families have the same class if their difference is null along $(U,d)$, and the
quotient map is a $*$-homomorphism (\cref{prop:ultraproduct-b}(i)). Every identity of Step 3
that holds exactly at every level $m$ therefore holds for $(G_v)$, and so does conjugation $11$: the numbers
$\hs{d_m}{M_{\cn h_1}M_{\cn q}M_{\cn h_1}-M_{\cn w}}$ lie in $[0,2/(m+1)]$, and $2/(m+1)$ tends to
$0$ along the free ultrafilter, which contains all cofinite sets. Hence $(G_v)$ satisfies the
relations of $K$, and $G_{J_\kappa}$ commutes with $G_{K_\kappa}$ for every $\kappa$.

\emph{Step 5: from the relations to a solution.} Let $R$ be a complex algebra with involution and
$(X_v)$ a family in $R$ that satisfies the relations of $K$ and such that $X_{J_\kappa}$ commutes
with $X_{K_\kappa}$ for every $\kappa$. Put $k_\kappa=\varepsilon_\kappa X_{K_\kappa}$; then
$(X_{I_\kappa},X_{J_\kappa},k_\kappa)$ is conjugation data in the sense of \cref{def:signed-block}.
In $\MatA2R$ assign to $v\in\mathsf{Base}_K$ the matrix $D(X_v,X_v)$ and to
$\cn y_{\kappa,1},\dots,\cn y_{\kappa,7}$ the signed conjugation block of
$(X_{I_\kappa},X_{J_\kappa},k_\kappa)$. By \cref{prop:ithree-d}(i) these are self-adjoint
involutions, the first five scopes of $\cn{conj}_{\kappa,\cdot}$ carry commuting triples with
product $1$, and the last two block entries commute with product
$D(k_\kappa,k_\kappa)=\varepsilon_\kappa D(X_{K_\kappa},X_{K_\kappa})$; so by
\cref{prop:ithree-b}(iv) the sixth scope carries a commuting triple with product
$\varepsilon_\kappa$. Diagonal doubling preserves $\lambda_1,\dots,\lambda_4$. By the argument of
\cref{prop:ithree-d}(ii) with \cref{prop:ithree-b}(iii), $q_{x,b}=\eta_b(U_x)$ is an operator
solution of $K$ in $\MatA2R$, where $U_x$ is the matrix assigned to the variable $x$.

Now let $R=\mathcal M$ of Step 4. Since $\mqa(\mathcal M)$, there are a C*-algebra
$\mathcal C\in\mathcal U$ with $\mqa(\mathcal C)$ and unital $*$-homomorphisms
$\nu\colon\mathcal M\to\mathcal C$ and $\mu\colon\Mat2\to\mathcal C$ whose images commute
(\cref{prop:ultraproduct-c}(iv)). The map $\Phi\colon\MatA2{\mathcal M}\to\mathcal C$,
$\Phi(N)=\sum_{a,b}\mu(e_{ab})\nu(N_{ab})$ with the matrix units $e_{ab}$ of $\Mat2$, is a unital
ring homomorphism that commutes with the involutions: multiplicativity follows from
$e_{ab}e_{cd}=\ind{b=c}e_{ad}$ and the commutation of the two images, the unit from
$e_{00}+e_{11}=1$, and the adjoint from $e_{ab}^*=e_{ba}$. A unital ring homomorphism commuting with
the involutions maps operator solutions to operator solutions, so $(\Phi(q_{x,b}))$ is an operator
solution of $K$ in $\mathcal C$, and $\Sol{\mqa}K$.

\emph{Step 6: gadgets.} By \cref{thm:bi}, clauses (ii) and (iii) of $\Char{\mq}Ke$ and
$\neg\Sol{\mq}K$ give $\Gad{\mq}o{\BI Ke}$ for every $e$ and $o$; by \cref{thm:bi} for $\mqa$, the same clauses
of $\Char{\mqa}Ke$ and $\Sol{\mqa}K$ give that $\Gad{\mqa}o{\BI Ke}$ fails for every $e$ and $o$.
\end{proof}

\subsection{Synchronous games and the second witness}

The second witness is the Boolean system $I(D)$ of a synchronous game $D$ whose quantum value is
at most $1/2$ and which has a synchronous tracial strategy of value $1$. Games, strategies, their
values and the system $I(D)$ are those of \cref{def:gamesystem}.

\begin{proposition}\label{prop:games}
Let $D$ be a synchronous game with questions $\nset n$ and answers $\nset k$.
\begin{enumerate}[label=(\alph*)]
\item Let $\Alg$ be a C*-algebra and $(M_{x,a})$ a family of projections of $\Alg$ with
$\sum_aM_{x,a}=1$ for every $x$ and $M_{x,a}M_{y,b}=0$ whenever $\mu(x,y)>0$ and $V(x,y,a,b)=0$.
Then the family $q_{(x,a),1}=M_{x,a}$, $q_{(x,a),0}=1-M_{x,a}$ is an operator solution of $I(D)$
in $\Alg$.
\item If a synchronous strategy has value $1$, then $\Sol{\mq}{I(D)}$.
\item If a synchronous tracial strategy has value $1$, then $\Sol{\mft}{I(D)}$.
\item If $\Sol{\mqa}{I(D)}$, then $\omega_s(D)=1$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) Distinct projections of one row are orthogonal by \eqref{eq:meas-orth}, so
$M_{x,a}M_{y,b}=0$ for every forbidden quadruple, and taking adjoints also
$M_{y,b}M_{x,a}=0$; in particular the two entries of a forbidden quadruple commute, and so do any
two entries $M_{x,a},M_{x,b}$ of one row. Each $q_{(x,a),c}$ is a projection and
$q_{(x,a),0}+q_{(x,a),1}=1$. Since $1-M$ and $M$ commute with everything that $M$ commutes with,
the projections of every scope commute. For a constraint of the first kind the only disallowed
tuple is $(0,\dots,0)$, and for pairwise orthogonal $e_0,\dots,e_{k-1}$ induction on $k$ gives
\[
(1-e_0)(1-e_1)\cdots(1-e_{k-1})=1-\sum_ae_a,
\]
which is $0$ for $e_a=M_{x,a}$. For a constraint of the second kind the only disallowed tuple is
$(1,1)$, and $M_{x,a}M_{y,b}=0$.

(b) Let $(P_{x,a})$ in $\Mat d$ have value $1$ for $\tr$. First let $\tau$ be any tracial state on a
C*-algebra with $\operatorname{val}_\tau(P)=1$. Put $r(x,y,a,b)=\Re\tau(P_{x,a}P_{y,b})$; this is
nonnegative, since for projections $P,Q$ idempotence and cyclicity give
$\tau(PQ)=\tau(P\,PQ)=\tau(PQP)=\tau((QP)^*(QP))\ge0$. The row sums give
$\sum_{a,b}r(x,y,a,b)=\Re\tau(1)=1$, so $\sum_{x,y,a,b}\mu(x,y)r(x,y,a,b)=1$ and hence
\[
\sum_{x,y,a,b}\mu(x,y)\bigl(1-V(x,y,a,b)\bigr)r(x,y,a,b)=1-\operatorname{val}_\tau(P)=0 .
\]
All terms are nonnegative, so $r(x,y,a,b)=0$ whenever $\mu(x,y)>0$ and $V(x,y,a,b)=0$; since
$\tau(P_{x,a}P_{y,b})\ge0$, even $\tau(P_{x,a}P_{y,b})=0$. Then
$\tau((P_{y,b}P_{x,a})^*(P_{y,b}P_{x,a}))=\tau(P_{x,a}P_{y,b}P_{x,a})=\tau(P_{x,a}P_{y,b})=0$. If
$\tau$ is faithful, $P_{y,b}P_{x,a}=0$, and $P_{x,a}P_{y,b}=0$ by taking adjoints. The normalised
trace on $\Mat d$ is faithful, since $\tr(z^*z)=\frac1d\sum_{i,j}\abs{z_{ij}}^2$. So (a) gives an
operator solution of $I(D)$ in $\Mat d$. Reindexing the matrices by the lift of $\nset d$ to
$\mathcal U$ is a unital $*$-isomorphism onto a nonzero finite-dimensional C*-algebra in
$\mathcal U$, and it carries the solution along; hence $\Sol{\mq}{I(D)}$.

(c) Let $(\Alg,\tau,P)$ be a synchronous tracial strategy of value $1$, let $\C\lst W$ be the free complex
algebra with involution on the self-adjoint letters $W=\nset n\times\nset k$, and let
$\Psi\colon\C\lst W\to\Alg$ be the $*$-homomorphism with $\Psi(g_{x,a})=P_{x,a}$. Put
$\phi=\tau\circ\Psi$, so that $\phi(1)=\tau(1)=1$, and let $\rho$ be the kernel of $\Psi$; it contains $g^2-g$ for every letter
$g$. The functional $\phi$ satisfies $\phi(z^*)=\overline{\phi(z)}$ and is nonnegative on the cone
of \cref{def:cone} for the relations $\rho$ in trace mode: on $b^*b$ because $\tau$ is positive, on
the symmetrised relation terms because $\Psi$ kills them, and on the symmetrised commutators
because $\tau$ is tracial. By \cref{lem:states} in trace mode there are a C*-algebra
$\mathcal T\in\mathcal U$ with $\mft(\mathcal T)$, a unital $*$-homomorphism
$\pi\colon\C\lst W\to\mathcal T$ and a faithful tracial state $\tau'$ of $\mathcal T$ with
$\tau'(\pi(z))=\phi(z)$ for all $z$ and $\pi(z)=0$ whenever $\Psi(z)=0$. Put
$R_{x,a}=\pi(g_{x,a})$. Since $\Psi$ kills $g^2-g$ and $\sum_ag_{x,a}-1$, and $g_{x,a}$ is
self-adjoint, the $R_{x,a}$ are projections with row sums $1$. For $\mu(x,y)>0$ and $V(x,y,a,b)=0$,
the argument of (b) for $\tau$ gives $\tau(P_{x,a}P_{y,b})=0$, hence
$\tau'((R_{y,b}R_{x,a})^*(R_{y,b}R_{x,a}))=\tau'(\pi(g_{x,a}g_{y,b}g_{x,a}))=
\tau(P_{x,a}P_{y,b}P_{x,a})=\tau(P_{x,a}P_{y,b})=0$, and faithfulness of $\tau'$ gives
$R_{y,b}R_{x,a}=0$ and $R_{x,a}R_{y,b}=0$. By (a), $\Sol{\mft}{I(D)}$.

(d) Let $p$ be an operator solution of $I(D)$ in $\Alg$ with $\mqa(\Alg)$, and let
$(\iota,U,d,f)$ be the data of \cref{def:models}(v). From the constraints of $I(D)$ (as in (a), read
backwards): $p_{(x,a),0}=1-p_{(x,a),1}$; the projections $E_{x,a}=p_{(x,a),1}$ satisfy
$E_{x,a}E_{y,b}=0$ for every forbidden quadruple, by the constraint of the second kind; and
$\sum_aE_{x,a}=1$, by the constraint of the first kind and the product formula of (a). Let
$F_{x,a}=f(E_{x,a})$, a bounded family, and $Y_{x,a}=\frac12(F_{x,a}+F_{x,a}^*)$, which is bounded,
self-adjoint at every index, and $F_{x,a}-Y_{x,a}=\frac12(F_{x,a}-F_{x,a}^*)$ is null because
$E_{x,a}^*=E_{x,a}$ and $f(E_{x,a}^*)-f(E_{x,a})^*$ is null. As $F_{x,a}^2-F_{x,a}$ is
null and null families form a two-sided ideal among bounded families, $Y_{x,a}^2-Y_{x,a}$ is null.
At each index $i$ choose a projection $Q_{x,a,i}$ with
$\hs{d_i}{Q_{x,a,i}-Y_{x,a,i}}\le4\,\hs{d_i}{Y_{x,a,i}^2-Y_{x,a,i}}$, namely $Q_{x,a,i}=WW^*$ for the
isometry $W$ that \cref{prop:ultraproduct-c}(i) gives for the self-adjoint matrix $Y_{x,a,i}$; then $Q_{x,a}-F_{x,a}$ is null. Hence
the families $\sum_aQ_{x,a}-1$ and, for every forbidden quadruple, $Q_{x,a}Q_{y,b}$ are null, using
that $f$ is additive, unital and multiplicative up to null families.

Let $0<s\le1$. By the deformation theorem of
Levene~\cite{Levene}, for $\varepsilon=s^2$ there is $\delta>0$ such that for every $N>0$ and every
family $(A_a)_{a\in\nset k}$ of matrices in $\Mat N$ with $0\le A_a\le1$,
$\hs N{A_a^2-A_a}\le\delta$ and $\hs N{\sum_aA_a-1}\le\delta$ there are projections $P_a$ with
$\sum_aP_a=1$ and $\hs N{P_a-A_a}\le s^2$. A deformation of this kind, for positive
contractions that are approximately idempotent and approximately orthogonal in the $2$-norm, with
sum $1$ when their sum is approximately $1$, is \cite[Lemma~3.5, pp.~7--8]{KPS}, and the proof
of \cite[Theorem~3.6, p.~8]{KPS} applies it. The finitely many conditions
$\hs{d_i}{\sum_aQ_{x,a,i}-1}<\delta$ ($x\in\nset n$) and $\hs{d_i}{Q_{x,a,i}Q_{y,b,i}}<s^2$ (forbidden
quadruples) each hold for $i$ in a set of $U$, so all hold at one index $i$. Let $N=d_i>0$ and
$A_{x,a}=Q_{x,a,i}$; these are projections, so $0\le A_{x,a}\le1$ and $A_{x,a}^2-A_{x,a}=0$.
Deforming each row gives a synchronous strategy $(P_{x,a})$ in $\Mat N$ with
$\hs N{P_{x,a}-A_{x,a}}\le s^2$.

For $\mu(x,y)>0$ and $V(x,y,a,b)=0$ the quadruple is forbidden. Writing
$P_{x,a}P_{y,b}-A_{x,a}A_{y,b}=(P_{x,a}-A_{x,a})P_{y,b}+P_{x,a}(P_{y,b}-A_{y,b})
-(P_{x,a}-A_{x,a})(P_{y,b}-A_{y,b})$ and applying the Cauchy--Schwarz inequality
$\abs{\tr(u^*v)}^2\le\tr(u^*u)\tr(v^*v)$ to each term, with $\tr(P^*P)\le1$ for projections, gives
$\abs{\tr(P_{x,a}P_{y,b})-\tr(A_{x,a}A_{y,b})}\le2s+s^2$; and
$\abs{\tr(A_{x,a}A_{y,b})}^2\le\hs N{A_{x,a}A_{y,b}}<s^2$. Hence
$\Re\tr(P_{x,a}P_{y,b})\le3s+s^2\le4s$. For all $(x,y,a,b)$ therefore
\[
\mu(x,y)V(x,y,a,b)\Re\tr(P_{x,a}P_{y,b})\ge\mu(x,y)\Re\tr(P_{x,a}P_{y,b})-4s\,\mu(x,y),
\]
and summing, with $\sum_{a,b}\tr(P_{x,a}P_{y,b})=\tr(1)=1$ and $\sum_{x,y}\mu(x,y)=1$, the value of
the strategy is at least $1-4sk^2$. Hence $\omega_s(D)\ge1-4sk^2$ for every $s\in(0,1]$, so
$\omega_s(D)\ge1$; and $\omega_s(D)\le1$, since every synchronous strategy has value at most $1$.
\end{proof}

\begin{proof}[Proof of \cref{thm:separation}]
Part (i) is \cref{prop:systemk} with $I=K$. For part (ii), the theorem of
Levene~\cite{Levene}, built on the formalisation~\cite{MIPRE} of the work of Ji, Natarajan, Vidick,
Wright and Yuen~\cite{JNVWY}, gives a synchronous game $D$ with $\omega^*(D)\le1/2$ and a synchronous
tracial strategy for $D$ of value $1$. Let $I=I(D)$. By \cref{prop:games}(c), $\Sol{\mft}I$, and forgetting
the trace, $\Sol{\mcs}I$. If $\Sol{\mqa}I$, then \cref{prop:games}(d) and the inequality
$\omega_s(D)\le\omega^*(D)$ of~\cite{MIPRE} would give $1=\omega_s(D)\le1/2$; hence $\neg\Sol{\mqa}I$. Let $e$ be
an enumeration of $\BConst I$ and $o\in\{0,1\}$. By \cref{thm:bi}, $\Char{\mqa}Ie$ holds, and its
clauses (ii) and (iii) give $\Gad{\mqa}o{\BI Ie}$. By \cref{thm:bi}, $\Char{\mft}Ie$ and
$\Char{\mcs}Ie$ give $\neg\Gad{\mft}o{\BI Ie}$ and $\neg\Gad{\mcs}o{\BI Ie}$. By the first clause of \cref{thm:tracial},
$\Gad{\mqc}o{\BI Ie}$ would give $\Gad{\mcs}o{\BI Ie}$; hence $\neg\Gad{\mqc}o{\BI Ie}$.
\end{proof}

\section{The commutator ideal and the norm gap}\label{sec:gap}

This section proves \cref{thm:gap}. Throughout, $\sigma$ is a signature, $X$ and $A$ are
structures over $\sigma$ and $o\in\{0,1\}$. We first define the ring, the ideal, the splitting
condition and the commutator norm that \cref{thm:gap} relates.

\begin{definition}\label{def:dalg}
Let $o\in\{0,1\}$ and let $X$ and $A$ be structures over $\sigma$. Let $\Z\lst{g}$ be the free
associative unital $\Z$-algebra on symbols $\gen xa$ for $x\in\Dom X$ and $a\in\Dom A$. The ring
$\DAlg oXA$ is the quotient of $\Z\lst g$ by the two-sided ideal generated by the differences of
the two sides of the following relations:
\begin{enumerate}[label=(\roman*)]
\item $\gen xa\gen xa=\gen xa$ for $x\in\Dom X$ and $a\in\Dom A$;
\item $\sum_{a\in\Dom A}\gen xa=1$ for $x\in\Dom X$;
\item $\gen xa\gen xb=0$ for $x\in\Dom X$ and $a,b\in\Dom A$ with $a\ne b$;
\item $\gen{t_0}{s_0}\gen{t_1}{s_1}\cdots\gen{t_{r-1}}{s_{r-1}}=0$ and
$\gen{t_{r-1}}{s_{r-1}}\cdots\gen{t_1}{s_1}\gen{t_0}{s_0}=0$ for $R\in\Sym_\sigma$ with $r=\ar R$,
$t\in\Rel RX$ and $s\colon\nset r\to\Dom A$ with $s\notin\Rel RA$;
\item if $o=1$, $\gen{t_i}a\gen{t_j}b=\gen{t_j}b\gen{t_i}a$ for $R\in\Sym_\sigma$,
$t\in\Rel RX$, $i,j\in\nset{\ar R}$ and $a,b\in\Dom A$.
\end{enumerate}
The image of $\gen xa$ in $\DAlg oXA$ is again written $\gen xa$. The ideal $\Lid oXA$ is the
two-sided ideal of $\DAlg oXA$ generated by the elements $\gen xa\gen yb-\gen yb\gen xa$ for
$x,y\in\Dom X$ and $a,b\in\Dom A$. For a two-sided ideal $L$ of a ring, $\Lsq L$ is the two-sided
ideal generated by the products $ll'$ with $l,l'\in L$.
\end{definition}

\begin{definition}\label{def:split}
Let $o\in\{0,1\}$, let $X$ and $A$ be structures over $\sigma$ and let
$\alpha,\beta\colon\Dom X\to\Dom A$ be maps. For $x,y\in\Dom X$ we write $x\Joined o\alpha\beta y$
if there are $R\in\Sym_\sigma$, $t\in\Rel RX$ and $i,j\in\nset{\ar R}$ with $t_i=x$ and $t_j=y$
such that $o=1$, or $i\ne j$ and the tuple $s$ given by $s_i=\alpha(t_i)$ and $s_k=\beta(t_k)$ for
$k\ne i$ does not belong to $\Rel RA$. The pair $(\alpha,\beta)$ \emph{splits}, written
$\Splits o\alpha\beta$, if there is a set $U\subseteq\Dom X$ such that $\alpha(x)\ne\beta(x)$ for
some $x\in U$, $\alpha(y)\ne\beta(y)$ for some $y\in\Dom X\setminus U$, and for all $x\in U$ and
$y\in\Dom X\setminus U$ with $\alpha(x)\ne\beta(x)$ and $\alpha(y)\ne\beta(y)$ neither
$x\Joined o\alpha\beta y$ nor $y\Joined o\alpha\beta x$.
\end{definition}

\begin{definition}\label{def:maxcomm}
Let $P$ and $V$ be finite sets, $\Alg$ a normed ring and $p=(p_{x,a})_{x\in P,\,a\in V}$ a family of
elements of $\Alg$. Then $\maxc p$ is the largest of the numbers
$\nrm{p_{x,a}p_{y,b}-p_{y,b}p_{x,a}}$ for $x,y\in P$ and $a,b\in V$, and $\maxc p=0$ if $P$ or $V$
is empty.
\end{definition}

We write $D=\DAlg oXA$, $L=\Lid oXA$ and $\gen xa$ for the generators of $D$.
\Cref{lem:firstquotient} shows that, under the arity hypothesis of \cref{thm:gap}, the absence of
splitting pairs of homomorphisms forces $L=\Lsq L$. Its proof uses the two quotient maps
\[
D\xrightarrow{\ \pi\ }D/\Lsq L\longrightarrow D/L,
\]
the second of which exists because $\Lsq L\subseteq L$, and whose composite is the quotient map
$D\to D/L$. The ring $D/L$ is commutative, and there the homomorphisms give a partition of unity;
lifted to $D/\Lsq L$, this partition cuts every element of $L$ into blocks indexed by pairs of
homomorphisms, and the absence of splitting pairs makes every block of a generator of $L$ vanish.
\Cref{prop:normgap} turns $L=\Lsq L$ into the quadratic bound for $\maxc p$ and constructs, from a
splitting pair, quantum homomorphisms in $\Mat2$ with every prescribed value of $\maxc p$ in
$[0,1/2]$.

\subsection{The first quotient of the commutator ideal}

\begin{lemma}\label{lem:firstquotient}
Let $\sigma$ be a signature, $X$ and $A$ structures over $\sigma$ and $o\in\{0,1\}$. Assume that
$\ar R\le2$ for every $R\in\Sym_\sigma$ if $o=0$, and that $(\alpha,\beta)$ does not split,
$\neg\Splits o\alpha\beta$, for all homomorphisms $\alpha,\beta\colon X\to A$. Then
$\Lid oXA\subseteq\Lsq{\Lid oXA}$, and hence $\Lid oXA=\Lsq{\Lid oXA}$.
\end{lemma}

\begin{proof}
For any two-sided ideal $L$ of a ring, $\Lsq L\subseteq L$, since every generator $ll'$ of
$\Lsq L$ lies in $L$; so only the first inclusion needs proof. We write
$L=\Lid oXA$ and proceed in six steps.

\emph{Step 1: commutators.} For all $d,d'\in D$ the commutator $dd'-d'd$ lies in $L$. The ring $D$
is generated by the images of the integers and the generators $\gen xa$ under sums and products. Integers are central. For two generators the commutator is a generator
of $L$. The identities
\[
g(e_1e_2)-(e_1e_2)g=(ge_1-e_1g)e_2+e_1(ge_2-e_2g),\qquad
(d_1d_2)e-e(d_1d_2)=d_1(d_2e-ed_2)+(d_1e-ed_1)d_2
\]
and the additivity of the commutator in each argument complete the induction, first in the second
argument for a generator $g$ and then in the first argument.
Consequently the quotient ring $D/L$ is commutative.

\emph{Step 2: the elements $e_\alpha$.} Fix an enumeration $x_0,\dots,x_{N-1}$ of $\Dom X$. For a
map $\alpha\colon\Dom X\to\Dom A$ put $E_\alpha=\gen{x_0}{\alpha(x_0)}\cdots
\gen{x_{N-1}}{\alpha(x_{N-1})}\in D$, and let $e_\alpha$ be its image in $D/L$; by commutativity,
$e_\alpha=\prod_{x\in\Dom X}\bar g_{x,\alpha(x)}$, where $\bar g_{x,a}$ is the image of $\gen xa$. The relations of $D$ give in $D/L$ the
identities $\bar g_{x,a}^2=\bar g_{x,a}$, $\sum_a\bar g_{x,a}=1$ and $\bar g_{x,a}\bar g_{x,b}=0$ for
$a\ne b$. Moving the factor of $x$
to the front of the commutative product, they give
\[
e_\alpha\bar g_{x,\alpha(x)}=e_\alpha,\qquad \bar g_{x,a}e_\alpha=\ind{\alpha(x)=a}e_\alpha .
\]
If $\alpha$ is not a homomorphism, there are
$R$ and $t\in\Rel RX$ with $\alpha\circ t\notin\Rel RA$; relation (iv) of \cref{def:dalg} gives
$\bar g_{t_0,\alpha(t_0)}\cdots\bar g_{t_{r-1},\alpha(t_{r-1})}=0$, while multiplying $e_\alpha$
successively by these factors leaves it unchanged by the first identity; hence $e_\alpha=0$. Expanding the product of the row sums,
$1=\prod_x\sum_a\bar g_{x,a}=\sum_{f\colon\Dom X\to\Dom A}e_f$, and dropping the maps that are not
homomorphisms,
\[
\sum_{\alpha\text{ homomorphism}}e_\alpha=1 .
\]
Lifted to $D$, these identities say that
$E-1\in L$ for $E=\sum_{\alpha}E_\alpha$, the sum over the homomorphisms, and that
$\gen xaE_\alpha-\ind{\alpha(x)=a}E_\alpha$ and $E_\alpha\gen xa-\ind{\alpha(x)=a}E_\alpha$ lie in
$L$, the last because it differs from the previous one by the commutator
$E_\alpha\gen xa-\gen xaE_\alpha\in L$ of Step 1.

\emph{Step 3: blocks.} Let $\pi\colon D\to D/\Lsq L$ be the quotient map and, for maps
$\alpha,\beta$ and $d\in D$, put $B_{\alpha\beta}(d)=\pi(E_\alpha)\pi(d)\pi(E_\beta)$. For $y\in L$,
\[
y=EyE-(E-1)yE-Ey(E-1)+(E-1)y(E-1),
\]
and the last three terms lie in $\Lsq L$ because $E-1\in L$ and $y\in L$. Hence
\[
\pi(y)=\pi(E)\pi(y)\pi(E)=\sum_{\alpha,\beta}B_{\alpha\beta}(y)\qquad(y\in L),
\]
the sum over pairs of homomorphisms. For $y\in L$, multiplying the
element $E_\alpha\gen xa-\ind{\alpha(x)=a}E_\alpha$ of $L$ by $yE_\beta\in L$, and symmetrically
on the right, gives
\[
B_{\alpha\beta}(\gen xay)=\ind{\alpha(x)=a}B_{\alpha\beta}(y),\qquad
B_{\alpha\beta}(y\gen xa)=\ind{\beta(x)=a}B_{\alpha\beta}(y) .
\]
With
$\delta(x,a)=\ind{\alpha(x)=a}-\ind{\beta(x)=a}\in\Z$ it follows that
$B_{\alpha\beta}(\gen xay-y\gen xa)=\delta(x,a)B_{\alpha\beta}(y)$ for $y\in L$.

\emph{Step 4: blocks of generator commutators.} Fix maps $\alpha,\beta$ and write
$c(x,a;y,b)=\gen xa\gen yb-\gen yb\gen xa\in L$ and $C(x,a;y,b)=B_{\alpha\beta}(c(x,a;y,b))$, so
that $C(y,b;x,a)=-C(x,a;y,b)$. If $\delta(x,a)=0$, then $C(x,a;y,b)=0$. Indeed, idempotence of
$\gen xa$ gives $c(x,a;y,b)=\gen xa\,c(x,a;y,b)+c(x,a;y,b)\,\gen xa$, so by Step 3
$C(x,a;y,b)=(\ind{\alpha(x)=a}+\ind{\beta(x)=a})C(x,a;y,b)$; the two indicators are equal, and
this reads $C=2C$ or $C=0$, so $C=0$ in both cases. Next, for all $(x,a)$, $(x',a')$, $(y,b)$,
\begin{equation*}\tag{J}
\delta(x,a)\,C(x',a';y,b)-\delta(x',a')\,C(x,a;y,b)+\delta(y,b)\,C(x,a;x',a')=0 .
\end{equation*}
This is the image under $B_{\alpha\beta}$ of the Jacobi identity
$\comm{\gen xa}{c(x',a';y,b)}+\comm{\gen{x'}{a'}}{c(y,b;x,a)}+\comm{\gen yb}{c(x,a;x',a')}=0$ of
$D$, evaluated with the last identity of Step 3 and the skew symmetry of $C$. If $\gen xa$ and
$\gen{x'}{a'}$ commute, the last term of (J) vanishes and
\begin{equation*}\tag{S}
\delta(x,a)\,C(x',a';y,b)=\delta(x',a')\,C(x,a;y,b).
\end{equation*}

\emph{Step 5: joined points.} Call $x\in\Dom X$ a disagreement if $\alpha(x)\ne\beta(x)$. Let
$x\Joined o\alpha\beta y$. If $o=1$, the relation (v) of \cref{def:dalg} for the tuple and
positions in the definition of $\Joined o\alpha\beta$ shows that $\gen xa$ and $\gen yb$ commute
for all $a,b$. If $o=0$, there are $R$, $t\in\Rel RX$ and positions $i\ne j$ with $t_i=x$,
$t_j=y$ and $s\notin\Rel RA$ for $s_i=\alpha(t_i)$, $s_k=\beta(t_k)$ ($k\ne i$). As
$\ar R\le2$ and $i\ne j$, the arity is $2$ and $\{i,j\}=\{0,1\}$, so the forward and the reverse
product of relation (iv) for $t$ and $s$ are $\gen x{\alpha(x)}\gen y{\beta(y)}$ and
$\gen y{\beta(y)}\gen x{\alpha(x)}$ in some order; hence both are zero, and in particular
$\gen x{\alpha(x)}$ and $\gen y{\beta(y)}$ commute.

\emph{Step 6: all blocks vanish.} Let $\alpha,\beta$ be homomorphisms; by hypothesis
$\neg\Splits o\alpha\beta$. We show $C(x,a;y,b)=0$ for all $x,a,y,b$. For a disagreement $x$ one
has $\delta(x,\alpha(x))=1$ and $\delta(x,\beta(x))=-1$, and $\gen x{\alpha(x)}$, $\gen x{\beta(x)}$
commute, both products being zero by relation (iii); so (S) gives
\begin{equation*}\tag{P}
C(x,\beta(x);y,b)=-C(x,\alpha(x);y,b).
\end{equation*}
Fix $(y,b)$ and put $\psi(x)=C(x,\alpha(x);y,b)$. If $x,x'$ are disagreements with
$x\Joined o\alpha\beta x'$, then $\psi(x)=\psi(x')$: for $o=1$ by (S) applied to
the commuting $\gen x{\alpha(x)}$ and $\gen{x'}{\alpha(x')}$, and for $o=0$ by
(S) applied to the commuting $\gen x{\alpha(x)}$ and $\gen{x'}{\beta(x')}$,
which gives $C(x',\beta(x');y,b)=-\psi(x)$, together with (P) for $x'$. Therefore
$\psi$ is constant on the disagreements: otherwise, for disagreements $x_0,y_0$ with
$\psi(x_0)\ne\psi(y_0)$, the set $U$ of disagreements $x$ with $\psi(x)=\psi(x_0)$ contains the
disagreement $x_0$, misses the disagreement $y_0$, and no disagreement in $U$ is joined in either
direction to a disagreement outside $U$, so $U$ witnesses $\Splits o\alpha\beta$.

If $\delta(y,b)=0$, then $C(x,a;y,b)=-C(y,b;x,a)=0$ by Step 4. Otherwise $y$ is a disagreement
and $b\in\{\alpha(y),\beta(y)\}$, and $C(y,\alpha(y);y,b)=0$: for $b=\alpha(y)$ the commutator is
zero, and for $b=\beta(y)$ (P) gives
$0=C(y,\beta(y);y,\beta(y))=-C(y,\alpha(y);y,\beta(y))$. If $\delta(x,a)=0$, then $C(x,a;y,b)=0$
by Step 4. Otherwise $x$ is a disagreement, $\psi(x)=\psi(y)=C(y,\alpha(y);y,b)=0$, and
$a\in\{\alpha(x),\beta(x)\}$, so $C(x,a;y,b)=0$ by (P).

By Steps 3 and 6, $\pi(c(x,a;y,b))=\sum_{\alpha,\beta}C(x,a;y,b)=0$, that is,
$c(x,a;y,b)\in\Lsq L$, for all generators of $L$. Since $\Lsq L$ is a two-sided ideal and $L$ is
generated by these elements, $L\subseteq\Lsq L$.
\end{proof}

\subsection{The norm gap}

Let $E$ and $F_\theta$ be the matrices of \cref{sec:measurements} before \cref{lem:corners}.

\begin{proposition}\label{prop:normgap}
Let $\sigma$ be a signature, $X$ and $A$ structures over $\sigma$ and $o\in\{0,1\}$.
\begin{enumerate}[label=(\alph*)]
\item If $\Lid oXA=\Lsq{\Lid oXA}$, then there is a real number $C\ge1$ such that
$\maxc p\le C\maxc p^2$ for every C*-algebra $\Alg\in\mathcal U$ and every quantum homomorphism
$p\colon X\qto oA$ in $\Alg$.
\item Let $\alpha,\beta\colon X\to A$ be homomorphisms with $\Splits o\alpha\beta$, and assume
that $\ar R\le2$ for every $R\in\Sym_\sigma$ if $o=0$. Let $\mathcal D$ be a nonzero C*-algebra,
$\mu\colon\Mat2\to\mathcal D$ a unital $*$-homomorphism of complex algebras and $t\in\R$ with
$0\le t\le1/2$. Then there is a quantum homomorphism $p\colon X\qto oA$ in $\mathcal D$ with
$\maxc p=t$.
\item Assume that $\ar R\le2$ for every $R\in\Sym_\sigma$ if $o=0$, and that there is a real
number $C\ge1$ such that $\maxc p\le C\maxc p^2$ for every C*-algebra $\Alg\in\mathcal U$ and
every quantum homomorphism $p\colon X\qto oA$ in $\Alg$. Then $\neg\Splits o\alpha\beta$ for all
homomorphisms $\alpha,\beta\colon X\to A$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) Let $p\colon X\qto oA$ in a C*-algebra $\Alg$. The assignment $\gen xa\mapsto p_{x,a}$ respects
the relations of $D$: relations (i), (ii) and (v) are conditions of \cref{def:structure}; relation
(iii) holds because distinct projections summing with the others to $1$ in a C*-algebra are
orthogonal by \eqref{eq:meas-orth}; the forward products of (iv) vanish by \cref{def:structure}(iii),
and the reverse products are their adjoints, since the adjoint of a product of self-adjoint
elements is the product in reverse order. Hence it defines a ring homomorphism
$\rho_p\colon D\to\Alg$ with $\rho_p(\gen xa)=p_{x,a}$.

For each $d\in D$ there is $K\ge0$ with $\nrm{\rho_p(d)}\le K$ for all $\Alg\in\mathcal U$ and all
$p$: by induction on $d$, with $K=\abs r$ for an integer $r$ (as $\nrm 1\le1$), $K=1$ for a
generator (a projection has norm at most $1$), and $K_1K_2$ and $K_1+K_2$ for products and sums.
Next let $n\in\N$ and let $S\subseteq D$ be a set such that every $c\in S$ admits $K\ge0$ with
$\nrm{\rho_p(c)}\le K\maxc p^n$ for all $\Alg$ and $p$; then every element of the two-sided ideal
generated by $S$ admits such a constant, by induction over the ideal: $0$ and negatives are
immediate, sums add the constants, and a product $dl$ or $ld$ with $l$ in the ideal multiplies the
constant of $l$ by the bound for $d$ just proved. For $n=1$ and $S$ the generators of $L$, each
generator $c(x,a;y,b)$ has the constant $1$ since
$\nrm{p_{x,a}p_{y,b}-p_{y,b}p_{x,a}}\le\maxc p$; hence every $l\in L$ has a constant $K_l$ with
$\nrm{\rho_p(l)}\le K_l\maxc p$. For $n=2$ and $S$ the products $ll'$ with $l,l'\in L$, the
constant $K_lK_{l'}$ works by submultiplicativity; hence every $m\in\Lsq L$ has a constant $K_m$
with $\nrm{\rho_p(m)}\le K_m\maxc p^2$.

If $L=\Lsq L$, each of the finitely many generator commutators $c(x,a;y,b)$ lies in $\Lsq L$; let
$K_{(x,a),(y,b)}\ge0$ be its constant and $C=1+\sum K_{(x,a),(y,b)}$, the sum over all pairs.
Then $C\ge1$ and $\nrm{p_{x,a}p_{y,b}-p_{y,b}p_{x,a}}=\nrm{\rho_p(c(x,a;y,b))}\le C\maxc p^2$ for all
$x,a,y,b$, hence $\maxc p\le C\maxc p^2$.

(b) Let $U\subseteq\Dom X$ witness $\Splits o\alpha\beta$, with disagreements $x_0\in U$ and
$y_0\notin U$, and put $\theta=\arcsin(2t)/2$. Since $0\le2t\le1$, $\sin2\theta=2t$, hence
$\cos\theta\sin\theta=t$. Let $P=\mu(E)$ and $Q=\mu(F_\theta)$; by \cref{lem:corners}(iv) they are projections with
$\nrm{PQ-QP}=\abs{\cos\theta\sin\theta}=t$.
For a projection $P'$ and statements $u,v$ put $\Phi(P',u,v)=\ind uP'+\ind v(1-P')$; this is a
projection for every choice of $u,v$ (it is $1$, $P'$, $1-P'$ or $0$), and
$\Phi(P',u,u)=\ind u1$ does not depend on $P'$. Let $P_x=P$ for $x\in U$ and $P_x=Q$ otherwise, and
\[
p_{x,a}=\Phi\bigl(P_x,\ \alpha(x)=a,\ \beta(x)=a\bigr)
=\ind{\alpha(x)=a}P_x+\ind{\beta(x)=a}(1-P_x).
\]
Each $p_{x,a}$ is a projection, and $\sum_ap_{x,a}=P_x+(1-P_x)=1$.

Forbidden products. Let $t\in\Rel RX$ and $s\notin\Rel RA$. Since $P(1-P)=(1-P)P=0$, one has
$\Phi(P,u,v)\Phi(P,u',v')=\Phi(P,u\wedge u',v\wedge v')$, and by induction
$\prod_k\Phi(P,u_k,v_k)=\Phi(P,\forall k\,u_k,\forall k\,v_k)$. Suppose first that every $t_k$ lies
in $U$ or is not a disagreement. Then $p_{t_k,s_k}=\Phi(P,\alpha(t_k)=s_k,\beta(t_k)=s_k)$ for every
$k$, by the independence of $\Phi(P',u,u)$ from $P'$, so the product is
$\Phi(P,\alpha\circ t=s,\beta\circ t=s)$. As $\alpha,\beta$ are homomorphisms and $s\notin\Rel RA$,
both statements are false and the product is $0$. If every $t_k$ lies outside $U$ or is not a
disagreement, the same argument with $U$ replaced by its complement and $P,Q$ interchanged applies,
since this describes the same family. In the remaining case there are positions $k_1,k_2$ such
that $t_{k_1}\in U$ and $t_{k_2}\notin U$ are disagreements. For $o=1$, $t_{k_1}\Joined1\alpha\beta
t_{k_2}$, which the split excludes. For $o=0$, $k_1\ne k_2$ and $\ar R\le2$, so the positions are
exactly $k_1$ and $k_2$. The tuple with $\alpha(t_{k_1})$ at $k_1$ and $\beta(t_{k_2})$ at $k_2$
lies in $\Rel RA$, for otherwise $t_{k_1}\Joined0\alpha\beta t_{k_2}$; likewise the tuple with
$\alpha(t_{k_2})$ at $k_2$ and $\beta(t_{k_1})$ at $k_1$; and $\alpha\circ t,\beta\circ t\in\Rel RA$.
Hence none of the four statements $\gamma(t_{k_1})=s_{k_1}\wedge\gamma'(t_{k_2})=s_{k_2}$ with
$\gamma,\gamma'\in\{\alpha,\beta\}$ holds. The product of the two factors, in either order, is
$\Phi(P,u,v)\Phi(Q,u',v')$ or $\Phi(Q,u',v')\Phi(P,u,v)$ with $u,v$ the statements for $t_{k_1}$
and $u',v'$ those for $t_{k_2}$; expanding into four terms, each carries an indicator of a false
conjunction, so the product is $0$.

Commutators. Writing $\Phi(P',u,v)=\ind v1+(\ind u-\ind v)P'$,
\begin{equation*}\tag{K}
p_{x,a}p_{y,b}-p_{y,b}p_{x,a}=\bigl(\ind{\alpha(x)=a}-\ind{\beta(x)=a}\bigr)
\bigl(\ind{\alpha(y)=b}-\ind{\beta(y)=b}\bigr)\,(P_xP_y-P_yP_x).
\end{equation*}
If $o=1$, let $t\in\Rel RX$ and $i,j$ be positions. If $t_i$ or $t_j$ is not a disagreement, a
factor of (K) vanishes; if both lie on the same side of $U$, $P_{t_i}=P_{t_j}$;
and if they are disagreements on opposite sides, $t_i\Joined1\alpha\beta t_j$ or
$t_j\Joined1\alpha\beta t_i$ contradicts the split. So $p$ satisfies \cref{def:structure}(iv), and
$p\colon X\qto oA$.

Finally, by (K) every commutator has norm at most $1\cdot1\cdot t$, since
$\nrm{P_xP_y-P_yP_x}$ is $0$ or $\nrm{PQ-QP}=t$; hence $\maxc p\le t$. For $x=x_0$, $a=\alpha(x_0)$,
$y=y_0$, $b=\alpha(y_0)$ both indicator differences are $1$ and the commutator is $PQ-QP$, of norm
$t$; hence $\maxc p=t$.

(c) Suppose that $\alpha,\beta$ are homomorphisms with $\Splits o\alpha\beta$. Let $\mathcal D$ be
the C*-algebra of continuous maps from a one-point space in $\mathcal U$ to $\Mat2$; it lies in
$\mathcal U$, is nonzero, and the constant maps form a unital $*$-homomorphism
$\mu\colon\Mat2\to\mathcal D$. Put $t=1/(2C)$, so $0\le t\le1/2$. By (b) there is
$p\colon X\qto oA$ in $\mathcal D$ with $\maxc p=t$, and the hypothesis gives
$t\le Ct^2=1/(4C)<1/(2C)=t$, a contradiction.
\end{proof}

\begin{proof}[Proof of \cref{thm:gap}]
Let $\sigma,X,A,o$ satisfy the arity hypothesis and let $N$ be the statement that no two
homomorphisms $X\to A$ split. If $N$ holds, \cref{lem:firstquotient} gives
$\Lid oXA=\Lsq{\Lid oXA}$. If $\Lid oXA=\Lsq{\Lid oXA}$, \cref{prop:normgap}(a) gives a constant
$C\ge1$ as in the theorem, and then \cref{prop:normgap}(c) gives $N$. This proves the first
equivalence, and the second follows: $N$ gives the equality of ideals and then the constant by
\cref{prop:normgap}(a), and the constant gives $N$ by \cref{prop:normgap}(c). If two homomorphisms
split, \cref{prop:normgap}(b) with $\mathcal D=\Mat2$ and $\mu$ the identity gives, for every
$t\in[0,1/2]$, a quantum homomorphism $p\colon X\qto oA$ in $\Mat2$ with $\maxc p=t$.
\end{proof}

\section{Effective presentation, states and the \texorpdfstring{$\PiTwo$}{Pi02} bounds}\label{sec:positivity}

This section proves the $\PiTwo$ bounds of \cref{thm:complexity} for $\mcs$, $\mqc$ and $\mft$.
It first fixes the coding of structures and the classes of predicates of \cref{thm:complexity}
(\cref{def:code,def:arith}). By \cref{prop:testpower}, a structure $\Ac c$ has a gadget exactly when
every quantum homomorphism from its test power to $\Ac c$ is classical. Each of these
quantum homomorphisms gives a representation of a free algebra with involution that kills an
explicit set of polynomials, and each such representation gives one of them. \Cref{def:cone,lem:states} give the
positivity argument: a self-adjoint polynomial outside a cone generated by squares and symmetrised
relations is separated from the cone by a state, whose cyclic representation kills the relations.
\Cref{def:certificate,prop:pitwo} combine the two into finite certificates, one for each bound on a
commutator, and hence into a $\forall\exists$ test. The construction of \cref{lem:states} in trace
mode is also used in the proof of \cref{prop:games}.

\subsection{Codes of structures and classes of predicates}

\begin{definition}\label{def:code}
A \emph{code} is a pair $c=(n,\ell)$ of a number $n\in\N$, the \emph{size}, and a list
$\ell=\lst{(r_0,L_0),\dots,(r_{m-1},L_{m-1})}$ of pairs, each of a number $r_k\in\N$ and a list
$L_k$ of lists of natural numbers. We write $\Code$ for the set of codes, identify it with
$\N\times\mathrm{List}(\N\times\mathrm{List}(\mathrm{List}\,\N))$ by $c\mapsto(n,\ell)$, and encode
it in $\N$ through this identification by the standard encodings of natural numbers, pairs and
lists. The signature $\sigc c$ has the symbols $\nset m$, the symbol $k$ of arity $r_k$. The
structure $\Ac c$ over $\sigc c$ has carrier $\nset n$, and a tuple
$t\colon\nset{r_k}\to\nset n$ belongs to the relation of $\Ac c$ for the symbol $k$ if and only if the list
$\lst{t_0,\dots,t_{r_k-1}}$ of natural numbers is an element of the list $L_k$. We write
$\Ffive(c)$ if $m=5$ and $r_k=2$ for every element $(r_k,L_k)$ of $\ell$, and $\Ttwo(c)$ if
$r_k\le2$ for every element $(r_k,L_k)$ of $\ell$. For a class $Q$ and $o\in\{0,1\}$ we write
$\Pc Qo(c)$ for $\Gad Qo{\Ac c}$.
\end{definition}

\begin{definition}\label{def:arith}
Let $\Omega$ be $\N$ or $\Code$, with its encoding in $\N$, and let $P$ be a predicate on $\Omega$.
\begin{enumerate}[label=(\roman*)]
\item $P$ is \emph{recursively enumerable}, or in $\RE$, if the partial function on $\Omega$ that is
defined at $w$, with a single fixed value, exactly when $P(w)$ holds is partial recursive; $P$ is
in $\coRE$ if the predicate $w\mapsto\neg P(w)$ is in $\RE$.
\item $P$ is in $\PiTwo$ if there is a computable map $f\colon\Omega\times\N\times\N\to\{0,1\}$
such that for every $w\in\Omega$, $P(w)$ holds if and only if for every $n\in\N$ there is $m\in\N$
with $f(w,n,m)=1$.
\item $P$ is in $\PiThree$ if there is a computable map
$f\colon\Omega\times\N\times\N\times\N\to\{0,1\}$ such that for every $w\in\Omega$, $P(w)$ holds if
and only if for every $n\in\N$ there is $m\in\N$ such that $f(w,n,m,k)=1$ for every $k\in\N$.
\end{enumerate}
For predicates $C$ and $P$ on $\Code$, $P$ is \emph{$\RE$-hard on $C$} if for every predicate $S$
on $\N$ in $\RE$ there is a computable map $f\colon\N\to\Code$ such that
\[
\forall n\in\N:\qquad C(f(n))\ \wedge\ \bigl(S(n)\leftrightarrow P(f(n))\bigr);
\]
$P$ is \emph{$\coRE$-hard on $C$} if the same holds for every predicate $S$ on $\N$ in $\coRE$.
\end{definition}

\subsection{The free algebra with involution and phase lists}

Let $W$ be a set. We write $\C\lst W$ for the free associative unital complex algebra on $W$,
whose elements are the finite complex combinations of words $s=w_1\cdots w_r$ over $W$, with the
involution that conjugates coefficients and reverses words; every letter $w\in W$ is then
self-adjoint. For $x\in\C\lst W$ and a word $s$ let $x_s$ be the coefficient of $s$ in $x$. For a
complex algebra with involution $\Alg$ and self-adjoint elements $(p_w)_{w\in W}$ of $\Alg$ there is
a unique unital $*$-homomorphism $\C\lst W\to\Alg$ sending $w$ to $p_w$, and two unital
$*$-homomorphisms that agree on the letters are equal.

A \emph{phase list} over $W$ is a finite list $b=\lst{(u_1,s_1),\dots,(u_r,s_r)}$ of pairs of a
number $u_j\in\N$ and a word $s_j$; its \emph{value} is
$\bar b=\sum_j i^{u_j}s_j\in\C\lst W$, where $i^2=-1$. Concatenation of phase lists adds values;
the list of all $(u+u',ss')$ for $(u,s)$ in $b$ and $(u',s')$ in $b'$, in this order, has value
$\bar b\,\bar b'$; replacing each $(u,s)$ by $(3u,s^{\mathrm{rev}})$ gives the value $\bar b^*$, since
$\overline{i^u}=i^{3u}$; replacing each $(u,s)$ by $(u'+u,s)$ multiplies the value by $i^{u'}$;
and $n$ repetitions of $b$ have the value $n\bar b$.

\subsection{The finite presentation of the test power}

Fix a code $c=(n,\ell)$ with $\ell=\lst{(r_0,L_0),\dots,(r_{m-1},L_{m-1})}$, and write
$P_c=\Pow{\Ac c}{\nset n\times\nset n}$ for the test power of $\Ac c$ (\cref{def:testpower}). For
$R\in\N$ let $r(R)$ and $L(R)$ be the components of the $R$-th entry of $\ell$ if $R<m$, and
$r(R)=0$, $L(R)=\lst{}$ otherwise. Quantum homomorphisms $P_c\qto o\Ac c$ give
representations of the free complex $*$-algebra on a countable set of effectively coded
self-adjoint letters that kill the following relations, and such representations give quantum
homomorphisms, as stated below.

An \emph{element code} is a list of natural numbers of length $n^2$ with all entries less than
$n$. A list $l$ of natural numbers \emph{decodes} to the element $\hat l$ of $\Dom{P_c}$ whose value
at $(j_1,j_2)$ is the entry of $l$ at position $nj_1+j_2$ reduced modulo $n$, an absent entry
counting as $0$, and $x\in\Dom{P_c}$ is \emph{encoded} by the element code $\check x$ whose entry at
position $nj_1+j_2$ is $x(j_1,j_2)$; then $\hat{\check x}=x$, and $\check{\hat l}=l$ for every
element code $l$. A \emph{letter} is a pair $g=(l,a)$ of a list $l$ of natural numbers and $a\in\N$,
and $W$ is the countable set of letters; $g$ is \emph{valid} if $l$ is an element code and $a<n$.
A \emph{power tuple} for $R\in\N$ is a list $\lst{t_0,\dots,t_{r-1}}$ of element codes with $R<m$
and $r=r(R)$ such that for every $k<n^2$ the list of the entries at position $k$ of
$t_0,\dots,t_{r-1}$ belongs to $L(R)$; so the power tuples for $R$ are the encodings of the tuples
of the relation of $P_c$ for the symbol $R$. A \emph{relation descriptor} is one of
$\cn{idem}(g)$ for a letter $g$, $\cn{sum}(l)$ for a list $l$,
$\cn{forbid}(R,\lst{t_0,\dots,t_{r-1}},\lst{s_0,\dots,s_{r'-1}})$ for a number $R$, a list of lists
and a list, and $\cn{comm}(R,\lst{t_0,\dots,t_{r-1}},i,j,a,b)$ for numbers $R,i,j,a,b$ and a list of
lists. In the framework $o$ the descriptor $\cn{idem}(g)$ is always \emph{valid}, $\cn{sum}(l)$ if
$l$ is an element code, $\cn{forbid}(R,t,s)$ if $t$ is a power tuple for $R$ and $s$ is a list of
length $r(R)$ with entries less than $n$ that does not belong to $L(R)$, and
$\cn{comm}(R,t,i,j,a,b)$ if $o=1$, $t$ is a power tuple for $R$, $i,j<r(R)$ and $a,b<n$. The phase
list $\rho_{c,d}$ of a descriptor $d$, written $\rho_d$ when $c$ is fixed, is built from its data so
that its value, the \emph{relation polynomial} $\bar\rho_d$, is
\[
\begin{aligned}
\cn{idem}(g)&\colon\ g^2-g,\qquad
\cn{sum}(l)\colon\ \textstyle\sum_{a<n}(l,a)-1,\\
\cn{forbid}(R,t,s)&\colon\ (t_0,s_0)(t_1,s_1)\cdots(t_{k-1},s_{k-1}),\\
\cn{comm}(R,t,i,j,a,b)&\colon\ (t_i,a)(t_j,b)-(t_j,b)(t_i,a),
\end{aligned}
\]
where in the third the word has length $k=\min(r,r')$ and each $(t_q,s_q)$ is a single letter, and
in the fourth an absent $t_i$ counts as the empty list. We write $\rho_c^o\subseteq\C\lst W$ for the
set of relation polynomials of the valid descriptors. This presentation has the following
properties.

For a quantum homomorphism $p\colon P_c\qto o\Ac c$ in a complex algebra with involution $\Alg$, let
$\psi_p\colon\C\lst W\to\Alg$ be the unital $*$-homomorphism with $\psi_p(l,a)=p_{\hat l,a}$ for
valid letters $(l,a)$ and $\psi_p(g)=0$ for the other letters. Then $\psi_p(\check x,a)=p_{x,a}$ for
all $x\in\Dom{P_c}$ and $a\in\nset n$, and $\psi_p$ vanishes on $\rho_c^o$: the four kinds of
relation polynomials are sent to $0$ by idempotence of the $p_{x,a}$ (and $0^2-0=0$), by the row
sums, by \cref{def:structure}(iii) applied to the decoded tuple, and by \cref{def:structure}(iv).
Conversely, if $\pi\colon\C\lst W\to\Alg$ is a unital $*$-homomorphism that vanishes on
$\rho_c^o$, then $(\pi(\check x,a))_{x\in\Dom{P_c},\,a\in\nset n}$ is a quantum homomorphism
$P_c\qto o\Ac c$, since the descriptors $\cn{idem}(\check x,a)$, $\cn{sum}(\check x)$, the
$\cn{forbid}$ descriptors of the encoded tuples and, for $o=1$, their $\cn{comm}$ descriptors are
valid.

Equality of values of phase lists is decidable by a primitive recursive map $\cn{Eqv}$: the
coefficient of a word $s$ in $\bar b$ is $(N_0-N_2)+(N_1-N_3)i$, where $N_u$ is the number of
entries $(u',s)$ of $b$ with $u'\equiv u\pmod4$, so $\cn{Eqv}(b,b')=1$ if and only if
$N_0(b)+N_2(b')=N_0(b')+N_2(b)$ and $N_1(b)+N_3(b')=N_1(b')+N_3(b)$ at every word occurring in $b$ or
$b'$. Validity of letters and of relation descriptors is decided by primitive recursive maps of
$(c,g)$ and of $(c,d)$, and the map $(c,d)\mapsto\rho_{c,d}$ is primitive recursive. Finally, apart
from idempotence of unused letters the defining relations form a primitive recursively
constructible finite list: there are primitive recursive
maps sending $c$ to the list $\Gamma_c$ of all valid letters and, for each $o$, to a list
$\mathcal D_c^o$ of valid relation descriptors that contains every valid descriptor other than
$\cn{idem}(g)$ for invalid letters $g$. These lists are obtained by listing the lists of length
$n^2$ with entries below $n$ and filtering the finitely many candidate descriptors by the validity
test.

\subsection{Cones and states}

In this subsection $W$ is a set in the smallest universe and $\rho\subseteq\C\lst W$ is a set of
elements with $w^2-w\in\rho$ for every $w\in W$.

\begin{definition}\label{def:cone}
Let $t\in\{0,1\}$, the \emph{trace mode} if $t=1$, and let $S$ be a subfield of $\R$.
A \emph{generator} for $(\rho,t)$ is an element of $\C\lst W$ of one of the forms
\[
\bar b^*\bar b,\qquad z+z^*\ \text{ with }z=i^u\,s\,r\,s',\qquad
z+z^*\ \text{ with }z=i^u(ss'-s's)\ \text{ (only if $t=1$)},
\]
where $b$ is a phase list, $u\in\N$, $s,s'$ are words and $r\in\rho$. The \emph{cone}
$\mathcal C_S(\rho,t)$ is the set of finite sums $\sum_j\lambda_jx_j$ with $\lambda_j\in S$,
$\lambda_j\ge0$ and generators $x_j$. For $x\in\C\lst W$ let
$\nrm x_1=\sum_s(\abs{\Re x_s}+\abs{\Im x_s})$. A subset $\mathcal C$ of a complex algebra
with involution $\mathcal D$ is an \emph{Archimedean cone} if its elements are self-adjoint,
$0,1\in\mathcal C$, $\mathcal C$ is closed under sums and under multiplication by nonnegative reals,
for every self-adjoint $h\in\mathcal D$ there is $r\in\R$ with $r1-h\in\mathcal C$, and $r1\in\mathcal C$
for $r\in\R$ implies $r\ge0$.
\end{definition}

\begin{lemma}\label{lem:states}
Let $t\in\{0,1\}$ and let $S$ be a subfield of $\R$.
\begin{enumerate}[label=(\alph*)]
\item For every word $s$, $1-s^*s\in\mathcal C_S(\rho,t)$. For every self-adjoint
$x\in\C\lst W$ whose coefficients have real and imaginary parts in $S$, both
$\nrm x_11+x$ and $\nrm x_11-x$ lie in $\mathcal C_S(\rho,t)$.
\item If there is a unital $*$-homomorphism $\chi\colon\C\lst W\to\C$ that vanishes on $\rho$, then
$\mathcal C_\R(\rho,t)$ is an Archimedean cone.
\item Let $\mathcal C$ be an Archimedean cone in a complex algebra with involution $\mathcal D$ and
$f\in\mathcal D$ a self-adjoint element with $f\notin\mathcal C$. Then there is a complex linear
map $\phi\colon\mathcal D\to\C$ with $\phi(1)=1$, $\phi(x)\ge0$ for $x\in\mathcal C$, $\phi(f)\le0$
and $\phi(a^*)=\overline{\phi(a)}$ for all $a$.
\item Let $\phi\colon\C\lst W\to\C$ be complex linear with $\phi(x)\ge0$ for
$x\in\mathcal C_\R(\rho,t)$ and $\phi(a^*)=\overline{\phi(a)}$ for all $a$. Then
$\phi(arb)=0$ for $r\in\rho$ and all $a,b$, and $\phi(b^*b)\ge0$ for all $b$, and there are a
Hilbert space $H\in\mathcal U$, a unital $*$-homomorphism $\pi\colon\C\lst W\to\Bop H$ and a vector
$\xi\in H$ with $\lst{\xi,\pi(a)\xi}=\phi(a)$ for all $a$, $\pi(r)=0$ for all $r\in\rho$ and
$\overline{\pi(\C\lst W)\xi}=H$.
\item For this cyclic representation, let $t=1$ and $\phi(1)=1$, and let $\mathcal T$ be the norm closure of
$\pi(\C\lst W)$ in $\Bop H$. Then $\mathcal T$ is a C*-algebra in $\mathcal U$, the map
$\tau(T)=\lst{\xi,T\xi}$ is a tracial state on $\mathcal T$ with $\tau(T^*T)=0$ only for $T=0$, and
$\mft(\mathcal T)$; and $\tau(\pi(a))=\phi(a)$ for all $a$.
\item Assume that every element of $\rho$ is the value of a phase list. Let
$x\in\mathcal C_\R(\rho,t)$ have coefficients with rational real and imaginary parts and let
$\varepsilon>0$ be rational. Then $x+\varepsilon1\in\mathcal C_\Q(\rho,t)$.
\end{enumerate}
\end{lemma}

\begin{proof}
We write $\mathcal C_S=\mathcal C_S(\rho,t)$. It contains $0$, it is closed under sums and under
multiplication by nonnegative elements of $S$, and it contains every generator; its elements are
self-adjoint, since generators are; and $1=\bar b^*\bar b$ for the phase list $b=\lst{(0,\varnothing)}$
lies in it.

(a) By induction on $s$. For the empty word $1-1=0$. For $s=wv$ with a letter $w$, let $b$ be the
phase list $\lst{(0,v),(2,wv)}$, of value $v-wv$. Then
$\bar b^*\bar b=v^*v-2v^*wv+v^*w^2v$, and $z=i^2\,v^*(w^2-w)v$ gives the generator
$z+z^*=-2v^*(w^2-w)v$, as $w^2-w\in\rho$ and $v^*$ is a word. Hence
\[
1-(wv)^*(wv)=(1-v^*v)+\bar b^*\bar b+(z+z^*),
\]
which lies in $\mathcal C_S$ by induction. Next, for a word $s$ and $u\in\N$, with
$b=\lst{(0,\varnothing),(u,s)}$ of value $1+i^us$ and $\overline{i^u}i^u=1$,
\[
2\cdot1+\bigl(i^us+(i^us)^*\bigr)=\bar b^*\bar b+(1-s^*s)\in\mathcal C_S .
\]
For $\lambda\in S$ this gives $2\abs\lambda1+\lambda(i^us+(i^us)^*)\in\mathcal C_S$: for
$\lambda\ge0$ multiply by $\lambda$, and for $\lambda<0$ multiply the case $u+2$ by $-\lambda$,
since $i^{u+2}=-i^u$. For a coefficient $z=\alpha+\beta i$ with $\alpha,\beta\in S$, adding the cases
$u=0$ with $\lambda=\alpha$ and $u=1$ with $\lambda=\beta$ gives
$2(\abs\alpha+\abs\beta)1+(zs+(zs)^*)\in\mathcal C_S$. Summing over the words of $x$ gives
$2\nrm x_11+(x+x^*)\in\mathcal C_S$, and applying this to $-x$ gives $2\nrm x_11-(x+x^*)\in
\mathcal C_S$. For self-adjoint $x$ multiply by $\frac12\in S$.

(b) Closure properties hold as noted, and for self-adjoint $h$ the number $r=\nrm h_1$ has
$r1-h\in\mathcal C_\R$ by (a). If $\chi$ is a unital $*$-homomorphism to $\C$ vanishing on $\rho$,
then $\chi(\bar b^*\bar b)=\abs{\chi(\bar b)}^2\ge0$, $\chi$ vanishes on $i^usrs'+(i^usrs')^*$, and
$\chi(ss'-s's)=0$ because $\C$ is commutative; so $\chi\ge0$ on $\mathcal C_\R$, and $r1\in\mathcal C_\R$
gives $r=\chi(r1)\ge0$.

(c) For $a\in\mathcal D$ let $a_h=\frac12(a+a^*)$ and
$p(a)=\inf\{r\in\R:r1-a_h\in\mathcal C\}$. The set is nonempty by the Archimedean property and
bounded below: if $r1-a_h$ and $r'1-(-a)_h$ lie in $\mathcal C$, their sum $(r+r')1$ does, so
$r\ge-r'$. Since $(a+b)_h=a_h+b_h$ and $\mathcal C$ is closed under sums, $p(a+b)\le p(a)+p(b)$;
since $(\lambda a)_h=\lambda a_h$, $p(\lambda a)=\lambda p(a)$ for real $\lambda>0$; and $p(0)=0$, as
$r1\in\mathcal C$ for $r\ge0$ and $r1\in\mathcal C$ implies $r\ge0$. Also $p(a)$ depends only on
$a_h$; $p(-x)\le0$ for $x\in\mathcal C$; $p(1)\le1$ and $p(-1)\le-1$; and $p(-f)\ge0$, because
$r1+f\in\mathcal C$ with $r<0$ would give $f=(r1+f)+(-r)1\in\mathcal C$.

On the real line through $-f$ (note $-f\ne0$, as $0\in\mathcal C$) define $\ell(\lambda(-f))=
\lambda p(-f)$. Then $\ell\le p$ there: for $\lambda>0$ by homogeneity, for $\lambda=0$ trivially,
and for $\lambda<0$ because $\lambda p(-f)\le-\lambda p(f)=p(\lambda(-f))$, which follows from
$0=p(0)\le p(-f)+p(f)$. By the Hahn--Banach theorem for sublinear functionals on the real vector
space $\mathcal D$, $\ell$ extends to a real linear $g\colon\mathcal D\to\R$ with $g\le p$. For
$x\in\mathcal C$, $-g(x)=g(-x)\le p(-x)\le0$. Further $g(1)\le p(1)\le1$ and $-g(1)=g(-1)\le-1$, so
$g(1)=1$; and $g(f)=-p(-f)\le0$. As $(a-a^*)_h=0=(a^*-a)_h$, we get $g(a-a^*)\le0$ and
$g(a^*-a)\le0$, so $g(a^*)=g(a)$; for self-adjoint $x$ this gives $g(ix)=0$, since $(ix)^*=-ix$.
Let $\phi(a)=g(a)-i\,g(ia)$. This is complex linear, $\phi(x)=g(x)$ for self-adjoint $x$ (so
$\phi(1)=1$, $\phi\ge0$ on $\mathcal C$ and $\phi(f)\le0$), and $g(ia^*)=-g(ia)$ gives
$\phi(a^*)=\overline{\phi(a)}$.

(d) Let $r\in\rho$ and let $s,s'$ be words; put $\omega=\phi(srs')$. For $u=0,1,2,3$ the generator
$z+z^*$ with $z=i^usrs'$ gives $0\le\phi(z+z^*)=2\Re(i^u\omega)$, by
$\phi(z^*)=\overline{\phi(z)}$. The cases $u=0,2$ give $\Re\omega=0$ and the cases $u=1,3$ give
$\Im\omega=0$, so $\omega=0$, and $\phi(arb)=0$ follows by linearity in $a$ and in $b$.

Positivity on squares. The value $\phi(b^*b)$ is real by $\phi(z^*)=\overline{\phi(z)}$. Write
$b=\sum_{s\in F}\beta_ss$ over the finite set $F$ of its words and, for $\gamma\in\C^F$,
$e(\gamma)=\sum_{s\in F}\gamma_ss$; the map $\gamma\mapsto\Re\phi(e(\gamma)^*e(\gamma))$ is
continuous on $\C^F$. Rounding the real and imaginary parts of $(N+1)\beta_s$ down to integers and
dividing by $N+1$ gives $\gamma^N\in\C^F$ with $\gamma^N\to\beta$ and
$e(\gamma^N)=(N+1)^{-1}\bar b_N$ for a phase list $b_N$ (an integer multiple $k\,i^us$ is the value
of $\abs k$ copies of $(u,s)$ if $k\ge0$ and of $(u+2,s)$ if $k<0$), so
$\phi(e(\gamma^N)^*e(\gamma^N))=(N+1)^{-2}\phi(\bar b_N^*\bar b_N)\ge0$, and the limit gives
$\phi(b^*b)\ge0$.

Bounds. For a letter $w$ and $y\in\C\lst W$,
$y^*y=(wy)^*(wy)+((1-w)y)^*((1-w)y)-2\,y^*(w^2-w)y$, where $\phi$ kills the last term by the first
claim and is nonnegative on the middle one; so $\Re\phi((sb)^*(sb))\le\Re\phi(b^*b)$ for every word
$s$, by induction on $s$. With the identity
$((a_1+a_2)b)^*((a_1+a_2)b)+((a_1-a_2)b)^*((a_1-a_2)b)=2(a_1b)^*(a_1b)+2(a_2b)^*(a_2b)$, induction on
the number of words of $a$ gives for every $a$ a constant $\kappa_a\ge0$ with
$\Re\phi((ab)^*(ab))\le\kappa_a\Re\phi(b^*b)$ for all $b$ ($\kappa_a=\abs\lambda^2$ for $a=\lambda s$,
and $2(\kappa_1+\kappa_2)$ for a sum).

GNS construction. On $\C\lst W$ the form $\lst{a,b}=\phi(a^*b)$ is a positive semidefinite
Hermitian form, hence defines a seminormed inner product space; let $H$ be its completion, which is
a Hilbert space (null vectors are identified), taken in $\mathcal U$ by lifting the underlying set.
Left multiplication by $a$ is bounded by $\kappa_a^{1/2}$ and extends to $\pi(a)\in\Bop H$. The map
$\pi$ is unital, additive, multiplicative and complex linear on the dense image of $\C\lst W$ and
hence everywhere, and $\lst{x,\pi(a^*)y}=\phi(x^*a^*y)=\lst{\pi(a)x,y}$ on that image gives
$\pi(a^*)=\pi(a)^*$. Let $\xi$ be the image of $1$; then $\lst{\xi,\pi(a)\xi}=\phi(a)$, and $\pi(a)\xi$ is the image of
$a$, so $\pi(\C\lst W)\xi$ is the dense image of $\C\lst W$ in $H$. For $r\in\rho$
and $y\in\C\lst W$, $\nrm{\pi(r)y}^2=\Re\phi(y^*r^*\,r\,y)=0$ by the first claim with $a=y^*r^*$ and
$b=y$; so $\pi(r)$ vanishes on a dense subspace and $\pi(r)=0$.

(e) Let $t=1$. The generators $z+z^*$ with $z=i^u(ss'-s's)$, $u=0,1,2,3$, give as in (d)
$\phi(ss'-s's)=0$ for all words, hence $\phi(ab)=\phi(ba)$ for all $a,b$. The closure $\mathcal T$
of the $*$-subalgebra $\pi(\C\lst W)$ is a closed $*$-subalgebra of $\Bop H$, hence a C*-algebra
in $\mathcal U$. The map $\tau(T)=\lst{\xi,T\xi}$ is complex linear, $\tau(\pi(a))=\phi(a)$, so
$\tau(1)=\phi(1)=1$ and $\mathcal T$ is nonzero, and $\tau(T^*T)=\nrm{T\xi}^2\ge0$. The function
$(X,Y)\mapsto\lst{\xi,XY\xi}-\lst{\xi,YX\xi}$ is continuous and vanishes on
$\pi(\C\lst W)\times\pi(\C\lst W)$, hence on $\mathcal T\times\mathcal T$; so $\tau$ is tracial. Let
$T\in\mathcal T$ with $\tau(T^*T)=0$. Then $T\xi=0$, and $\tau(TT^*)=\tau(T^*T)=0$ gives
$T^*\xi=0$. For $b\in\C\lst W$ put $T'=T\pi(b)\in\mathcal T$; then
$\nrm{T'\xi}^2=\tau(T'^*T')=\tau(T'T'^*)=\nrm{\pi(b)^*T^*\xi}^2=0$. So $T$ vanishes on the vectors
$\pi(b)\xi$, which form the dense image of $\C\lst W$ in $H$, and $T=0$. Hence $\tau$ is a faithful
tracial state and $\mft(\mathcal T)$.

(f) First, for every $\eta>0$ there is $y\in\mathcal C_\Q$ with $\nrm{x-y}_1\le\eta$: writing
$x=\sum_{j=1}^J\lambda_jx_j$, by induction on $J$ choose $y'$ for the last $J-1$ terms with error
$\eta/2$, and a rational $\lambda'_1$ with $\lambda_1<\lambda'_1<\lambda_1+\eta/(2(\nrm{x_1}_1+1))$;
then $y=\lambda'_1x_1+y'$ has error at most $\abs{\lambda'_1-\lambda_1}\nrm{x_1}_1+\eta/2\le\eta$, by
the triangle inequality and $\nrm{\lambda z}_1=\abs\lambda\nrm z_1$ for real $\lambda$. Take
$\eta=\varepsilon$. The generators are values of phase lists, because the elements of $\rho$ are,
so their coefficients have integer real and imaginary parts, and $y$ has rational ones; hence so has
the self-adjoint element $x-y$, and $\nrm{x-y}_1$ is rational. Now
\[
x+\varepsilon1=y+\bigl(\nrm{x-y}_11+(x-y)\bigr)+\bigl(\varepsilon-\nrm{x-y}_1\bigr)1,
\]
where the second term lies in $\mathcal C_\Q$ by (a) and the third is a nonnegative rational
multiple of $1$.
\end{proof}

\subsection{Certificates and the \texorpdfstring{$\PiTwo$}{Pi02} bounds}

For the rest of this section $W$ is the set of letters of the finite presentation above and $c=(n,\ell)$
is a code. For letters $g,g'$ let $\kappa(g,g')$ be the phase list
$\lst{(0,gg'),(2,g'g)}$, of value $\comm g{g'}$, and for $h\in\N$ let $\beta(h,g,g')$ be the phase
list $\lst{(0,\varnothing)}$ followed by the list obtained from $h$ repetitions of the product of
the adjoint list of $\kappa(g,g')$ with $\kappa(g,g')$ by adding $2$ to every phase; its value is
$1-h\,\comm g{g'}^*\comm g{g'}$.

\begin{definition}\label{def:certificate}
A \emph{term} is one of: a phase list $b$ (a \emph{square term}); a quadruple $(u,s,d,s')$ of a
number $u$, words $s,s'$ and a relation descriptor $d$ (a \emph{relation term}); a triple $(u,s,s')$
of a number and two words (a \emph{commutator term}). For $o,t\in\{0,1\}$ a term is \emph{valid} if
it is a square term, or a relation term whose descriptor is valid for $o$, or a commutator term and
$t=1$. The \emph{polynomial} of a term is the phase list of value $\bar b^*\bar b$ for a square
term, of value $z+z^*$ with $z=i^u\,s\,\bar\rho_d\,s'$ for a relation term, where $\bar\rho_d$ is the
relation polynomial of $d$, and of value $z+z^*$ with $z=i^u(ss'-s's)$ for a commutator term, each
built from the given lists by the operations on phase lists. A \emph{certificate} is a pair
$(N,\lst{(m_1,T_1),\dots,(m_J,T_J)})$ of a number $N$ and a list of numbers $m_j$ and terms $T_j$.
For $o,t\in\{0,1\}$, $h\in\N$ and letters $g,g'$ it is a \emph{certificate for $(o,t,h,g,g')$} if
$N\ge1$, every $T_j$ is valid for $o,t$, and
\[
N\bigl(1-h\,\comm g{g'}^*\comm g{g'}\bigr)=\sum_{j=1}^Jm_j\,\bar T_j,
\]
where $\bar T_j$ is the value of the polynomial of $T_j$; that is, the value of $N$ repetitions of
$\beta(h,g,g')$ equals the value of the concatenation of $m_j$ repetitions of the polynomials of
the $T_j$.
\end{definition}

\begin{proposition}\label{prop:pitwo}
Let $c=(n,\ell)$ be a code and $o\in\{0,1\}$.
\begin{enumerate}[label=(\alph*)]
\item If $n>0$, then $\Gad{\mcs}o{\Ac c}$ holds if and only if for every $h\ge1$ and all valid
letters $g,g'$ there is a certificate for $(o,0,h,g,g')$.
\item If $n>0$, then $\Gad{\mft}o{\Ac c}$ holds if and only if for every $h\ge1$ and all valid
letters $g,g'$ there is a certificate for $(o,1,h,g,g')$.
\item For each $o$ the predicates $\Pc{\mcs}o$, $\Pc{\mqc}o$ and $\Pc{\mft}o$ on $\Code$ are in
$\PiTwo$.
\end{enumerate}
\end{proposition}

\begin{proof}
Let $\rho=\rho_c^o$. It contains $g^2-g$ for every letter $g$ and consists of values of phase lists.
The valid terms for $(o,t)$ have as values exactly the generators for $(\rho,t)$ of
\cref{def:cone}: a square term gives $\bar b^*\bar b$, a relation term with valid descriptor gives
the symmetrised relation term of its relation polynomial, a commutator term the symmetrised
commutator; conversely every generator is of one of these forms.

(a) Suppose that for all $h\ge1$ and valid $g,g'$ certificates for $(o,0,h,g,g')$ exist. Let
$\Alg\in\mathcal U$ be a C*-algebra and $p\colon P_c\qto o\Ac c$ in $\Alg$, let $x,y\in\Dom{P_c}$,
$a,b\in\nset n$, and put $g=(\check x,a)$, $g'=(\check y,b)$, valid letters. By the
presentation above, $\psi=\psi_p$ vanishes on $\rho$ and $C=\psi(\comm g{g'})=
p_{x,a}p_{y,b}-p_{y,b}p_{x,a}$. Let $h\ge1$ and take a certificate. In the order of self-adjoint
elements of $\Alg$, $\psi$ maps every valid term with $t=0$ to an element $\ge0$: a square term to
$\psi(\bar b)^*\psi(\bar b)$, a relation term to $0$. Hence
$N(1-hC^*C)=\sum_jm_j\psi(\bar T_j)\ge0$, that is $0\le NhC^*C\le N\cdot1$, so
$Nh\nrm{C^*C}\le N\nrm1\le N$ and $\nrm C^2=\nrm{C^*C}\le1/h$. As $h$ is arbitrary, $C=0$. Thus every
quantum homomorphism from the test power is classical, and \cref{prop:testpower} gives
$\Gad{\mcs}o{\Ac c}$.

Conversely suppose $\Gad{\mcs}o{\Ac c}$; by \cref{prop:testpower} every quantum homomorphism
$P_c\qto o\Ac c$ in every C*-algebra in $\mathcal U$ is classical. Let $h\ge1$ and let $g,g'$ be
valid. As $n>0$, the family $\chi_{x,a}=\ind{x(0,0)=a}$ in $\C$ is a quantum homomorphism
$P_c\qto o\Ac c$: its rows sum to $1$, a forbidden product contains the factor at a position $i$
with $t_i(0,0)\ne s_i$, which is $0$, and $\C$ is commutative. By the presentation above the
$*$-homomorphism $\psi_\chi$ vanishes on $\rho$, so by \cref{lem:states}(b) the cone
$\mathcal C_\R=\mathcal C_\R(\rho,0)$ is Archimedean. Let $C=\comm g{g'}$, $\varepsilon=1/(2h)$ and
$f=h^{-1}1-C^*C$. We claim $f-\varepsilon1\in\mathcal C_\R$. Otherwise, since $f-\varepsilon1$ is
self-adjoint, \cref{lem:states}(c) gives $\phi$ with $\phi(1)=1$, $\phi\ge0$ on $\mathcal C_\R$,
$\phi(f-\varepsilon1)\le0$ and $\phi(a^*)=\overline{\phi(a)}$, and \cref{lem:states}(d) gives $H$,
$\pi\colon\C\lst W\to\Bop H$ and $\xi$. By the presentation above, $q=(\pi(\check x,a))$ is a
quantum homomorphism in the C*-algebra $\Bop H\in\mathcal U$, which is nonzero since
$\lst{\xi,\xi}=\phi(1)=1$; hence $q$ is classical. Since
$\check{\hat l}=l$ for element codes, $\pi(g)$ and $\pi(g')$ are entries of $q$, so $\pi(C)=0$ and
$\phi(C^*C)=\lst{\xi,\pi(C^*C)\xi}=0$. Then $\phi(f-\varepsilon1)=1/h-1/(2h)>0$, a contradiction.

The element $f-\varepsilon1$ is the value of $(h^{-1}-\varepsilon)$ times the phase list of $1$
minus a phase list, so its coefficients have rational real and imaginary parts, and
\cref{lem:states}(f) with the rational $\varepsilon$ gives $f\in\mathcal C_\Q$. Write
$f=\sum_j\lambda_jx_j$ with nonnegative rationals $\lambda_j=k_j/l_j$ and generators $x_j=\bar T_j$
for valid terms $T_j$. Clearing denominators one weight at a time, there are $N\ge1$ and numbers
$m'_j$ with $Nf=\sum_jm'_j\bar T_j$: if $Nf'=\sum m'_j\bar T_j$ for the first terms, then
$Nl(f'+(k/l)x)=\sum lm'_j\bar T_j+kN\,x$. Multiplying by $h$, $N(1-hC^*C)=Nhf=\sum_j(hm'_j)\bar T_j$,
so $(N,\lst{(hm'_j,T_j)})$ is a certificate for $(o,0,h,g,g')$.

(b) Suppose certificates for $(o,1,h,g,g')$ exist, and let $\Alg\in\mathcal U$ with $\mft(\Alg)$,
with faithful tracial state $\tau$, and $p\colon P_c\qto o\Ac c$ in $\Alg$, with $\psi$, $g$, $g'$
and $C$ as in (a). Now $\tau\circ\psi$ is nonnegative on every valid term: on squares because $\tau$
is positive, on relation terms because $\psi$ kills them, and on commutator terms because $\tau$ of
a commutator is $0$, so that $\tau(z+z^*)=0$ for $z=i^u(ss'-s's)$ mapped by $\psi$. Hence
$\tau(N(1-hC^*C))\ge0$, so $\Re\tau(C^*C)\le1/h$ for every $h\ge1$, and $\tau(C^*C)=0$. By
faithfulness $C=0$, and \cref{prop:testpower} gives $\Gad{\mft}o{\Ac c}$. Conversely suppose
$\Gad{\mft}o{\Ac c}$; by \cref{prop:testpower} every quantum homomorphism $P_c\qto o\Ac c$ in an
algebra $\Alg\in\mathcal U$ with $\mft(\Alg)$ is classical. Repeat the argument of (a) with the cone
$\mathcal C_\R(\rho,1)$, which is Archimedean by the same $\chi$, and with the algebra $\mathcal T$ of
\cref{lem:states}(e), which satisfies $\mft(\mathcal T)$; the restricted homomorphism
$\pi\colon\C\lst W\to\mathcal T$ kills $\rho$, the family $(\pi(\check x,a))$ is classical, so
$\phi(C^*C)=\tau(\pi(C^*C))=0$ and the same contradiction arises. Rational slack and clearing
denominators are as in (a).

(c) For $n=0$ the carrier of $\Ac c$ is empty, every quantum homomorphism from the test power is
the empty family and classical, and \cref{prop:testpower} gives $\Gad Qo{\Ac c}$ for
$Q=\mcs,\mft$. Fix bijective primitive recursive encodings of the triples $(h,g,g')$ and of the
certificates by natural numbers, and for $t\in\{0,1\}$ let $\theta_t(c,k,k')=1$ if and only if
$n=0$, or the triple $(h,g,g')$ coded by $k$ has $g$ or $g'$ invalid, or the certificate coded by
$k'$ is a certificate for $(o,t,h+1,g,g')$. Whether a certificate is one for given data is decided
by checking $N\ge1$, the validity of each term, and $\cn{Eqv}$ of the two phase lists of
\cref{def:certificate}; by the primitive recursiveness of $\cn{Eqv}$, of validity and of the
operations on phase lists, $\theta_t$ is primitive recursive, hence computable. By construction and
(a), for every code $c$, $\Gad{\mcs}o{\Ac c}$ holds if and only if
$\forall k\,\exists k'\,\theta_0(c,k,k')=1$, and by (b), $\Gad{\mft}o{\Ac c}$ holds if and only if
$\forall k\,\exists k'\,\theta_1(c,k,k')=1$; for $n=0$ both sides hold. So $\Pc{\mcs}o$ and
$\Pc{\mft}o$ are in $\PiTwo$. Finally $\Gad{\mqc}o{\Ac c}$ is equivalent to $\Gad{\mcs}o{\Ac c}$ by
\cref{prop:testpower-b}(iii), so $\Pc{\mqc}o$ is in $\PiTwo$ with the same test $\theta_0$.
\end{proof}

\section{A single certificate and the upper bounds for \texorpdfstring{$\mqa$}{qa} and \texorpdfstring{$\mq$}{q}}\label{sec:upper}

This section proves the upper bounds of \cref{thm:complexity} that go beyond the $\PiTwo$ bounds of
\cref{prop:pitwo}. \Cref{prop:single-cert} shows that oracular $\mcs$-gadget existence, and ordinary
$\mcs$-gadget existence together with $\Ttwo$, are recursively enumerable: a single finite object,
a list of word identities for the commutators together with the certificates of
\cref{def:certificate} at one level, certifies a gadget, and the norm gap of \cref{thm:gap}
guarantees that such an object exists. \Cref{prop:pithree} places $\Pc{\mqa}o$ in $\PiThree$ by a
finite test on Gaussian integer matrices, and a finite test on polynomial matrices modulo a
polynomial with a sign change places $\Pc{\mq}o$ in $\coRE$. The proof of \cref{thm:complexity} in
\cref{sec:rehard} combines these bounds with the hardness results of \cref{sec:corehard,sec:rehard}.

Throughout, $c$ is a code with size $n$, and we use the notation of the finite presentation in
\cref{sec:positivity}: letters $g=(l,a)$, valid letters, the list $\Gamma_c$ of valid letters,
relation descriptors $d$ and their validity in the framework $o$. We write $X=P_c$ for the test
power, $\epsilon(x)=\check x$ for the code of $x\in\Dom X$, $\mathcal W=\C\lst W$ for the free
algebra on the self-adjoint letters, $w(s)\in\mathcal W$ for the word of a list $s$ of letters, and
$\rho_d$ for the phase list of the relation polynomial of $d$; a phase list
$\lst{(u_0,s_0),\dots,(u_{k-1},s_{k-1})}$ has the value $\sum_{t<k}i^{u_t}w(s_t)$. For letters $g,g'$
the commutator $\comm g{g'}$ is the element $w(g)w(g')-w(g')w(g)$ of $\mathcal W$; it is the value of
the phase list $\lst{(0,\lst{g,g'}),(2,\lst{g',g})}$. For a quantum homomorphism
$p\colon\Pow{\Ac c}{\nset n\times\nset n}\qto o\Ac c$ in a C*-algebra $\Alg$ we write
$\psi_p\colon\mathcal W\to\Alg$ for the unital $*$-homomorphism given by the universal property of the
presentation (\cref{sec:positivity}), which sends each valid letter to the corresponding entry of
$p$, each other letter to $0$, and the polynomial of every valid descriptor to $0$.

\subsection{A single finite certificate}

\begin{definition}\label{def:enumtest}
Let $c$ be a code of size $n$ and $o\in\{0,1\}$.
\begin{enumerate}[label=(\roman*)]
\item An \emph{extended descriptor} is a relation descriptor $d$, an \emph{orthogonality
descriptor} $(l,a,b)$ of a list $l$ of natural numbers and $a,b\in\N$, or a \emph{reversed
forbidden descriptor} $(R,t,s)$ with the data of a forbidden descriptor. A relation descriptor is
valid if it is valid in the framework $o$; an orthogonality descriptor is valid if $l$ is an
element code and $a,b<n$ with $a\ne b$; a reversed forbidden descriptor is valid under the
conditions under which the forbidden descriptor $\cn{forbid}(R,t,s)$ is valid. Its polynomial is
the relation polynomial $\bar\rho_d$ for a relation descriptor, the word $(l,a)(l,b)$ for an
orthogonality descriptor, and for a reversed forbidden descriptor the word
$(t_{k-1},s_{k-1})\cdots(t_1,s_1)(t_0,s_0)$ with $k=\min(\card t,\card s)$, the reverse of the word of $\cn{forbid}(R,t,s)$.
\item A \emph{term in the square of the commutator ideal} is a tuple
$(u,s,(g_1,g_2),s',(g_3,g_4),s'')$ of $u\in\N$, lists $s,s',s''$ of letters and letters
$g_1,\dots,g_4$; its value is $i^u\,w(s)\comm{g_1}{g_2}w(s')\comm{g_3}{g_4}w(s'')$, and it is valid
if $g_1,\dots,g_4$ are valid. An \emph{ideal term} is a tuple $(u,s,d,s')$ of $u\in\N$, lists $s,s'$
of letters and an extended descriptor $d$; its value is $i^u\,w(s)\,\rho\,w(s')$ with $\rho$ the
polynomial of $d$, and it is valid if $d$ is valid. A \emph{witness} is a finite list $\Xi$ of terms
of these two kinds; its value is the sum of the values of its terms. An element $x\in\mathcal W$ is
a \emph{witness value} if some witness whose terms are all valid has the value $x$.
\item An \emph{enumeration datum} is a triple $D=(h,\mathcal L,\mathcal C)$ of $h\in\N$, a list
$\mathcal L$ of triples $(g,g',\Xi)$ of two letters and a witness, and a list $\mathcal C$ of triples
$(g,g',\mathit{cert})$ of two letters and a certificate. The \emph{enumeration test}
$T_c^o(D)\in\{0,1\}$ is $1$ if and only if $n=0$, or for all valid letters $g$ and $g'$ there are an
element $(g,g',\Xi)$ of $\mathcal L$ such that all terms of $\Xi$ are valid, $\comm g{g'}$ equals the
value of $\Xi$ and $\card\Xi^2<h$, and an element $(g,g',\mathit{cert})$ of $\mathcal C$ such that
$\mathit{cert}$ is a certificate for $(o,0,h,g,g')$ (\cref{def:certificate}).
\end{enumerate}
\end{definition}

The equality of $\comm g{g'}$ and the value of $\Xi$ is an identity in the free algebra $\mathcal W$; the
test decides it by comparing, for every word, the numbers of occurrences of the four phases in the
two phase lists with the map $\cn{Eqv}$ of \cref{sec:positivity}, so that $T_c^o$ is a primitive
recursive function of $c$ and $D$.

\begin{proposition}\label{prop:single-cert}
Let $o\in\{0,1\}$ and let $c$ be a code.
\begin{enumerate}[label=(\roman*)]
\item If $T_c^o(D)=1$ for some enumeration datum $D$, then $\Gad{\mcs}o{\Ac c}$.
\item If $\Gad{\mcs}o{\Ac c}$, and every relation of $\Ac c$ has arity at most $2$ in case $o=0$,
then $T_c^o(D)=1$ for some enumeration datum $D$.
\item The predicate $\Pc{\mcs}1$ on $\Code$ is in $\RE$.
\item The predicate $c\mapsto\Ttwo(c)\wedge\Pc{\mcs}0(c)$ on $\Code$ is in $\RE$.
\end{enumerate}
\end{proposition}

\begin{proof}
Write $X=\Pow{\Ac c}{\nset n\times\nset n}$ for the test power and $\Gamma$ for the finite set of
valid letters.

(i) If $n=0$, every quantum homomorphism $X\qto o\Ac c$ is classical, as $\Ac c$ has no elements,
and \cref{prop:testpower} gives $\Gad{\mcs}o{\Ac c}$. Let $n>0$. By \cref{prop:testpower} it suffices
to show that every quantum homomorphism $p\colon X\qto o\Ac c$ in a nonzero C*-algebra $\Alg$ is
classical. Put $\psi=\psi_p$. Every letter is sent to a projection or to $0$, so
$\nrm{\psi(w(s))}\le1$ for every list $s$ of letters, by induction on $s$ and $\nrm{1}\le1$. The
polynomial of every valid extended descriptor is sent to $0$: for a relation descriptor this is
the presentation of \cref{sec:positivity}; for an orthogonality descriptor $(l,a,b)$ it is the
orthogonality $p_{x,a}p_{x,b}=0$ of distinct entries of a row, \eqref{eq:meas-orth}; for a reversed forbidden
descriptor the value of its polynomial is the adjoint of the value of the polynomial of the
corresponding forbidden descriptor, since the generators are self-adjoint, and the latter is sent to
$0$. Let $b\ge0$ be such that $\nrm{\psi(\comm g{g'})}\le b$ for all $g,g'\in\Gamma$. The value of a
valid term in the square of the commutator ideal is sent to an element of norm at most $1\cdot b\cdot1\cdot b\cdot1=b^2$, as
$\abs{i^u}=1$, and the value of a valid ideal term to $0$; hence the value of a witness $\Xi$ whose
terms are valid is sent to an element of norm at most $\card\Xi\,b^2$.

The set $\Gamma\times\Gamma$ is finite and nonempty, since $n>0$ and the constant element $0$ of $X$
with the output $0$ gives a valid letter. Choose $(g,g')\in\Gamma\times\Gamma$ for which
$\nrm{\psi(\comm g{g'})}$ is largest and let $b$ be this norm, so that the preceding paragraph
applies to $b$. Let $D=(h,\mathcal L,\mathcal C)$ with $T_c^o(D)=1$, and take $(g,g',\Xi)$ in
$\mathcal L$ and $(g,g',\mathit{cert})$ in $\mathcal C$ as in \cref{def:enumtest}. Since $\comm g{g'}$
is the value of $\Xi$, we get $b\le Mb^2$ with $M=\card\Xi$. Since $M^2<h$, we have $h\ge1$, and the
certificate gives $b^2\le1/h$: by \cref{def:certificate} $k(1-h\comm g{g'}^*\comm g{g'})$
with $k\ge1$ is a sum of natural multiples of generators of the cone of
\cref{def:cone}, each of which $\psi$ sends to a positive element, by the form $y^*y$ of the
generators and since the relation terms are sent to $0$; hence $kh\,\psi(\comm g{g'})^*\psi(\comm
g{g'})\le k$ in $\Alg$ and $b^2=\nrm{\psi(\comm g{g'})^*\psi(\comm g{g'})}\le1/h$, as in the proof of
\cref{prop:pitwo}. Now $b=0$: otherwise $b\le Mb^2$ gives $1\le Mb$, hence $1\le M^2b^2\le M^2/h<1$.
Thus $\psi(\comm g{g'})=0$ for all valid $g,g'$. For $x,y\in\Dom X$ and $a,b'\in\nset n$ the letters
$(\epsilon(x),a)$ and $(\epsilon(y),b')$, with $\epsilon$ the list code of elements of $X$, are
valid and are sent to $p_{x,a}$ and $p_{y,b'}$, so $p_{x,a}p_{y,b'}=p_{y,b'}p_{x,a}$ and $p$ is
classical.

(ii) If $n=0$ the datum $(0,\lst{},\lst{})$ passes the test. Let $n>0$. By \cref{prop:testpower},
every quantum homomorphism $p\colon X\qto o\Ac c$ in a C*-algebra is classical, so $\maxc p=0$ and
$\maxc p\le1\cdot\maxc p^2$ for all of them. By the hypothesis on the arities, \cref{thm:gap} applies
to $X$ and $\Ac c$: its second equivalence, with the constant $1$, shows that no two homomorphisms
$X\to\Ac c$ split, and its first equivalence gives $L=\Lsq L$ for $L=\Lid oX{\Ac c}$.

We show that $\comm g{g'}$ is a witness value for all $g,g'\in\Gamma$. Let $\Z\lst g$ be the
free $\Z$-algebra on the symbols $\gen xa$, $x\in\Dom X$, $a\in\nset n$, let
$\pi\colon\Z\lst g\to\DAlg oX{\Ac c}$ be the quotient map and $\tau\colon\Z\lst g\to\mathcal W$
the ring homomorphism with $\tau(\gen xa)=w((\epsilon(x),a))$. Call $z\in\mathcal W$ an integral
combination if it is a sum of integer multiples of words. The set of witness values contains $0$
and is closed under sums (concatenate witnesses), under multiplication by $i^v$ (add $v$ to the
phase of every term), hence under negation ($i^2=-1$) and integer multiples, and under left and
right multiplication by words (prefix or suffix every term), hence by integral combinations. By
induction over $\Z\lst g$, $\tau(z)$ is an integral combination for every $z$.

First, every element $z$ of the two-sided ideal $I$ of $\Z\lst g$ generated by the
differences of the two sides of the defining relations (i) to (v) of \cref{def:dalg} has a witness
value $\tau(z)$. For a generator this holds because $\tau$ sends each such difference to the
polynomial value of a valid extended descriptor, which is the value of the ideal term
$(0,\lst{},d,\lst{})$: idempotence to the descriptor of the letter, the row sum to the row
descriptor of $\epsilon(x)$, the orthogonality of $\gen xa$ and $\gen xb$ to the orthogonality
descriptor $(\epsilon(x),a,b)$, a forbidden product to the forbidden descriptor of the tuple
$(\epsilon(t_0),\epsilon(t_1),\dots)$ and $s$, a reversed forbidden product to the corresponding
reversed forbidden descriptor, and, for $o=1$, a co-occurrence commutation to the commutation
descriptor. Induction over the ideal, with the closure properties above, gives the claim. Second,
if $\pi(u)=\pi(v)$ then $u-v\in I$: the quotient map $\Z\lst g\to\Z\lst g/I$ identifies
the two sides of every defining relation, so it factors through $\pi$, and the factorisation sends
$\pi(u)=\pi(v)$ to the equality of the classes of $u$ and $v$. Hence, if $\pi(u)=\pi(v)$ and $\tau(v)$
is a witness value, so is $\tau(u)=\tau(u-v)+\tau(v)$.

Call $z\in\mathcal W$ a commutator combination if it is a finite sum of elements
$e\comm{g_1}{g_2}e'$ with $e,e'$ integral combinations and $g_1,g_2\in\Gamma$. By induction over the
ideal $L$, every $l\in L$ has the form $\pi(u)$ with $\tau(u)$ a commutator combination: for a
generator $\gen xa\gen yb-\gen yb\gen xa$ take its canonical lift, whose image under $\tau$ is
$\comm{(\epsilon(x),a)}{(\epsilon(y),b)}$; sums, negatives and products with arbitrary elements are
handled by lifting the other factor through the surjection $\pi$ and multiplying the outer
integral combinations. The product of two commutator combinations is a witness value: expanding,
each product $e_1\comm{g_1}{g_2}e_2e'_1\comm{g_3}{g_4}e'_2$ is $e_1\comm{g_1}{g_2}(e_2e'_1)
\comm{g_3}{g_4}e'_2$, and $x\comm{g_1}{g_2}y\comm{g_3}{g_4}z$ with $x,y,z$ integral combinations is
a witness value, by expanding $y$ into terms $(0,\lst{},(g_1,g_2),s,(g_3,g_4),\lst{})$ in the square of the
commutator ideal and
multiplying by $x$ and $z$. By induction over the ideal $\Lsq L$ it follows that every $m\in\Lsq L$
has the form $\pi(u)$ with $\tau(u)$ a witness value.

Let $g=(l,a)$ and $g'=(l',b)$ be valid and let $x,y\in\Dom X$ be the elements with codes $l$ and
$l'$. The element $\gen xa\gen yb-\gen yb\gen xa$ lies in $L=\Lsq L$, so it equals $\pi(v)$ with
$\tau(v)$ a witness value; its canonical lift $u$ has $\pi(u)=\pi(v)$, hence $\tau(u)=\comm g{g'}$
is a witness value.

Choose for every pair $q=(g,g')\in\Gamma\times\Gamma$ a witness $\Xi_q$ with valid terms and value
$\comm g{g'}$, and let $h=1+\sum_q\card{\Xi_q}^2$, the sum taken over the finite list of pairs of
valid letters. Then $\card{\Xi_q}^2<h$ for all $q$. By \cref{prop:pitwo}(a), as $n>0$,
$h\ge1$ and $\Gad{\mcs}o{\Ac c}$, there is for every $q=(g,g')$ a certificate $\mathit{cert}_q$ for
$(o,0,h,g,g')$.
The datum $(h,\lst{(q,\Xi_q)}_q,\lst{(q,\mathit{cert}_q)}_q)$ passes the test.

(iii), (iv) If $f\colon\Omega\times\N\to\{0,1\}$ is primitive recursive and $P(w)$ holds exactly when
$f(w,k)=1$ for some $k$, then $P$ is in $\RE$: the unbounded search for the least such $k$ is a
partial recursive function defined exactly on $P$. Enumeration data are coded by natural numbers,
every datum being the decoding of its own code. By (i) and (ii) with $o=1$, where the arity
hypothesis is void, $\Pc{\mcs}1(c)$ holds if and only if $T_c^1(D_k)=1$ for some $k$, $D_k$ the
datum decoded from $k$. By (i) and (ii) with $o=0$, $\Ttwo(c)\wedge\Pc{\mcs}0(c)$ holds if and only if,
for some $k$, the Boolean check that all declared arities of $c$ are at most $2$ and $T_c^0(D_k)$
both give $1$. Both functions are primitive recursive.
\end{proof}

\subsection{The quantifiers for \texorpdfstring{$\mqa$}{qa}}

For a family $Z=(Z_g)_g$ of elements of a complex algebra indexed by the letters and a phase list
$p=\lst{(u_t,s_t)}_{t<k}$ we write $p(Z)=\sum_{t<k}i^{u_t}\prod_{r}Z_{(s_t)_r}$, the products taken in
the order of the lists, and $\deg p=\sum_t\card{s_t}$. If $\psi$ is a unital $*$-homomorphism on
$\mathcal W$, then $\psi$ applied to the value of $p$ is $p((\psi(w(g)))_g)$.

The test for $\mqa$ works with matrices whose entries are Gaussian integers divided by a common
denominator. For $N\in\N$ a finite list $M$ of triples $(u,r,s)\in\N^3$, a \emph{matrix code}, has
the value $[M]_N=\sum_{(u,r,s)\in M}i^uE_{rs}\in\Mat N$, where $E_{rs}$ is the matrix unit if
$r,s<N$ and $0$ otherwise; every matrix with Gaussian integer entries is such a value, and products,
adjoints, multiplication by powers of $i$, integer multiples, powers and the real part of the trace
of values are computed from the codes by primitive recursive list operations and counts. A
\emph{level datum} is a quadruple $L=(N,D,j,\mathcal M)$ of $N,D,j\in\N$ and a list $\mathcal M$ of
matrix codes. For a letter $g$ let $M_g$ be the entry of $\mathcal M$ at the position of the first
occurrence of $g$ in $\Gamma_c$, the empty list if $g$ is not valid or that entry does not exist,
and put
\[
Z^L_g=\bigl([M_g]_N+[M_g]_N^*\bigr)/(2D)\in\Mat N,
\]
so that $Z^L_g=0$ if $D=0$. For $o\in\{0,1\}$, $h,m\in\N$ and letters $g_0,g_0'$, with $d_k$ the
relation descriptor with code $k$, the \emph{level test} $\Lambda_c^o(h,g_0,g_0',m,L)\in\{0,1\}$
computes from the codes, after multiplying by the powers of $2D$ that clear the denominators, the
integers $N(2D)^{2\deg p}\hs N{p(Z^L)}$ for $p=\rho_{d_k}$ with $k<m$ and $p=\comm{g_0}{g_0'}$, and
$\Re\Tr\bigl(((2DZ^L_g)^*(2DZ^L_g))^{2^{j+1}}\bigr)$ for the valid letters $g$, and is $1$
exactly when $N\ge1$, $D\ge1$, $g_0$ and $g_0'$ are valid, and these integers satisfy the
inequalities of \cref{prop:pithree}(i) multiplied by $N(2D)^{2\deg p}$ and by $(2D)^{2^{j+2}}$
respectively, the first only for the descriptors $d_k$ valid in the framework $o$.

\begin{proposition}\label{prop:pithree}
Let $o\in\{0,1\}$ and let $c$ be a code.
\begin{enumerate}[label=(\roman*)]
\item For $h,m\ge1$, letters $g_0,g_0'$ and a level datum $L=(N,D,j,\mathcal M)$,
$\Lambda_c^o(h,g_0,g_0',m,L)=1$ if and only if $N\ge1$, $D\ge1$, for every $k<m$ the descriptor
$d_k$ is not valid in the framework $o$ or $\hs N{\rho_{d_k}(Z^L)}\le1/m$, $g_0$ and $g_0'$ are
valid, $1/h\le\hs N{\comm{g_0}{g_0'}(Z^L)}$, and
\[
N^4\,\Re\Tr\bigl(((Z^L_g)^*Z^L_g)^{2^{j+1}}\bigr)\le h^{2^{j+2}}
\]
for every valid letter $g$.
\item The function $(c,(h,g_0,g_0'),m,L)\mapsto\Lambda_c^o(h,g_0,g_0',m,L)$ is primitive recursive.
\item $\Gad{\mqa}o{\Ac c}$ fails if and only if there are $h\in\N$ and letters $g_0,g_0'$ such that
for every $m\in\N$ there is a level datum $L$ with $\Lambda_c^o(h+1,g_0,g_0',m+1,L)=1$.
\item The predicate $\Pc{\mqa}o$ on $\Code$ is in $\PiThree$.
\end{enumerate}
\end{proposition}

\begin{proof}
(i) The value of a product code is the product of the values; adjoint codes, integer multiples and
phase shifts by $v$ have the values $[M]_N^*$, $k[M]_N$ and $i^v[M]_N$, and $\Re\Tr[M]_N$ is the
number of entries $(u,r,r)$ of $M$ with $r<N$ and $u\equiv0\pmod4$ minus the number of those with
$u\equiv2\pmod4$. Hence for $D\ge1$ the code of a phase list $p$ that the test builds from the
codes of the $[M_g]_N+[M_g]_N^*$ has the value $(2D)^{\deg p}p(Z^L)$, and the three comparisons of
the test are, after division by the positive numbers $N(2D)^{2\deg p}$ and $(2D)^{2^{j+2}}$, the
three inequalities of (i). If $N=0$ or $D=0$, both sides of (i) are false.

(ii) The test is a composition of list maps, concatenations, bounded iterations and comparisons
of natural numbers, and the position of a letter in $\Gamma_c$ and the decoding of $d_k$ are
primitive recursive; hence the level test is primitive recursive.

We use two estimates for $A\in\Mat N$. Both are immediate for $N=0$; assume $N\ge1$. First, if
$h\ge0$ and $N^4\Re\Tr((A^*A)^{2^{j+1}})\le h^{2^{j+2}}$, then $\nrm A\le h$. Indeed, let
$T=(A^*A)^{2^j}$. As $A^*A$ is self-adjoint, $\nrm T=\nrm{A^*A}^{2^j}=\nrm A^{2^{j+1}}$, and
$T^*T=(A^*A)^{2^{j+1}}$. Writing $T=\sum_{r,s}T_{rs}E_{rs}$ with $\nrm{E_{rs}}\le1$ gives
$\nrm T\le\sum_{r,s}\abs{T_{rs}}\le N^2\max_{r,s}\abs{T_{rs}}$, hence
$\nrm T^2\le N^4\sum_{r,s}\abs{T_{rs}}^2=N^4\Re\Tr(T^*T)$. Thus
$\nrm A^{2^{j+2}}\le N^4\Re\Tr((A^*A)^{2^{j+1}})\le h^{2^{j+2}}$. Second, if $H>0$ and $\nrm A\le H/2$,
then $N^4\Re\Tr((A^*A)^{2^{N^5+1}})<H^{2^{N^5+2}}$. Indeed, every diagonal entry of $(A^*A)^k$ has
real part at most $\nrm{(A^*A)^k}\le\nrm A^{2k}$, so $\Re\Tr((A^*A)^k)\le N\nrm A^{2k}$; with
$k=2^{N^5+1}$ the left side is at most $N^5(H/2)^{2^{N^5+2}}=(N^5/2^{2^{N^5+2}})H^{2^{N^5+2}}$, and
$N^5<2^{N^5}\le2^{2^{N^5+2}}$.

(iii) Suppose first that $h$, $g_0$, $g_0'$ are given and that for every $m$ a level datum
$L_m=(N_m,D_m,j_m,\mathcal M_m)$ passes $\Lambda_c^o(h+1,g_0,g_0',m+1,\cdot)$. By (i) at $m=0$ the
letters $g_0,g_0'$ are valid. Let $\iota$ be the set $\N$, lifted to the universe $\mathcal U$, let
$U$ be the image of a free ultrafilter on $\N$, and let $d_m=N_m\ge1$. For a letter $g$ the family
$F_g=(Z^{L_m}_g)_m$ consists of self-adjoint matrices; it is bounded by $h+1$ by the first estimate
and (i) when $g$ is valid, and it is $0$ otherwise. So $F_g$ is an element $a_g$ of $\ell^\infty(d)$,
self-adjoint, and the universal property of $\mathcal W$ gives a unital $*$-homomorphism
$\Theta\colon\mathcal W\to\ell^\infty(d)$ with $\Theta(w(g))=a_g$; the $m$-th coordinate of the
image of the value of a phase list $p$ is $p(Z^{L_m})$. Let $\pi=\mathrm{pr}_U\circ\Theta$, a unital
$*$-homomorphism into $\mathcal M_U(d)$ (\cref{def:ultraproduct}). For a valid descriptor $d'$ with
code $k$ and every $m\ge k$, (i) at level $m+1>k$ gives $\hs{N_m}{\rho_{d'}(Z^{L_m})}\le1/(m+1)$; since
the sets $\{m\ge k\}$ belong to $U$, the family is null along $(U,d)$, and $\pi$ sends $\rho_{d'}$ to
$0$ by \cref{prop:ultraproduct-b}(i), as $\mathrm{pr}_U$ sends $a$ to $0$ exactly when its family is
null. On the other hand $\hs{N_m}{\comm{g_0}{g_0'}(Z^{L_m})}\ge1/(h+1)$ for all $m$, so that family is
not null and $\pi(\comm{g_0}{g_0'})\ne0$. By the presentation (\cref{sec:positivity}) the restriction of $\pi$ to the
letters $(\epsilon(x),a)$ is a quantum homomorphism $X\qto o\Ac c$ in $\mathcal M_U(d)$, which
satisfies $\mqa$ by \cref{prop:ultraproduct-b}(iii). If $\Gad{\mqa}o{\Ac c}$ held, this quantum
homomorphism would be classical by \cref{prop:testpower}; as $g_0=(\epsilon(x),a)$ and
$g_0'=(\epsilon(y),b)$ for the elements $x,y$ decoded from the valid lists, $\pi(w(g_0))$ and
$\pi(w(g_0'))$ would commute, contradicting $\pi(\comm{g_0}{g_0'})\ne0$.

Conversely suppose that $\Gad{\mqa}o{\Ac c}$ fails. By \cref{prop:testpower}, since $\mqa(C(\{\ast\}))$
holds (\cref{prop:ultraproduct}(iii)), there are a C*-algebra $\Alg\in\mathcal U$ with
$\mqa(\Alg)$ and a quantum homomorphism $p\colon X\qto o\Ac c$ in $\Alg$ with entries $p_{x,a}$ and
$p_{y,b}$ that do not commute. Put $\psi=\psi_p$, $g_0=(\epsilon(x),a)$ and
$g_0'=(\epsilon(y),b)$, so that $g_0,g_0'$ are valid and $\psi(\comm{g_0}{g_0'})\ne0$. Let $\varphi$
be an approximate map for $\Alg$ with $f_\varphi(a')$ null only for $a'=0$, and write $f=f_\varphi$,
$U=U_\varphi$, $d=d_\varphi$. For a valid letter $g$ let $Y_g=\frac12(f(\psi(w(g)))+f(\psi(w(g)))^*)$,
and $Y_g=0$ for the other letters. Each $Y_g$ is a bounded family of self-adjoint matrices, and
$f(\psi(w(g)))-Y_g$ is null in both cases. For a valid letter it equals
$\frac12(f(\psi(w(g)))-f(\psi(w(g)))^*)$, and $f(a^*)-f(a)^*$ is null with $\psi(w(g))$
self-adjoint. For an invalid letter $\psi(w(g))=0$, and the difference is $f(0)$, which can be a
nonzero family but is null, as $f(0\cdot0)-0\cdot f(0)$ is. Let $\Theta\colon\mathcal W\to\ell^\infty(d)$ be the unital
$*$-homomorphism with $\Theta(w(g))=Y_g$. The two unital $*$-homomorphisms $\hat\varphi\circ\psi$
and $\mathrm{pr}_U\circ\Theta$ from $\mathcal W$ to $\mathcal M_U(d)$ agree on the generators
by \cref{prop:ultraproduct-b}(iv), since $f(\psi(w(g)))-Y_g$ is null, hence everywhere. Consequently, for every valid descriptor $d'$
the family $(\rho_{d'}(Y_i))_i$ is null, because $\psi$ sends $\rho_{d'}$ to $0$; and the family
$(\comm{g_0}{g_0'}(Y_i))_i$ is not null, because otherwise $\hat\varphi(\psi(\comm{g_0}{g_0'}))=0$,
so $f(\psi(\comm{g_0}{g_0'}))$ would be null and $\psi(\comm{g_0}{g_0'})=0$.

As the latter family is not null, there is $h_1\in\N$ such that
$1/(h_1+1)<\hs{d_i}{\comm{g_0}{g_0'}(Y_i)}$ for all $i$ in a set of $U$. Let $C$ bound the norms
$\nrm{Y_{g,i}}$ for the finitely many valid $g$ and all $i$, and let $h=\max(h_1,\lceil2C\rceil)$,
so that $\nrm{Y_{g,i}}\le(h+1)/2$. Let $m\in\N$. The finitely many valid descriptors among
$d_0,\dots,d_m$ give null families, so there is a set of $U$ on which
$\hs{d_i}{\rho_{d_k}(Y_i)}<1/(m+1)$ for all of them; it meets the previous set, and we fix $i$ in the
intersection, $N=d_i$ and $Z_g=Y_{g,i}\in\Mat N$. For $D\in\N$ let $R_D(Z_g)$ be the matrix with the
entries $\lfloor D\Re(Z_g)_{rs}\rfloor+i\lfloor D\Im(Z_g)_{rs}\rfloor$; it is the value of the matrix
code that lists $\lfloor D\Re(Z_g)_{rs}\rfloor$ copies of $(0,r,s)$ (or $-\lfloor
D\Re(Z_g)_{rs}\rfloor$ copies of $(2,r,s)$ if this integer is negative) and likewise copies of
$(1,r,s)$ or $(3,r,s)$ for the imaginary part. Let $\mathcal M_D$ list these codes along $\Gamma_c$
and $L_D=(N,D,N^5,\mathcal M_D)$. Since $\lfloor Dt\rfloor/D\to t$ and $Z_g$ is self-adjoint,
$Z^{L_D}_g=(R_D(Z_g)+R_D(Z_g)^*)/(2D)\to(Z_g+Z_g^*)/2=Z_g$ as $D\to\infty$ for valid $g$, and
$Z^{L_D}_g=0=Z_g$ for invalid $g$. The functions $Z\mapsto\hs N{p(Z)}$ and
$Z\mapsto\Re\Tr((Z_g^*Z_g)^k)$ are continuous, and at $Z$ the strict inequalities
$\hs N{\rho_{d_k}(Z)}<1/(m+1)$ for the valid $d_k$ with $k\le m$, $\hs N{\comm{g_0}{g_0'}(Z)}>1/(h+1)$
and, by the second estimate with $H=h+1$, $N^4\Re\Tr((Z_g^*Z_g)^{2^{N^5+1}})<(h+1)^{2^{N^5+2}}$ for
the valid $g$ hold. Hence they hold at $Z^{L_D}$ for some $D\ge1$, and by (i)
$\Lambda_c^o(h+1,g_0,g_0',m+1,L_D)=1$.

(iv) Let $f(c,n,m,k)=1$ if and only if $\Lambda_c^o(h+1,g_0,g_0',m+1,L)=0$, where $(h,g_0,g_0')$ is
decoded from $n$ and $L$ from $k$; $f$ is computable by (ii). If $\Gad{\mqa}o{\Ac c}$ holds and $n$
is given, some $m$ has $f(c,n,m,k)=1$ for all $k$, for otherwise every $m$ admits a passing datum and
(iii) contradicts the gadget. If $\Gad{\mqa}o{\Ac c}$ fails, (iii) gives $(h,g_0,g_0')$, with code
$n$, such that for every $m$ some $L$, with code $k$, passes, that is, $f(c,n,m,k)=0$. So
$\Pc{\mqa}o(c)$ holds if and only if for every $n$ there is $m$ with $f(c,n,m,k)=1$ for all $k$.
\end{proof}

\subsection{Finite-dimensional recognition}

For each $o\in\{0,1\}$ the predicate $\Pc{\mq}o$ on $\Code$ is in $\coRE$: failure of gadget
existence is certified by a finite object. If $\Gad{\mq}o{\Ac c}$ fails, a
noncommuting quantum homomorphism from the test power in a nonzero finite-dimensional C*-algebra
gives, after an injective representation in a matrix algebra and realification, real symmetric
matrices indexed by the letters that are $0$ at the invalid letters, satisfy the relation
polynomials of the valid descriptors exactly and have a nonzero commutator entry, and the
specialisation of their finitely many real entries to an algebraic point turns them into rational
polynomial matrices that satisfy the same relations and the symmetry modulo a rational polynomial
$m$ with a sign change between two rational points, together with an inverse of the commutator
entry modulo $m$. Conversely, such data, coded with integer coefficients as a finite certificate
whose validity is decided primitive recursively by comparing coefficients, give at a real root of
$m$ a quantum homomorphism from the test power in a matrix algebra with a nonzero commutator, so
that the failure of $\Gad{\mq}o{\Ac c}$ is recursively enumerable.

\section{Games, groups and uniform hardness reductions}\label{sec:corehard}

This section proves the hardness clauses of \cref{thm:complexity}: $\Pc{\mq}o$ and $\Pc{\mqa}o$
are $\coRE$-hard on $\Ffive$ (\cref{prop:corehard}), and $\Pc Qo$ is $\RE$-hard on $\Ffive$ for
$Q\in\{\mqa,\mft,\mqc,\mcs\}$ (\cref{prop:rehard}). Both reductions end with the same primitive
recursive map from game tables to codes of the structures $\BI{I(D)}e$ of \cref{def:bi}, where
$I(D)$ is the Boolean system of a game (\cref{def:gamesystem,def:gamecode,prop:corehard-b}). For
$\coRE$-hardness the games are those of the halting reduction of \cite{JNVWY}
(\cref{prop:corehard-c}); for $\RE$-hardness they are the games of lists of signed triples
(\cref{def:xorgame}) that encode an $\RE$ set (\cref{prop:signed}).

\subsection{Synchronous games and their systems}

\begin{definition}\label{def:gamesystem}
Let $n,k\in\N$. A \emph{synchronous game} $D$ with questions $\nset n$ and answers $\nset k$
consists of real numbers $\mu(x,y)\ge0$ for $x,y\in\nset n$ with $\sum_{x,y}\mu(x,y)=1$ and a
predicate $V(x,y,a,b)\in\{0,1\}$ for $x,y\in\nset n$ and $a,b\in\nset k$, the \emph{acceptance}
predicate, with $V(x,x,a,b)=0$ for all $x$ and all $a\ne b$.
\begin{enumerate}[label=(\roman*)]
\item A \emph{projective measurement family} in a C*-algebra $\Alg$ is a family
$(P_{x,a})_{x\in\nset n,\,a\in\nset k}$ of projections of $\Alg$ with $\sum_aP_{x,a}=1$ for every
$x$. For a tracial state $\tau$ on $\Alg$ (\cref{def:models}) its \emph{value} is
\[
\operatorname{val}_\tau(P)=\sum_{x,y\in\nset n}\ \sum_{a,b\in\nset k}\mu(x,y)\,V(x,y,a,b)\,
\Re\tau(P_{x,a}P_{y,b}).
\]
\item A \emph{synchronous strategy} is a number $d>0$ with a projective measurement family in
$\Mat d$; its value is $\operatorname{val}_{\tr}(P)$ for the normalised trace $\tr=\Tr/d$. The
\emph{synchronous value} $\omega_s(D)$ is the supremum of the values of synchronous strategies.
\item A \emph{synchronous tracial strategy} is a C*-algebra $\Alg$ in the smallest universe with a
tracial state $\tau$ and a projective measurement family $P$ in $\Alg$ (the library MIPRE calls it
\texttt{MIPRE.CommutingStrategy}); its value is $\operatorname{val}_\tau(P)$.
\item A \emph{tensor-product strategy} consists of $d_A,d_B\in\N$, a unit vector
$\psi\in\C^{d_A}\otimes\C^{d_B}$ and projective measurement families $(A_{x,a})$ in $\Mat{d_A}$ and
$(B_{y,b})$ in $\Mat{d_B}$; its value is $\sum_{x,y,a,b}\mu(x,y)V(x,y,a,b)\,
\Re\lst{\psi,(A_{x,a}\otimes B_{y,b})\psi}$. The \emph{quantum value} $\omega^*(D)$ is the supremum of
the values of tensor-product strategies. The supremum of an empty family of strategy values is
defined to be zero.
\item A quadruple $(x,y,a,b)$ is \emph{forbidden} if $x=y$ and $a\ne b$, or $\mu(x,y)>0$ and
$V(x,y,a,b)=0$. The constraint system $I(D)$ has the variables $(x,a)\in\nset n\times\nset k$, each
with the set of values $\{0,1\}$, and two kinds of constraints: for every $x\in\nset n$ a constraint
of arity $k$ with scope $((x,0),\dots,(x,k-1))$ allowing the tuples with at least one entry $1$; and
for every forbidden quadruple $(x,y,a,b)$ a constraint of arity $2$ with scope $((x,a),(y,b))$
allowing the tuples other than $(1,1)$.
\end{enumerate}
\end{definition}

The system $I(D)$ is the construction of Paddock \cite[Section~4.3 and Proposition~4.22,
pp.~28--29]{Pad} and of Paddock and Slofstra \cite[Section~3.2, p.~14]{PS}, with the row condition
written as at least one true variable together with pairwise exclusion and the losing pairs of
probability zero omitted.

\subsection{Game tables and their codes}

For $k\in\N$ write $\nset{k+1}=\{0,\dots,k\}$, and for a list $\ell$ of natural numbers write
$\ulcorner\ell\urcorner\in\N$ for its standard code.

\begin{definition}\label{def:gamecode}
\begin{enumerate}[label=(\roman*)]
\item A \emph{game table} is a quadruple $D=(n_X,n_A,w,\mathit{acc})$ of $n_X,n_A\in\N$, a list $w$
of triples $(x,y,\omega)\in\N^3$ and a list $\mathit{acc}$ of quadruples in $\N^4$. For
$x,y\in\N$ let $W(x,y)$ be the sum of the $\omega$ over the elements $(x,y,\omega)$ of $w$, and
$W=\sum_{x,y\le n_X}W(x,y)$. The \emph{game} of $D$ is the synchronous game with questions
$\nset{n_X+1}$, answers $\nset{n_A+1}$, the distribution $\mu(x,y)=W(x,y)/W$ if $W\ne0$ and the
point mass at $(0,0)$ if $W=0$, and the predicate $V(x,y,a,b)$ that is false if $x=y$ and $a\ne b$
and otherwise true exactly when $(x,y,a,b)\in\mathit{acc}$. We write $I(D)$ for the Boolean system of
this game (\cref{def:gamesystem}): its variables are the pairs $(x,a)$, its constraints are the
questions $x$ and the forbidden quadruples $(x,y,a,b)$, namely those with $x=y$ and $a\ne b$ or with
$\mu(x,y)>0$ and $V(x,y,a,b)$ false.
\item The \emph{elementary codes} of $I(D)$ are $[x,a]$ for a variable $(x,a)$, $[0,x]$ for the
constraint of a question $x$, $[1,x,y,a,b]$ for the constraint of a forbidden quadruple, and the
number $0$ or $1$ for a bit. From them the codes of the elements of $\BVar{I(D)}$, of tables,
constants, base elements and elements of $\BElt{I(D)}$ are the lists
\[
\begin{gathered}
\begin{aligned}
&\BVar{I(D)}\colon\ z\mapsto[0,\ulcorner\nu_z\urcorner],\ z_\gamma\mapsto[1,\ulcorner\gamma\urcorner],\
u\mapsto[2],\ v\mapsto[3];\\
&\BTab{I(D)}\colon\ \tE z\mapsto[0,\ulcorner z\urcorner],\ \tG\gamma i\mapsto[1,\ulcorner\gamma\urcorner,i],\
\tNOT\mapsto[2],\ \tAND\mapsto[3],\ \tM\mapsto[4];\\
&\BConst{I(D)}\colon\ \kzero\mapsto[0],\ \kone\mapsto[1],\ \kcol\mapsto[2],\
\kv za\mapsto[3,\ulcorner z\urcorner,\ulcorner a\urcorner],\ \kt T\mapsto[4,\ulcorner T\urcorner];\\
&\BBase{I(D)}\colon\ z\mapsto[0,\ulcorner z\urcorner],\ \sw\mapsto[1],\ \kappa\mapsto[2,\ulcorner\kappa\urcorner];
\end{aligned}\\
\BElt{I(D)}\colon\ \mathrm{base}(b)\mapsto[0,\ulcorner b\urcorner]\ \text{for base elements $b$},\qquad
\rw Tt\mapsto\bigl[1,\ulcorner T\urcorner,\ulcorner\lst{\ulcorner t_0\urcorner,\dots,\ulcorner
t_{r-1}\urcorner}\urcorner\bigr]\ \text{for rows},
\end{gathered}
\]
where $\nu_z$ is the elementary code of the variable $z$ of $I(D)$, $\gamma$ stands for the elementary
code of the constraint, a value $a$ of a variable of $I(D)$ is coded by the list $[a]$ of its bit,
a value $t$ of $z_\gamma$ by the list of the bits $t_i$, a value of $u$ or $v$ by $[a]$, and inside
the brackets $\ulcorner\cdot\urcorner$ the codes of the previous stages are used. Here
$\mathrm{base}(b)$ is the base element $b$ regarded as an element of $\BElt{I(D)}$, and we write
$\mathrm{enc}(w)$ for the code of $w\in\BElt{I(D)}$.
\item For a list $L$ let $\bar L$ be the list obtained by deleting every entry that occurs again
later. For a list $L$ and five lists $R_0,\dots,R_4$ of pairs of entries, the code
$\mathrm{bin}(L;R_0,\dots,R_4)$ has the size $\card{\bar L}$ and the five relations of arity $2$
whose tuple lists consist of the pairs of positions in $\bar L$ of the two entries of the elements of
$R_k$.
\item The \emph{code} $\mathrm{cd}(D)$ of a game table is $\mathrm{bin}(L;R_0,\dots,R_4)$, where $L$
is the list of the codes $\mathrm{enc}(w)$ of all $w\in\BElt{I(D)}$, in the order described after
this definition; $C$ is the list of the codes of all constants and $\kappa_0,\kappa_1,\dots$ are the
constants whose codes are the entries of $\bar C$, in this order;
\[
R_0=\bigl[(\mathrm{enc}(\mathrm{base}(\kappa_k)),\mathrm{enc}(\mathrm{base}(\kappa_{k+1})))\bigr]_{k+1<\card{\bar C}},
\qquad
R_j=\bigl[(\mathrm{enc}(w),\mathrm{enc}(\mathrm{base}(\crd j(w))))\bigr]_{w\in\BElt{I(D)}}
\]
for $j=1,\dots,4$, with $w$ in the order of $L$. The bijection
$e_D\colon\BConst{I(D)}\to\nset{N_{I(D)}}$ sends $\kappa_k$ to $k$.
\end{enumerate}
\end{definition}

\paragraph{Computation of the code.} The lists of \cref{def:gamecode}(iv) are computed from $D$ by
enumerating $\nset{n_X+1}$ and $\nset{n_A+1}$: the forbidden quadruples are decided by the Boolean
test of \cref{prop:corehard-b}(i), the allowed tuples of a question constraint are the bit lists of
length $n_A+1$ that contain a $1$, and those of a forbidden quadruple are $[0,0],[0,1],[1,0]$. The
list $L$ consists of the codes of the base elements followed, table by table, by the codes of the
rows of the tables of \cref{def:bi-tables}; the orders of these enumerations are those of the Lean
definitions listed for \cref{def:gamecode} in \cref{app:lean}, and the proofs below use no property of them. The entries of $R_j$ for
$j\ge1$ are read off the code: $\mathrm{enc}(\mathrm{base}(\crd j(w)))$ is $\mathrm{enc}(w)$ for a
base element $w$ and $j\le3$, the code of $\mathrm{base}(\kzero)$ for a base element and $j=4$, and
for a row $\rw Tt$ the code $[0,\ulcorner t_{j-1}\urcorner]$ if $j\le r$, the code of
$\mathrm{base}(\kt T)$ if $j=4>r$ and that of $\mathrm{base}(\kzero)$ otherwise. All these steps
are enumerations of bounded ranges, maps, concatenations, filters with primitive recursive tests,
codings and decodings of lists, deletion of repeated entries and positions in lists, so
$D\mapsto\mathrm{cd}(D)$ is primitive recursive (\cref{prop:corehard-b}(iv)). The hardness reductions
below are the composition of this map with a map into game tables: for $\RE$-hardness that map is
primitive recursive, while of the map of \cref{prop:corehard-c} used for $\coRE$-hardness only its
computability is used; hardness asks for computable reductions, so both suffice.

\begin{proposition}\label{prop:corehard}
For $o\in\{0,1\}$ the predicates $\Pc{\mq}o$ and $\Pc{\mqa}o$ on $\Code$ are $\coRE$-hard on
$\Ffive$.
\end{proposition}

The proof uses the following two statements.

\begin{proposition}\label{prop:corehard-b}
Let $D$ be a game table.
\begin{enumerate}[label=(\roman*)]
\item For $x,y\le n_X$ and $a,b\le n_A$, the quadruple $(x,y,a,b)$ is forbidden in the game of $D$ if
and only if
\[
(x=y\land a\ne b)\ \lor\ \bigl((x,y,a,b)\notin\mathit{acc}\land
((W\ne0\land W(x,y)\ne0)\lor(W=0\land x=y=0))\bigr).
\]
\item For every class $Q$ and $o\in\{0,1\}$, $\Pc Qo(\mathrm{cd}(D))$ holds if and only if
$\Gad Qo{\BI{I(D)}{e_D}}$.
\item $\Ffive(\mathrm{cd}(D))$ holds.
\item The map $D\mapsto\mathrm{cd}(D)$, from game tables coded as quadruples to $\Code$, is primitive
recursive.
\end{enumerate}
\end{proposition}

\begin{proof}
(i) By definition the quadruple is forbidden if $x=y$ and $a\ne b$, or $\mu(x,y)>0$ and
$V(x,y,a,b)$ is false. If $W=0$, then $\mu(x,y)>0$ exactly when $x=y=0$; if $W\ne0$, then
$\mu(x,y)=W(x,y)/W>0$ exactly when $W(x,y)\ne0$. If $x=y$ and $a\ne b$ the quadruple is forbidden;
otherwise $V(x,y,a,b)$ is false exactly when $(x,y,a,b)\notin\mathit{acc}$. The two descriptions agree.

(ii) Write $I=I(D)$ and $B=\BI I{e_D}$. The elementary codes are injective, the code of a list of
natural numbers is injective, and the leading tags of the codes of each stage are distinct for
distinct kinds of objects, so $\mathrm{enc}$ is injective, by decoding the tags successively at each
stage. By construction, a list of natural numbers is an entry of $L$ if and only if it is
$\mathrm{enc}(w)$ for some $w\in\BElt I$: each list built in the computation of the code contains
exactly the codes of the objects of the corresponding finite set, the question and forbidden
constraints, the variables, the values of each variable (the allowed tuples of a constraint,
including the case that there is none), the tables, the constants, the base elements and the rows
of each table. By injectivity, $(\mathrm{enc}(w),\mathrm{enc}(w'))\in R_j$ if and only if
$w'=\mathrm{base}(\crd j(w))$, $j=1,\dots,4$. The list $\bar C$ has no repeated entries and the same
entries as $C$, so its length is $N_I$ and $e_D$ is a bijection; hence
$(\mathrm{enc}(w),\mathrm{enc}(w'))\in R_0$ if and only if $w=e_D^{-1}(k)$ and $w'=e_D^{-1}(k+1)$,
regarded as base elements, for some $k$ with $k+1<N_I$, that is, $(w,w')\in\Rel{R_0}B$.

Since $\bar L$ has no repeated entries and the same entries as $L$, the map sending $w$ to the
position of $\mathrm{enc}(w)$ in $\bar L$ is a bijection $\beta\colon\BElt I\to\nset{\card{\bar L}}$,
and as positions in $\bar L$ determine entries, $(\beta(w),\beta(w'))$ is a tuple of the $k$-th
relation of $\Ac{\mathrm{cd}(D)}$ if and only if $(\mathrm{enc}(w),\mathrm{enc}(w'))\in R_k$, that is,
if and only if $(w,w')\in\Rel{R_k}B$. The signature of $\mathrm{cd}(D)$ has five symbols of arity $2$,
as $\sigfive$ does. A bijection of carriers that preserves and reflects all relations transports
gadgets and quantum homomorphisms in both directions, with the gadget structure and the algebras
unchanged; hence $\Gad Qo{\Ac{\mathrm{cd}(D)}}$ holds if and only if $\Gad Qo B$.

(iii) The code $\mathrm{cd}(D)$ has exactly five relations, all of arity $2$.

(iv) This is the computation of the code described after \cref{def:gamecode}.
\end{proof}

The halting reduction is the following statement, proved in batch \texttt{B0127}
\cite{clarelab2026math} from the lower-string halting reduction of the Lean library \cite{MIPRE} of
the halting reduction of \cite{JNVWY}, whose proof uses the quantum parallel repetition theorem of
\cite{TenProofs} shipped with that library. For a code that halts on input $0$, the halting theorem of the library states that the quantum value
of the game is one; the synchronous strategy of value one in \cref{prop:corehard-c} is obtained in its
proof by transporting a perfect strategy.

\begin{proposition}\label{prop:corehard-c}
There is a computable map $G$ from the codes of partial recursive functions to game tables such that
for every code $\phi$: if $\phi$ halts on input $0$, then the game of $G(\phi)$ has a synchronous
strategy of value $1$; if $\phi$ does not halt on input $0$, then the quantum value of the game of
$G(\phi)$ is at most $1/2$.
\end{proposition}

\begin{proof}
Apply the lower-string halting reduction of \cite{MIPRE} with the tensor value model and the
obligations supplied by the gap-compression theorem. It gives computable maps $s,\lambda$ from codes
to bit strings and levels, with $s(\phi)$ in the output class $A$ at level $\lambda(\phi)$ if $\phi$
halts on input $0$ and in the class $B$ otherwise; let $G(\phi)$ be the tabulation of $s(\phi)$ at
level $\lambda(\phi)$, which is computable. Membership in either output class includes the
boundedness hypothesis needed for tabulation. In class $A$ it also supplies a perfect projective,
consistent and commuting strategy for the doubled game. The tabulation bijections of questions and
answers preserve the distribution and the predicate, hence transport this strategy to a synchronous
strategy of value $1$ for the game of $G(\phi)$. In class $B$ the tabulation value identity gives the
quantum value of the game of $G(\phi)$ as the tensor product value of the doubled game, which is at
most $1/2$.
\end{proof}

\begin{proof}[Proof of \cref{prop:corehard}]
Let $G$ be the map of \cref{prop:corehard-c}, $o\in\{0,1\}$ and $Q\in\{\mq,\mqa\}$. For every code
$\phi$ write $I_\phi=I(G(\phi))$ and $e_\phi=e_{G(\phi)}$. Then $\Char Q{I_\phi}{e_\phi}$ holds by
\cref{thm:bi}.

We show that $\Sol Q{I_\phi}$ holds if and only if $\phi$ halts on input $0$. If $\phi$ halts, the
game of $G(\phi)$ has a synchronous strategy of value $1$, so $\Sol{\mq}{I_\phi}$ by
\cref{prop:games}, and $\Sol{\mqa}{I_\phi}$ follows, since the same operator solution in the same
algebra is a $\mqa$-solution by \cref{prop:ultraproduct}(iii). Conversely let $\Sol Q{I_\phi}$ hold;
as before this gives $\Sol{\mqa}{I_\phi}$. By \cref{prop:games} the synchronous value of the game is
$1$. The synchronous value is at most the quantum value: a synchronous strategy $(P_{x,a})$ in
$\Mat d$ gives the tensor-product strategy with $\psi=d^{-1/2}\sum_{k<d}e_k\otimes e_k$,
$A_{x,a}=P_{x,a}$ and $B_{y,b}=P_{y,b}^{\mathsf T}$, of the same value, since
$\lst{\psi,(A\otimes B^{\mathsf T})\psi}=\tr(AB)$ for $A,B\in\Mat d$. So if $\phi$ did not halt, the quantum value would be at most $1/2$ by
\cref{prop:corehard-c}, a contradiction.

By clauses (ii) and (iii) of $\Char Q{I_\phi}{e_\phi}$, $\Gad Qo{\BI{I_\phi}{e_\phi}}$ holds if and only
if $\Sol Q{I_\phi}$ fails, hence by \cref{prop:corehard-b}(ii) $\Pc Qo(\mathrm{cd}(G(\phi)))$ holds if
and only if $\phi$ does not halt on input $0$.

Now let $S$ be a predicate on $\N$ in $\coRE$. The partial function that sends $m$ to $0$ if the
first component $m_1$ of the pair $m=\lst{m_1,m_2}$ satisfies $\neg S(m_1)$, and is undefined
otherwise, is partial recursive, since $\neg S$ is in $\RE$. Let $\phi$ be a code for it and
$\phi_n$ the code obtained by fixing the first argument to $n$; then $\phi_n$ halts on input $0$ if
and only if $\neg S(n)$, and $n\mapsto\phi_n$ is primitive recursive. Put
$f(n)=\mathrm{cd}(G(\phi_n))$. The map $f$ is computable by \cref{prop:corehard-b}(iv) and
\cref{prop:corehard-c}, $\Ffive(f(n))$ holds by \cref{prop:corehard-b}(iii), and $\Pc Qo(f(n))$ holds
if and only if $\phi_n$ does not halt on input $0$, that is, if and only if $S(n)$. The map $f$ does
not depend on $o$ or on $Q$.
\end{proof}

\subsection{Signed ternary systems for \texorpdfstring{$\RE$}{RE} sets}

\begin{definition}\label{def:signsystem}
A \emph{signed triple} is a quadruple $(a,b,c,\epsilon)$ of natural numbers $a,b,c$, its
\emph{letters}, and a sign $\epsilon\in\{0,1\}$; write $\pm_\epsilon=1$ for $\epsilon=0$ and
$\pm_\epsilon=-1$ for $\epsilon=1$. A \emph{triple family} for a finite list $T$ of signed triples in
a ring with involution is a family $(X_l)_{l\in\N}$ of self-adjoint elements with $X_l^2=1$ for
every $l$ such that $(X_a,X_b,X_c)$ is a commuting triple with product $\pm_\epsilon1$
(\cref{sec:measurements}) for every $(a,b,c,\epsilon)\in T$.
\end{definition}

\begin{proposition}\label{prop:signed}
Let $S$ be an $\RE$ predicate on $\N$. There is a primitive recursive map $n\mapsto(m_n,T_n)$, with
$m_n\in\N$ and $T_n$ a finite list of signed triples all of whose letters are below $m_n$, such that
for every $n$: if $S(n)$ holds, then no nonzero C*-algebra $\Alg\in\mathcal U$ has a triple family
for $T_n$; and if $S(n)$ fails, then some C*-algebra $\Alg\in\mathcal U$ with $\mqa(\Alg)$ has a
triple family for $T_n$.
\end{proposition}

The Lean proof of \cref{prop:signed} in batch \texttt{B0127} runs as follows. An $\RE$ predicate is
the set of inputs on which a counter program halts. Halting from an input $n$ is expressed by a
finite list of identities between group terms in involutive letters, with a designated term that
has the value $1$ in every group in which the identities hold whenever the run halts; the proof of
this evaluation extends commutation from a finite box of conjugates to an abelian subgroup
normalised by all acting letters. For an input on which the program does not halt, an explicit solvable group, a semidirect
product of an abelian group spanned by the configurations with a solvable group of operators, gives
in its wreath product with $C_2$ an assignment under which the identities hold and the designated
term is different from $1$. The identities are coded
injectively by natural numbers into a primitive recursive family of unsigned relation systems of
commuting triples and conjugacies, which the doubling replaces by a system whose conjugacies have
commuting second and third letters; one further conjugacy with sign $-1$ conjugates the designated
letter to its negative, and each conjugacy becomes six signed triples by the encoding of
\cref{def:signed-block}. If $S(n)$ holds, a triple family realises the signed system and hence
the relation system, the designated letter is $1$ because it is $1$ in the presented group, and the
signed conjugacy gives $1=-1$, which is impossible in a nonzero algebra. If $S(n)$ fails, the
solvable group satisfies the F{\o}lner condition, and so does its wreath product with $C_2$;
permutation matrices on F{\o}lner sets, with a diagonal sign matrix that anticommutes with the image
of the designated letter, give in a matrix ultraproduct with $\mqa$ an exact realisation of the
signed system and, through the blocks of \cref{def:signed-block}, a triple family. The counter
programs adapt the machine groups of Kharlampovich, Myasnikov and Sapir \cite[relations G1--G8,
pp.~19--20]{KMS}, the extension of commutation is their propagation lemma, which they credit to
Baumslag and Remeslennikov \cite[Lemma~4.1, p.~19]{KMS}, and the doubling follows
\cite[Lemma~4.4, pp.~16--17]{Slo}.

\subsection{The game of a list of signed triples}

For $a\in\N$ and $i\in\N$ let $\beta_i(a)=\lfloor a/2^i\rfloor\bmod2$ be the $i$-th binary digit of
$a$.

\begin{definition}\label{def:xorgame}
Let $m\in\N$ and let $T$ be a finite list of signed triples. Questions are
$x\in\nset{m+\card T+1}$: the \emph{letter questions} $x<m$, the \emph{triple questions} $m+\gamma$
for $\gamma<\card T$, and the \emph{dummy} $m+\card T$. An answer $a\in\nset8$ is \emph{valid} for
$x$ if $a<2$ for a letter question, $\beta_0(a)+\beta_1(a)+\beta_2(a)\equiv\epsilon_\gamma\pmod2$
for the triple question $m+\gamma$, where $T_\gamma=(t_0,t_1,t_2,\epsilon_\gamma)$, and $a=0$ for the
dummy. For a triple question $m+\gamma$ and a letter question $y$, answers $a$ to $m+\gamma$ and $b$
to $y$ \emph{match} if $\beta_i(a)=\beta_0(b)$ for every $i\in\{0,1,2\}$ with $y=t_i$. A pair of
answers $(a,b)$ to $(x,y)$ is \emph{consistent} if it matches whenever $x$ is a triple question and
$y$ a letter question, if $(b,a)$ matches whenever $y$ is a triple question and $x$ a letter
question, and always otherwise. The \emph{game of $(m,T)$} is the game table
$(m+\card T,7,w,\mathit{acc})$ of \cref{def:gamecode}, where $w$ lists the triples $(x,y,1)$ for
$x,y\le m+\card T$ and $\mathit{acc}$ lists the quadruples $(x,y,a,b)$ with $x,y\le m+\card T$,
$a,b<8$, $a$ valid for $x$, $b$ valid for $y$ and $(a,b)$ consistent for $(x,y)$.
\end{definition}

In the synchronous game $D$ of the game of $(m,T)$ every pair of questions has positive
probability, and a quadruple $(x,y,a,b)$ is forbidden in the sense of \cref{def:gamesystem} exactly
when $x=y$ and $a\ne b$, or it is not accepted.

\begin{proposition}\label{prop:rehard}
For both frameworks $o\in\{0,1\}$ the predicates $\Pc{\mqa}o$, $\Pc{\mft}o$, $\Pc{\mqc}o$ and
$\Pc{\mcs}o$ are $\RE$-hard on $\Ffive$. Moreover $\Pc{\mcs}1$ is in $\RE$ and is $\RE$-hard on
$\Ffive$, and the predicate $c\mapsto\Ttwo(c)\land\Pc{\mcs}0(c)$ is in $\RE$ and is $\RE$-hard on $\Ffive$.
\end{proposition}

The proof rests on two statements about the game of $(m,T)$.

\begin{lemma}\label{prop:rehard-b}
Let $m\in\N$, let $T$ be a finite list of signed triples, let $D$ be the synchronous
game of the game of $(m,T)$, and let $\Alg$ be a C*-algebra.
\begin{enumerate}[label=(\alph*)]
\item If $\Alg$ has a triple family $X$ for $T$, then $I(D)$ has an operator solution in $\Alg$.
\item If all letters of $T$ are below $m$ and $I(D)$ has an operator solution in $\Alg$, then
$\Alg$ has a triple family for $T$.
\end{enumerate}
\end{lemma}

\begin{proof}
Write $\pi_l(b)=\eta_b(X_l)=\frac12(1+(-1)^bX_l)$ for a self-adjoint involution $X_l$ and $b\in\{0,1\}$; these
are projections with $\pi_l(0)+\pi_l(1)=1$, $\pi_l(0)\pi_l(1)=0$ and $\pi_l(b)X_l=(-1)^b\pi_l(b)$.

(a) Define $M_{x,a}$ for questions $x$ and answers $a\in\nset8$: for a letter question,
$M_{x,0}=\pi_x(0)$, $M_{x,1}=\pi_x(1)$ and $M_{x,a}=0$ for $a\ge2$; for a triple question $m+\gamma$
with $T_\gamma=(t_0,t_1,t_2,\epsilon)$,
$M_{x,a}=\pi_{t_0}(\beta_0(a))\,\pi_{t_1}(\beta_1(a))\,\pi_{t_2}(\beta_2(a))$; for the dummy
$M_{x,0}=1$ and $M_{x,a}=0$ otherwise. Since $X_{t_0},X_{t_1},X_{t_2}$ commute, every $M_{x,a}$ is a
projection, and $\sum_aM_{x,a}=1$ for every $x$: for a triple question the eight answers run over
all bit triples and the sum factors as $\prod_l(\pi_{t_l}(0)+\pi_{t_l}(1))$. If $a$ is not valid
for $x$, then $M_{x,a}=0$: for letter questions and the dummy by definition, and for a triple
question with $b_l=\beta_l(a)$ because $X_{t_2}=\pm_\epsilon X_{t_0}X_{t_1}$ and $\pi_{t_1}(b_1)$
commutes with $X_{t_0}$, so that
\[
\pi_{t_0}(b_0)\pi_{t_1}(b_1)\pi_{t_2}(b_2)
=\frac{1+(-1)^{\epsilon+b_0+b_1+b_2}}2\,\pi_{t_0}(b_0)\pi_{t_1}(b_1),
\]
which vanishes unless $b_0+b_1+b_2\equiv\epsilon$, as \cref{prop:ithree-b}(iii) also states. Let $(a,b)$ be
not consistent for a triple question $x=m+\gamma$ and a letter question $y$. If $b\ge2$, the letter
projection $M_{y,b}$ is zero. Otherwise $y=t_i$ and $\beta_i(a)\ne\beta_0(b)=b$ for some $i$, and
$M_{x,a}M_{y,b}=0$, because $\pi_y(b)$ commutes with the factors of $M_{x,a}$ other than
$\pi_{t_i}(\beta_i(a))$, being a function of $X_{t_i}$, and $\pi_{t_i}(\beta_i(a))\pi_{t_i}(b)=0$.
The symmetric case is the same. Every quadruple with $\mu(x,y)>0$ and $V(x,y,a,b)=0$ is either of the
form $x=y$, $a\ne b$, where $M_{x,a}M_{x,b}=0$ by \eqref{eq:meas-orth}, or not accepted, where one of
the preceding cases applies. \Cref{prop:games}(a) now gives an operator solution of $I(D)$.

(b) Let $q$ be an operator solution and $P_{x,a}=q_{(x,a),1}$. Each $P_{x,a}$ is a projection and
$q_{(x,a),0}=1-P_{x,a}$. For a forbidden quadruple $(x,y,a,b)$ the constraint with scope
$((x,a),(y,b))$ gives $P_{x,a}P_{y,b}=0$. The at-least-one constraint of $x$ gives
$\prod_a(1-P_{x,a})=0$, and since distinct $P_{x,a}$ are orthogonal (the quadruples $(x,x,a,b)$,
$a\ne b$, are forbidden), induction on the number of factors gives
$\prod_a(1-P_{x,a})=1-\sum_aP_{x,a}$; so $\sum_aP_{x,a}=1$. Every pair of questions has positive
probability, so every non-accepted quadruple is forbidden. If $a$ is not valid for $x$, then
$(x,x,a,a)$ is not accepted and $P_{x,a}=P_{x,a}^2=0$. In particular, for a letter question $y<m$,
$P_{y,0}+P_{y,1}=1$, so $X_y=P_{y,0}-P_{y,1}$ is a self-adjoint involution; put $X_n=1$ for $n\ge m$.
Fix $\gamma$ with $T_\gamma=(t_0,t_1,t_2,\epsilon)$ and let $Q_a=P_{m+\gamma,a}$, pairwise orthogonal
projections with sum one. For $i\in\{0,1,2\}$ and $u=t_i<m$, if $\beta_i(a)\ne\beta_0(c)$ the pair
$(a,c)$ is not consistent for $(m+\gamma,u)$, so $Q_aP_{u,c}=0$. Hence
$Q_aP_{u,1-\beta_i(a)}=0$ and $Q_aP_{u,\beta_i(a)}=Q_a$, and
\[
X_{t_i}=\Bigl(\sum_aQ_a\Bigr)(P_{u,0}-P_{u,1})=\sum_a(-1)^{\beta_i(a)}Q_a .
\]
For pairwise orthogonal projections $Q_a$,
$\bigl(\sum_a(-1)^{f(a)}Q_a\bigr)\bigl(\sum_a(-1)^{g(a)}Q_a\bigr)=\sum_a(-1)^{f(a)+g(a)}Q_a$. So the
three $X_{t_i}$ commute, and
$X_{t_0}X_{t_1}X_{t_2}=\sum_a(-1)^{\beta_0(a)+\beta_1(a)+\beta_2(a)}Q_a=(-1)^\epsilon\sum_aQ_a=\pm_\epsilon1$,
because $Q_a=0$ for answers $a$ that are not valid. Thus $X$ is a triple family for $T$.
\end{proof}

\begin{lemma}\label{prop:rehard-c}
Let $m\in\N$, let $T$ be a finite list of signed triples all of whose letters are below $m$, let $c$
be the code (\cref{def:gamecode}) computed from the game of $(m,T)$, and let $p$ be a proposition
such that: if $p$ holds, then no nonzero C*-algebra $\Alg\in\mathcal U$ has a triple family for
$T$; and if $p$ fails, then some $\Alg\in\mathcal U$ with $\mqa(\Alg)$ has a triple family for $T$.
Then for both $o\in\{0,1\}$ and every $Q\in\{\mqa,\mft,\mqc,\mcs\}$, $\Pc Qo(c)$ holds if and
only if $p$ holds.
\end{lemma}

\begin{proof}
Let $D$ be the synchronous game, $I=I(D)$ and $e$ the enumeration of the constants of $\BI Ie$ used
by the code; by \cref{prop:corehard-b}(ii), $\Pc Qo(c)$ holds if and only if
$\Gad Qo{\BI Ie}$ holds. Let $Q$ be one of $\mqa,\mft,\mcs$. By \cref{thm:bi} the conjunction
$\Char QIe$ holds, and its clauses give, for both $o$, that $\Sol QI$ holds if and only if
$\Gad Qo{\BI Ie}$ fails. Every algebra of $Q$ is nonzero, and every algebra with $\mqa$ belongs to
$Q$ (\cref{prop:ultraproduct}(ii) for $\mft$). If $p$ holds and $\Sol QI$, then by
\cref{prop:rehard-b}(b) a nonzero algebra has a triple family for $T$, which is impossible; so
$\Gad Qo{\BI Ie}$ holds. If $p$ fails, the $\mqa$ algebra with a triple family carries a solution of
$I$ by \cref{prop:rehard-b}(a), so $\Sol QI$ and $\Gad Qo{\BI Ie}$ fails. For $\mqc$,
$\Gad{\mqc}o{\BI Ie}$ is equivalent to $\Gad{\mcs}o{\BI Ie}$ by \cref{prop:testpower-b}(iii).
\end{proof}

\begin{proof}[Proof of \cref{prop:rehard}]
Let $S$ be an $\RE$ predicate and $n\mapsto(m_n,T_n)$ the primitive recursive map of
\cref{prop:signed}. The game of $(m,T)$ is a primitive recursive function of $(m,T)$: its entries
are obtained by binary digit arithmetic, bounded ranges, list lookup and filtering of a bounded list
by the primitive recursive validity and consistency tests of \cref{def:xorgame}. Composing with the
code map of \cref{def:gamecode}, which is primitive recursive by \cref{prop:corehard-b}(iv), gives
a primitive recursive, hence computable, map $f$ from $\N$ to codes, which does not depend on $o$
or on $Q$; $\Ffive(f(n))$ holds by \cref{prop:corehard-b}(iii), so $\Ttwo(f(n))$ holds. By
\cref{prop:signed} the hypotheses of \cref{prop:rehard-c} hold for $(m_n,T_n)$ and the proposition
$S(n)$, so for both $o$ and $Q\in\{\mqa,\mft,\mqc,\mcs\}$, $S(n)$ holds if and only if
$\Pc Qo(f(n))$ does; and, since $\Ttwo(f(n))$ holds, $S(n)$ holds if and only if
$\Ttwo(f(n))\land\Pc{\mcs}0(f(n))$. This is $\RE$-hardness on $\Ffive$ in each case. That
$\Pc{\mcs}1$ and $c\mapsto\Ttwo(c)\land\Pc{\mcs}0(c)$ are in $\RE$ is \cref{prop:single-cert}.
\end{proof}

\section{The classification}\label{sec:rehard}

This section proves \cref{thm:complexity} from the upper bounds of \cref{sec:positivity,sec:upper}
and the hardness results of \cref{sec:corehard}.

\begin{proof}[Proof of \cref{thm:complexity}]
We use closure under computable precomposition: if $P$ is an $\RE$ predicate on a set with a
computable coding and $f$ is a computable map into that set, then $P\circ f$ is in $\RE$, and the
halting predicate of Mathlib is in $\RE$ while its complement is not; precomposing both with the
decoding of programs from numbers gives a $\coRE$ predicate on $\N$ that is not in $\RE$ and an $\RE$
predicate on $\N$ that is not in $\coRE$. Hence an $\RE$ predicate $P$ on
codes is $\coRE$-hard on no predicate $C$, since otherwise every $\coRE$ predicate would be of the
form $P\circ f$ and so in $\RE$, and in the same way, with complements, a $\coRE$ predicate is $\RE$-hard
on no predicate $C$. We go through the four rows of the classification, which are (i) to (iv), for both frameworks $o$.

The model $\mq$: $\Pc{\mq}o$ is in $\coRE$ by the finite-dimensional test at the end of
\cref{sec:upper} and $\coRE$-hard on $\Ffive$ by \cref{prop:corehard}. It is not in $\RE$: otherwise
it would be an $\RE$ predicate that is $\coRE$-hard on $\Ffive$. Being in $\coRE$, it is $\RE$-hard on
no $C$.

The model $\mqa$: $\Pc{\mqa}o$ is in $\PiThree$ by \cref{prop:pithree}, $\coRE$-hard on $\Ffive$ by
\cref{prop:corehard} and $\RE$-hard on $\Ffive$ by \cref{prop:rehard}. If it were in $\RE$ it would
contradict its $\coRE$-hardness, and if it were in $\coRE$ it would contradict its $\RE$-hardness.

The models $\mft$, $\mqc$, $\mcs$: each $\Pc Qo$ is in $\PiTwo$ by \cref{prop:pitwo} and $\RE$-hard
on $\Ffive$ by \cref{prop:rehard}, hence not in $\coRE$.

The last row: let $Q\in\{\mqc,\mcs\}$ and let $P$ be $\Pc Q1$ or
$c\mapsto\Ttwo(c)\land\Pc Q0(c)$. By \cref{prop:testpower-b}(iii), $\Pc{\mqc}{o}=\Pc{\mcs}o$ pointwise, so
it suffices to take $Q=\mcs$. Then $P$ is in $\RE$ (\cref{prop:single-cert}) and $\RE$-hard on $\Ffive$
(\cref{prop:rehard}); hence it is not in $\coRE$ and is $\coRE$-hard on no $C$.

For (v), the reductions are simultaneous: for a $\coRE$ predicate the map $f$ of the proof of
\cref{prop:corehard}, and for an $\RE$ predicate the map $f$ of the proof of \cref{prop:rehard}, is
one computable map with values in $\Ffive$ that reduces the predicate to $\Pc Qo$ for both $o$ and
all $Q\in\{\mq,\mqa\}$, respectively all $Q\in\{\mqa,\mft,\mqc,\mcs\}$.
\end{proof}

\section{Open questions}\label{sec:open}

\begin{enumerate}[label=(\arabic*)]
\item For $o\in\{0,1\}$, is $\Pc{\mqa}{o}$ hard for $\PiThree$ on $\Ffive$, that is, is there for every
$\PiThree$ predicate $S$ on $\N$ a total computable map $f\colon\N\to\Code$ with
$\Ffive(f(n))$ and $S(n)\iff\Pc{\mqa}{o}(f(n))$ for all $n$? If not, does $\Pc{\mqa}{o}$ lie in a
class of the arithmetical hierarchy below $\PiThree$?
\item Is $\Pc{\mft}{o}$ recursively enumerable for $o\in\{0,1\}$? Is $\Pc{\mcs}{0}$ recursively
enumerable on all codes, without the restriction to relations of arity at most two?
\end{enumerate}

\section*{Disclosure on AI Use}

AI systems were used in this work under the author's direction. The proofs were found and
formalised in Lean~4 with large language models, and the Lean kernel checked every formalised
statement. The text was drafted with Claude (Anthropic) from the formal proofs, and the literature
search and the reference list were prepared with its assistance. The author assumes responsibility
for all content.

{\raggedright\printbibliography\par}

\appendix
\crefalias{section}{appendix}

\section{Correspondence with the Lean development}\label{app:lean}

Each row lists the declarations corresponding to the numbered result, including definitions and
auxiliary declarations where the printed statement combines several facts, and the files that
contain them. For \cref{thm:tracial,thm:gap} they are declarations of batch \texttt{B0060} of
\cite{clarelab2026math} at commit \texttt{\StrLeft{\rev}{8}} and of the Lake project
\texttt{papers/P0025/lean} of \cite{li2026math}; for \cref{thm:separation,thm:complexity} they are
declarations of batch \texttt{B0127} of \cite{clarelab2026math} at commit
\texttt{\StrLeft{\revB}{8}} and of the Lake project \texttt{papers/P0025/lean-complexity} of
\cite{li2026math}; for \cref{thm:bi}, whose case $\mqa$ is part of the result \texttt{R0306} of
batch \texttt{B0127}, they are declarations of both batches and both projects, and for
\cref{thm:hierarchy} of both batches and of the project \texttt{papers/P0025/lean-complexity}. For all other numbered statements they are declarations of batch \texttt{B0060}, of
batch \texttt{B0127}, of the libraries that batch \texttt{B0127} ships in its directory
\texttt{vendor}, of Mathlib, or of the two Lake projects, as the paths in each row show.

A path such as \texttt{B0060/Statements/Main.lean} denotes the file
\path{batches/B0060/B0060/Statements/Main.lean} of \cite{clarelab2026math} at commit
\href{https://github.com/clareLab/math/tree/\rev}{\texttt{\StrLeft{\rev}{8}}}, the commit of the
tag \texttt{B0060}, and the names in it are relative to the namespace \texttt{B0060}. A path such as
\texttt{B0127/Statements/Main.lean} denotes the file \path{batches/B0127/B0127/Statements/Main.lean}
of \cite{clarelab2026math} at commit
\href{https://github.com/clareLab/math/tree/\revB}{\texttt{\StrLeft{\revB}{8}}}, the commit of the
tag \texttt{B0127}, and the names in it are relative to the namespace \texttt{B0127}. Batch
\texttt{B0127} contains, in its directory \texttt{batches/B0127/B0060}, unchanged copies of the 31
files of batch \texttt{B0060} that its own files import directly or indirectly; references to
declarations of batch \texttt{B0060} in the table concern the directory
\texttt{batches/B0060/B0060} at commit \texttt{\StrLeft{\rev}{8}}, and the copies are not listed
separately. A path such as \texttt{MIPRE/Foundations/Games.lean} or
\texttt{NonmatricialTrace/Main.lean} denotes the file of that path in the directory
\path{batches/B0127/vendor/MIPRE} or \path{batches/B0127/vendor/NonmatricialTrace} of
\cite{clarelab2026math} at commit \texttt{\StrLeft{\revB}{8}}, and the names in it are absolute.
The directory \texttt{batches/B0127/vendor} holds four Lean libraries of other authors under the
Apache License~2.0, each with its licence, \texttt{NOTICE} and \texttt{PROVENANCE.md}: MIPRE of
\texttt{vidick/MIPRE-formalization} at commit \texttt{5926bdff}, which contains its own copy of part
of \texttt{openai/ten-proofs}; the directories \texttt{LDT} and \texttt{Quantum} of
\texttt{LionSR/MIPStarRE} at commit \texttt{3692b000}; NonmatricialTrace of
\texttt{levene-math/connes-embedding-lean} at commit \texttt{b1c4f746}; and one file of Mathlib,
\path{Mathlib/Probability/Distributions/Uniform.lean} at commit \texttt{c55e6e78}, as the library
ProbabilityMassFunction. A path such as \path{Mathlib/Analysis/CStarAlgebra/Classes.lean} denotes
that file of Mathlib at the commit \texttt{fc4f59e5} on which both batches depend. The path
\texttt{P0025/Theorems.lean} denotes the file \path{papers/P0025/lean/P0025/Theorems.lean} of
\cite{li2026math}, and a path such as \texttt{P0025Complexity/Theorems.lean} denotes the file
\path{papers/P0025/lean-complexity/P0025Complexity/Theorems.lean} of \cite{li2026math}; the names in
them are relative to the namespaces \texttt{P0025} and \texttt{P0025Complexity}. The project
\texttt{papers/P0025/lean} requires Mathlib and batch \texttt{B0060}, and the project
\texttt{papers/P0025/lean-complexity} requires Mathlib and batch \texttt{B0127} with the libraries
it ships. A declaration marked \enquote{private} is a private declaration of the file named with it.

\input{leanmap}

\end{document}